\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
  \begingroup
  \def\mapsizes#1#2{%
    \pdfglyphtounicode{#1big}{#2}%
    \pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}%
    \pdfglyphtounicode{#1Bigg}{#2}}
  \mapsizes{parenleft}{0028}
  \mapsizes{parenright}{0029}
  \mapsizes{bracketleft}{005B}
  \mapsizes{bracketright}{005D}
  \mapsizes{braceleft}{007B}
  \mapsizes{braceright}{007D}
  \mapsizes{angbracketleft}{27E8}
  \mapsizes{angbracketright}{27E9}
  \mapsizes{radical}{221A}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftex}{239C}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{hatwide}{0302}
  \pdfglyphtounicode{hatwider}{0302}
  \pdfglyphtounicode{tildewide}{0303}
  \pdfglyphtounicode{tfm:msbm10/R}{211D}
  \pdfglyphtounicode{tfm:msbm10/T}{1D54B}
  \pdfglyphtounicode{tfm:msbm10/Z}{2124}
  \endgroup
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[svgnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{Passage}{HTML}{006E72}
\definecolor{Escape}{HTML}{B54613}
\definecolor{OvalA}{HTML}{1765A0}
\definecolor{OvalS}{HTML}{913A78}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=DarkGreen,urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{construction}{Construction}
\numberwithin{equation}{section}
\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cF}{\mathcal F}
\newcommand{\bhead}[1]{\par\noindent\textbf{#1}\enspace}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\title{When does a torus canard lie on an invariant torus?}
\author{Haibo Lu \\ Shanghai Institute of Technology}
\date{December 24, 2026}
\hypersetup{pdfauthor={Haibo Lu},pdftitle={When does a torus canard lie on an invariant torus?},
 pdfsubject={Fast-slow systems, folds of periodic orbits and global return maps}}
\begin{document}
\maketitle
\begin{abstract}
A torus canard follows fast periodic orbits through a fold where
one transverse direction changes from contraction to expansion.
When does a given canard lie on an invariant two-torus?
We construct a system with three fast and two slow variables
in which two tori shrink to the fold and a third contains a
cylinder of maximal canards. A perturbation supported away from
the fold preserves the shrinking tori and the local cylinder,
yet no compact invariant set contains any of its passages.
The perturbation is flat at zero in the time-scale parameter.
For two slow variables and arbitrary finite fast dimension,
we prove a local crossing theorem and give sufficient conditions
for an invariant return graph, with error bounds for testing
membership of a prescribed entry point. Near integer resonance
we construct returns that close any chosen subset of two or
three coexisting canard cylinders.
\end{abstract}

\section{Introduction}\label{sec:intro}

A torus canard follows fast periodic orbits through a fold
and spends a positive slow time near the sheet where the
critical transverse direction expands \cite{KTK,Vo}.
Where does the trajectory go next?
In a model of calcium oscillations, Vo, Kramer and Kaper
\cite{VKK} identified a global return through a delayed Hopf
bifurcation. The number of oscillations in a burst can depend
on which sector between canards the trajectory re-enters
\cite[Sections~6.2 and~9.3]{Vo}.

In the forced van der Pol equation,
Burke et al.~\cite[Section~4 and Appendix~A.1]{Burke} locate
maximal torus canards and study the birth of an attracting torus.
We ask whether a given passage lies on an invariant two-torus.
The slow manifolds continued from opposite sides of the fold
can intersect in a cylinder of trajectories, one per fast phase.
A torus may contain all or only some of these trajectories.
It may also come exponentially close while missing every one.
The existence of several nearby tori leaves these alternatives open.

Our first example concerns a fold where the integrated slow
drift vanishes. Let $\eps>0$ denote the ratio of time scales.
A maximal passage is an orbit common to both continued slow
manifolds that reaches fixed regular patches on opposite sides
and follows each for a slow time bounded away from zero as
$\eps\to0$. Here a simple fold is a quadratic saddle-node of
fast periodic orbits unfolded transversely by a slow variable.
One transverse multiplier crosses one and the other has modulus
less than one. We consider embedded $C^1$ invariant two-tori
without restriction on the rotation number. Attraction and
saddle type refer to the normal directions at fixed $\eps$.

\begin{theorem}\label{thm:bridge}
There are two smooth families of autonomous systems with three fast
and two slow variables, defined on the same manifold, with the
following properties. They agree near a simple fold of periodic
orbits where the slow drift integrated over the cycle vanishes.
They have identical derivatives of every order in $\eps$
at zero throughout the manifold. For every sufficiently small
$\eps>0$ they have in common
\begin{itemize}
\item a local cylinder of maximal torus canards crossing the fold,
\item an attracting two-torus and a saddle two-torus, both shrinking
to the folded periodic orbit as $\eps\to0$.
\end{itemize}
In the first family a third invariant two-torus contains the
cylinder. In the second family no compact invariant set contains
even one passage of that cylinder.
\end{theorem}

The shrinking tori arise from distinct closed orbits of a
limiting planar system. The canards travel a fixed distance
from the fold. Beyond their exit section we introduce a
perturbation whose exponential amplification in backward time
rules out any compact invariant set through these canards.
The fast phase and both transverse fast variables are coupled
in every neighbourhood of the folded cycle. Feedback between
the transverse variables changes the derivative of the critical
multiplier at the fold.

\subsection{A test for a prescribed return}

To locate a canard we record one point per fast turn. To study
its return we cut across the slow motion, keeping the fast phase
as a coordinate. Let $C^-$ and $C^+$ be the entrance and exit
circles of the cylinder, $L$ the local transition and $G$ a
return from exit to entrance. For a first return $GL$ without
extra visits, the cylinder closes on a torus with entrance
trace exactly $C^-$ if and only if
\[
             G(C^+)=C^-,\qquad \deg(GL|_{C^-})=1 .
\]
This mapping torus criterion prescribes the entire trace.
For a single entry point we must allow the trace to vary.

On each leg we prescribe the initial contracting and final
expanding coordinates. Each choice in the box must determine
a unique trip in the tube, and these trips must exhaust the
itinerary. We require transverse first hits and a first return
after one circuit. Under bounds on the displacement at zero
and the first derivatives, we obtain one invariant graph on
each section (Theorem~\ref{thm:blocks}). For a complete orbit
following the itinerary, the successive visits to each section
form a two-sided orbit of the return map on that graph. The
full flow orbit lies on the torus swept out between visits.

For the graph transform started at zero, the error on the
sections after $j$ iterations is at most $q^jR/(1-q)$
by \eqref{eq:cert}. Here $q<1$ is the contraction factor and
$R$ is the supremum norm of the first iterate.
This bound can exclude an entry point
from every torus on the itinerary or, with the degree test
\eqref{eq:degree}, certify membership for some parameter.

For the forced returns in Theorem~\ref{thm:forced} the invariant
two-torus is unique. If the forcing has supremum norm at most
$c\eps$ for sufficiently small $c>0$, the torus is exponentially
close to the cylinder on an interior arc. With two controls
supported on separate arcs flanking the forcing, we can close
the cylinder for each fixed $0<\eps\le1$. Their strengths may
depend on the starting phase (Theorem~\ref{thm:compensate}).

In a second class an extra fast direction contracts at the fold
and can expand on the return. Write $z$ for progress around
the circuit. For nonzero net exponent we take a forcing proportional
to the product of a nonnegative, nontrivial slow profile and a
positive phase profile. Theorem~\ref{thm:threshold} gives the
logarithmic growth rate of the maximum displacement per unit
forcing amplitude. For expansion rate $-1/2-\cos(2\pi z)$ and
a slow profile positive at $z=1/3$, the leading factor in
\eqref{eq:prefactor} gives a threshold for confinement to a
fixed tube, with equality left open.

At zero net exponent we construct one smooth family with two
sequences of parameters tending to zero. Write $(U,V,g)$ for
displacements from the passage at $z=0$.
Along one sequence, for every $\theta_0$ some torus contains
$(\theta_0,0,0,0,0)$ in coordinates $(\theta,z,U,V,g)$. The
torus may depend on $\theta_0$, and no single torus contains
the cylinder. Along the other sequence there is no nonempty
compact invariant set.

\subsection{The local problems behind the return}

How can we locate the passage in higher fast dimension?
Vo \cite[Definition~3.4 and Sections~8, 9.3]{Vo} defined maximal
torus canards by intersection at a toral folded node, derived
averaged equations for two fast variables and asked how to
detect and reduce the fold in higher dimension. Roberts, Rubin
and Wechselberger \cite[Sections~4 and~5]{RRW} used averaging
and a local model for a coupled neuron system with six fast
and two slow variables. The coordinate-independent averaging
theorem of Rink, Vo and Wechselberger requires normal
hyperbolicity \cite[Remark~6.2]{RVW}.

At a simple fold we retain one critical direction alongside
the two tangent directions to the family of cycles. Using the
logarithm of the critical multiplier as a coordinate, we prove
transverse passage in the strong direction under an explicit
derivative condition (Theorem~\ref{thm:strong}). Both components
of the slow drift may vanish. We assume a finite, nonzero fast period.

For folds of equilibria, see \cite{SW,W,KW} for the geometry
of strong and weak canards. In arbitrary fast dimension
Wechselberger \cite[Theorems~2.2, 4.1 and~4.2]{W12} reduces the
equilibrium problem to a centre manifold with one critical fast
direction and proves persistence of saddle and strong node
canards in the resulting normal form. For maps, Jelbart and Kuehn
\cite[Theorem~3.5 and Section~5]{JK} obtain finite-order flow
representations at unipotent singularities. Jelbart, Kuehn and
Kuntz \cite[Theorem~3.2]{JKK} estimate the transition past a fold
of cycles in a three-time-scale problem. Here we compare the
continued sheets of the exact return on a common scale, then
follow their intersection out to fixed regular patches. The
comparison with a flow must account for the integer number
of fast turns.

A second question concerns shrinking tori. At a simple type II
crossing a zero of the integrated slow drift passes through
the fold. In the oscillatory case in four dimensions,
Lu \cite[Theorem~2.2]{Lu} proves a torus bifurcation for nonzero
limiting cubic coefficient. The local count concerns tori in a
small tube with their entire section in a sufficiently small
rescaled box. At parameter distances less than $c\eps$ from
the bifurcation, for fixed small $c>0$, there is exactly one
such torus on one side and none at the bifurcation or on the
other side. If the two cubic contributions cancel, two tori
can coexist in a narrower window under additional sign and
nondegeneracy conditions
\cite[Proposition~6.4]{Lu}.

In our five-dimensional example the same cubic combination is
nonzero. Along the ordinary branch of periodic orbits we compute
the logarithm of the product of the three multipliers near one.
Lu \cite[Lemma~5.1]{Lu} derives moment identities for small
ovals. In Appendix~\ref{sec:ovals} we prove the corresponding
identities \eqref{eq:means} at every fixed positive energy by
integrating over a period. Two limiting ovals separated by a
fixed energy interval give the two shrinking tori of
Theorem~\ref{thm:bridge}. The return of the canard depends on
the vector field outside the neighbourhood containing both tori.
For comparison, in the analytic three-dimensional problem at a
fold of equilibria, Kristiansen \cite[Theorem~1.3]{Dud} continues
periodic orbits from Hopf bifurcation to canard cycles of fixed
size.

Several passages near a folded node can share a return.
In the reversible quadratic model, let the ratio of the strong
to the weak eigenvalue pass through an integer $N\ge2$.
The bifurcation is transcritical for odd $N$ and a pitchfork
for even $N$ \cite[Theorem~1.4]{K}. For odd $N$ and a ratio
fixed just above $N$, the new branch connects both regular
slow manifolds for sufficiently small $\eps$. Just below $N$,
the singular connection on the blow-up sphere is nonunique.
It joins the incoming and outgoing directions of the fast
fibre through the folded point \cite[Proposition~4.2 and Remark~4.3]{K}.
For even $N$ and a ratio fixed just below $N$, each new
intersection misses one regular slow manifold for sufficiently
small $\eps$ \cite[Proposition~4.4 and Remark~4.5]{K}.

We let the ratio approach $N$ as $\eps\to0$. Its difference
from $N$ is $\nu\eps^{(N-1)/2}$ for odd $N$ with fixed
$\nu\ne0$, and $\nu\eps^{N-1}$ for even $N$ with fixed $\nu<0$.
After suppressing the fast phase on a central section, we find
two intersections of the chosen sheets near the weak solution
for odd $N$ and three for even $N$. Both counts include the
weak solution. Each point gives a cylinder of maximal passages
when we restore the fast phase. The points coalesce on the
central section as $\eps\to0$. When we continue the passages
to a sufficiently close fixed exit, their heights lie in
pairwise disjoint fixed intervals, one for each cylinder.

We use the separation at the exit to construct, for each
subset of cylinders, a family of vector fields smooth up to
$\eps=0$ (see \eqref{eq:selectsys}). The first return map
\eqref{eq:shelfmap} is smooth for $\eps>0$ and has no continuous
extension to zero, since the angular displacement
$1/\eps\bmod 1$ has no limit on the circle. For all sufficiently
small $\eps>0$, each selected cylinder lies on an invariant
two-torus and no passage of any unselected cylinder belongs
to a compact invariant set (Theorem~\ref{thm:select}).

\bhead{Organization.}
The end circles constructed in Section~\ref{sec:passage}
enter the return criteria in Section~\ref{sec:return}.
We prove Theorem~\ref{thm:bridge} in Section~\ref{sec:bridge}.
Sections~\ref{sec:forced} and~\ref{sec:circuits} distinguish
missing a passage from leaving a tube. Section~\ref{sec:select}
constructs returns that separate resonant passages.
Appendix~\ref{sec:strong} proves the local crossing estimates
and Appendix~\ref{sec:ovals} derives the criterion for the
shrinking tori.

\bhead{Conventions and notation.}
We use $\T=\R/\Z$, $\Delta X=X^+-X$, $h=\sqrt\eps$ and
physical slow time $\eps t$ for physical time $t$. Smooth data
are $C^\infty$ up to $\eps=0$ unless $\eps$ is fixed. Local
estimates are uniform on smaller compact patches. For positive
$f,g$, $f\asymp g$ means $0<c\le f/g\le C$. Invariance of a
compact set means invariance under the flow in both time directions.
\section{Local passage through a fold of cycles}\label{sec:passage}

On a section transverse to a fast periodic orbit, each nearby
cycle is a fixed point and the phase multiplier drops out.
With two slow variables the continued slow manifolds are
surfaces in a three-dimensional centre slice. We show how to
suspend a transverse intersection curve to a cylinder of
trajectories whose return we can test.

\subsection{The critical multiplier and the drift per turn}

Let $P=P_{\mu,\eps}$ be the positive first return to a section
$\Sigma$ for a smooth autonomous family in dimension $n+2$,
$2\le n<\infty$. We allow an additional parameter $\mu$.
At $\eps=0$ the \emph{layer} system has a nonconstant periodic
orbit of finite least period $T_*>0$. We can extend its angular
coordinate to a tube with strictly positive phase speed and take
$\Sigma$ at phase zero. The return map and return time then
depend smoothly on the initial point and parameters. Suppose
$P_{\mu,0}$ fixes a smooth surface $\cC=\cC_\mu$ pointwise
and $\cC_\mu$ varies smoothly with $\mu$. On $\cC$ let
$L=DP_{\mu,0}$ and denote the induced map on $T\Sigma/T\cC$
by $\bar L$.

\begin{definition}\label{def:fold}
At a \emph{simple fold of cycles} the kernel of $L-I$ is
$T\cC$, the multiplier $1$ of $\bar L$ is simple, and all
other multipliers of $\bar L$ are off the unit circle. For the
continuation $\nu$ of this simple multiplier we also require
\begin{equation}\label{eq:fold}
   \dd x|_{\cL}\ne0,\qquad
   x=\log\nu,\qquad \cL=\im(L-I)\cap T\cC .
\end{equation}
\end{definition}

Near the fold $\nu$ stays real and positive. The two tangent
multipliers and $\nu$ form a three-dimensional spectral cluster.
At the fold $L-I$ has rank one and square zero on this subspace.
Thus $\cL$ is a line transverse to $x=0$ in $\cC$ by the
derivative condition. The critical direction contracts on
$x<0$ and expands on $x>0$. The other fast directions may
be stable or unstable.

For example, consider a system of the form
\begin{equation}\label{eq:standard}
     \dot X=F(X,S,\mu,\eps),\qquad
     \dot S=\eps g(X,S,\mu,\eps),\qquad S\in\R^2,
\end{equation}
with $X\in\R^n$. Let $p(u,S)$ be the fast return in section
coordinates $u$ for frozen $S$, suppressing $\mu$. At a fixed
point of $p$, suppose $1$ is a simple eigenvalue of $p_u$
with hyperbolic complement. Let $v$ and $v^\flat$ be right
and left eigenvectors with $v^\flat v=1$. The remaining
conditions for a simple fold are
\begin{equation}\label{eq:fasttest}
        v^\flat p_S\ne0,\qquad
        v^\flat p_{uu}[v,v]\ne0 .
\end{equation}
By the first condition, $D(p-u)$ has full row rank. Thus the
fixed points form a surface, $\ker(L-I)$ has dimension two
and $\im(L-I)$ is the fast section space. In particular,
$(v,0)$ spans $\cL$. On the quotient by $T\cC$ the isomorphism
induced by $L-I$ intertwines $\bar L$ and $p_u$. Differentiating
the simple eigenvalue along $(v,0)$ gives the second expression
in \eqref{eq:fasttest}. This tests the critical multiplier alone.
The integral of the fast divergence gives the logarithm of the
product of all fast multipliers.

Let $E$ project onto the three-dimensional spectral subspace
along the remaining generalized eigenspaces. The resolvent
formula on a fixed contour gives smooth dependence of $E$.
Taking one positive turn as the unit of discrete time, we
define a field on the cycle surface by
\begin{equation}\label{eq:data}
  R=\partial_\eps P_{\mu,\eps}|_{\eps=0},\qquad
  \cD=(L-\nu I)ER .
\end{equation}
Since $(L-I)(L-\nu I)E=0$ on and off the fold, $\cD$ is
tangent to $\cC$. Off the fold $\cD/(1-\nu)$ is the projection
of $R$ onto $T\cC$ along $\im(L-I)$. Indeed, displacing the
sheet by $\eps b$ gives the tangential invariance equation
$V=R+(L-I)b$ at order $\eps$. Thus the projection is the drift
$V$ per unit of slow turn count, with time $\eps$ per step.
In \eqref{eq:standard} its $S$ component is the integral of $g$
over the cycle. For drift per unit of physical slow time we
divide $V$ by the layer period.

The field also transforms naturally under a smooth change of
section coordinates $K_\eps$. Differentiating
$\widetilde P_\eps K_\eps=K_\eps P_\eps$ at a point of $\cC$
gives $\widetilde R=DK_0R+(I-\widetilde L)\partial_\eps K_\eps|_0$.
The second term contributes zero by the product identity for
$E$, so $\widetilde{\cD}=DK_0\cD$. In particular we may
transport \eqref{eq:data} between fast sections by the flow.
At a \emph{folded zero}, a zero of $\cD$ on $x=0$, we write
\begin{equation}\label{eq:roots}
 J=D_{\cC}\cD,\qquad A=\tr J,\qquad B=\det J,\qquad
              k+l=-A,\quad kl=B .
\end{equation}
Thus the eigenvalues of $J$ are $-k,-l$.

\subsection{A common centre manifold}

We compare the continued sheets in one centre manifold.
The choice of extension will also allow us to retain a
prescribed orbit in Section~\ref{sec:bridge}.

\begin{lemma}\label{lem:chart}
For any prescribed finite $r$ there is a local $C^r$ centre
manifold of the return with the parameters adjoined as constants.
It contains every full orbit confined to a sufficiently small
neighbourhood. Its slices at fixed parameters are three-dimensional.
In coordinates $(x,y,z)$ extending $x$ from $\cC$, write
$\zeta=y+x^2/2$. On the layer slice $\cC=\{\zeta=0\}$, and
\begin{equation}\label{eq:adapted}
 \begin{aligned}
 \Delta x&=b(x)\zeta+\zeta^2 b_1+\eps f,\qquad
       b(x)=(e^x-1)/x,\quad b(0)=1,\\
 \Delta y&=\zeta^2 b_2+\eps G,\qquad
 \Delta z=\zeta^2 b_3+\eps H .
 \end{aligned}
\end{equation}
The coefficients $b_i$ are independent of $\eps$. A subscript
$c$ means restriction to $\zeta=\eps=0$. On $\cC$, and at its
folded zeros for the last two identities, we have
\begin{equation}\label{eq:drift}
  \cD=b(x)(G_c,-xH_c),\qquad A=G_{c,x},\qquad B=G_{c,z}H_c .
\end{equation}
\end{lemma}

% BEGIN ILLUSTRATION fold
% Shared styles for the section drawings. The coordinate unit is a millimetre.
\tikzset{
 cc axes/.style={black!74,line width=.42pt},
 cc axis/.style={cc axes,-{Stealth[length=1.55mm,width=1.45mm]}},
 cc grid/.style={black!24,line width=.4pt},
 cc guide/.style={black!55,densely dashed,line width=.45pt},
 cc plot/.style={x=1mm,y=1mm,font=\footnotesize,
      every node/.style={inner sep=1.8pt},line join=round,line cap=round},
 cc head/.style={anchor=west,font=\small\bfseries,inner sep=0pt},
 cc leg/.style={anchor=west,inner sep=0pt},
 cc selected/.style={Passage,line width=1.08pt},
 cc loss/.style={Escape,line width=1.08pt},
 cc negative/.style={OvalA,line width=1pt},
 cc positive/.style={OvalS,line width=1pt,dash pattern=on 4pt off 1.8pt},
 cc model/.style={black!82,line width=.85pt},
 cc arrow/.style={-{Stealth[length=2.05mm,width=1.85mm]}},
 cc flow/.style={postaction={decorate},decoration={markings,
     mark=at position #1 with {\arrow{Stealth[length=2.35mm,width=2.05mm]}}}}
}
At the fold, \eqref{eq:adapted} gives
$(L-I)\partial_y=\partial_x$ on the centre slice.
Thus the line $\cL$ in Figure~\ref{fig:fold}(a) is tangent to
$\cC$ and transverse to the fold. Each marked point represents
one cycle in (b). Only the critical direction changes stability.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[cc plot]
\node[cc head] at (0,50) {(a) Centre slice of $\Sigma$};
\node[cc head] at (64,50) {(b) Phase at $z=0$};
% Affine projection of y=-x^2/2. Normalized coordinates a,b in [-1,1].
% (X,Y) = (30+23a+4b,32-21a^2+9b) mm; a=x/delta, b=z/eta.
\begin{scope}[shift={(30,32)}]
\def\leftarc{(-23,-21) .. controls (-15.333333,-7) and (-7.666667,0) .. (0,0)}
\def\rightarc{(0,0) .. controls (7.666667,0) and (15.333333,-7) .. (23,-21)}
\fill[OvalA!10] (-27,-30) .. controls (-19.333333,-16) and (-11.666667,-9) ..
   (-4,-9) -- (4,9) .. controls (-3.666667,9) and (-11.333333,2) ..
   (-19,-12) -- cycle;
\fill[OvalS!10] (-4,-9) .. controls (3.666667,-9) and (11.333333,-16) ..
   (19,-30) -- (27,-12) .. controls (19.333333,2) and (11.666667,9) ..
   (4,9) -- cycle;
\foreach \b in {-1,-.5,.5,1}{
  \begin{scope}[shift={({4*\b},{9*\b})}]
     \draw[OvalA!58,line width=.45pt] \leftarc;
     \draw[OvalS!60,line width=.45pt] \rightarc;
  \end{scope}
}
\foreach \a in {-1,-.8,-.6,-.4,-.2,.2,.4,.6,.8,1}
  \draw[black!30,line width=.4pt] ({23*\a-4},{-21*\a*\a-9}) -- ++(8,18);
\draw[cc negative] \leftarc;
\draw[cc positive] \rightarc;
\draw[cc model] (-4,-9)--(4,9) node[above] {fold $x=0$};
\draw[black,cc arrow,line width=.7pt] (0,0)--(11,0) node[right=1pt,fill=white,inner sep=1pt] {$\cL$};
\fill[OvalA] (-16.56,-10.8864) circle (2.6pt);
\fill (-.78,-.78) rectangle (.78,.78);
\draw[OvalS,line width=1pt,fill=white] (16.56,-10.8864)
     ++(0,3pt)--++(3pt,-3pt)--++(-3pt,-3pt)--++(-3pt,3pt)--cycle;
\node at (-20,6) {$\nu<1$};
\node at (21,6) {$\nu>1$};
\node at (-3,-15) {$y=-x^2/2$};
\draw[cc axis] (-3,-28)--(5,-28) node[right,black] {$x$};
\draw[cc axis] (-3,-28)--(-3,-20) node[left,black] {$y$};
\draw[cc axis] (-3,-28)--(.55,-20) node[right,black] {$z$};
\end{scope}
% Unwrap the phase of the three cycles at the pins of panel (a).
\fill[OvalA!7] (69,10) rectangle (94,37);
\fill[OvalS!7] (94,10) rectangle (119,37);
\draw[cc guide] (69,37)--(119,37);
\draw[cc axes] (69,10)--(119,10);
\node[left] at (69,37) {$1$};
\node[left] at (69,10) {$0$};
\node at (66,23.5) {$\theta$};
\draw[cc negative,cc flow=.56] (76,10)--(76,37);
\draw[cc model,cc flow=.56] (94,10)--(94,37);
\draw[cc positive,cc flow=.56] (112,10)--(112,37);
\foreach \y in {10,37}{
 \fill[OvalA] (76,\y) circle (2.6pt);
 \fill (93.22,{\y-.78}) rectangle (94.78,{\y+.78});
 \draw[OvalS,fill=white,line width=1pt] (112,\y) ++(0,3pt)
                 --++(3pt,-3pt)--++(-3pt,-3pt)--++(-3pt,3pt)--cycle;
}
\node at (76,5) {$x<0$};
\node at (94,5) {$x=0$};
\node at (112,5) {$x>0$};
\node at (76,.5) {contracts};
\node at (94,.5) {$\nu=1$};
\node at (112,.5) {expands};
\node at (94,43) {$\theta=1\equiv0$ on $\Sigma$};
\end{tikzpicture}
\caption{The fold of $\cC$ at $\eps=0$ and three phase circles
cut open at $\Sigma$, with arrows in increasing phase.}
\label{fig:fold}
\end{figure}
% END ILLUSTRATION fold
\begin{proof}
We construct the manifold by a graph transform and then
normalize the rank-one part of the layer displacement.

\bhead{Step 1. The graph and the choice of extension.}
Write the extended map in linear spectral coordinates as
\[
       (\xi,d)\longmapsto(C\xi+F_1,Dd+F_2),
       \qquad D=\diag(D_s,D_u).
\]
The pair $(F_1,F_2)$ vanishes to second order. The parameter
coordinates can be retained among the centre variables $\xi$,
since every generalized hyperbolic vector has zero parameter
component. In adapted norms we can arrange
\[
  \|D_s\|,\|D_u^{-1}\|\le\lambda<1,\qquad
  \|C^{\pm1}\|\le1+\delta,\qquad \lambda(1+2\delta)^{r+1}<1
\]
by rescaling the Jordan chains. We cut off the nonlinear terms
so that their values and first derivatives are bounded by an
arbitrarily small $\alpha$. For a graph $d=v(\xi)$ of supremum
norm and Lipschitz constant at most one, let $C_v=C+F_{1,v}$,
where the subscript $v$ denotes restriction to the graph.
Solving for the inverse by contraction gives a common Lipschitz
bound $1+2\delta$ for $C_v^{\pm1}$. We use the graph transform
\begin{equation}\label{eq:ctr}
 \left((D_s v_s+F_{2,s,v})\circ C_v^{-1},\
            D_u^{-1}(v_u\circ C_v-F_{2,u,v})\right).
\end{equation}
The base maps of two graphs and their inverses differ by at
most $O(\alpha)$ times the uniform distance between the graphs.
The transform preserves the bounds and contracts in uniform
norm by $\lambda+O(\alpha)$. At order $i\le r+1$ the coefficient
of the highest derivative of $v$ is bounded by
$\lambda(1+2\delta)^i+O_i(\alpha)$. For $i\ge2$ each further
occurrence of this derivative through $C_v$, $C_v^{-1}$ or
$F_{2,v}$ carries a factor $DF_j$, by implicit differentiation
in the inverse case. Induction bounds the derivatives of the
iterates from zero through order $r+1$. The Arzel\`a--Ascoli theorem
on compact subsets gives a $C^r$ fixed graph.

Along an orbit the vertical deviation $e=d-v(\xi)$ satisfies
$e^+=De+O(\alpha)|e|$. For bounded two-sided deviations we
estimate the stable component forward and the unstable component
backward. Thus $\sup|e|\le(\lambda+O(\alpha))\sup|e|$, so $e$
vanishes even if the base orbit in the extended equations is
unbounded.

The graph contains all nearby layer fixed points. At the
reference point the nonlinear terms have zero derivative,
so the invariant slope equation has only the zero solution.
The graph is therefore tangent to the linear centre space.
At nearby layer fixed points the tangent space of the
fixed-parameter slice is $\im E$ by invariance, continuity
and spectral separation.

\bhead{Step 2. Coordinates on the layer slice.}
Let $t$ be a defining function for the fixed surface in the
slice and extend $x=\log\nu$ smoothly off the surface.
On the slice along $\cC$ we have $L-I=v\otimes\dd t$,
$\dd t(v)=\nu-1$ and $\dd x(v)\ne0$ near the fold.
We first extend a coordinate $z$ on the fold to $\cC$ so
that $\dd z(v)=0$ on the fold. For this we extend the
transverse line field and keep $z$ constant along its integral
curves. We then extend $z$ off $\cC$ and replace it by
\[
              z-t\,\frac{\dd z(v)}{\nu-1},
\]
where we first form the quotient on $\cC$ by smooth division
by $x$ and then extend it. Now $\dd z(v)=0$ throughout $\cC$.
With the same convention we set $\zeta=t\,\dd x(v)/b(x)$ and
$y=\zeta-x^2/2$. Since $\nu-1=xb(x)$, we have $\dd y(v)=0$
on $\cC$. There the layer displacement has derivative
$b(x)\partial_x\otimes(\dd y+x\,\dd x)$, so Taylor division
gives \eqref{eq:adapted}. We choose the initial regularity
in Step~1 high enough to allow for these finite losses.

Differentiation of the slice embedding in $\eps$ contributes
an element of $\im(L-I)$ to the displacement, which cancels
in \eqref{eq:data}. On the slice $L-\nu I$ now gives the first
identity in \eqref{eq:drift}. At $x=G_c=0$ the rows of $J$
are $(G_{c,x},G_{c,z})$ and $(-H_c,0)$.
\end{proof}

\subsection{From an intersection to a cylinder}\label{sec:cylinder}

The local slow manifolds along a regular patch need not be
unique. We fix the sheets before asking which of their common
orbits belong to compact invariant sets.

\begin{definition}\label{def:pass}
On a regular patch, a \emph{slow sheet} is a locally invariant
graph in a chosen centre slice, $O_{C^1}(\eps)$ from the
layer surface. We continue the sheet on $x<0$ forward and
the one on $x>0$ backward by the exact return in the same
slice. A \emph{local maximal torus canard}, or \emph{passage},
is an orbit in both continuations which reaches fixed regular
patches on both sides within the local tube and follows each
sheet for a slow time bounded away from zero independently of
$\eps$. The corresponding flow segments are obtained by
following the trajectories between successive section hits.
A \emph{passage cylinder} is an embedded annulus swept out by
such orbit segments between two circles transverse to the flow.
\end{definition}

We now give a criterion for the intersection to reach fixed
patches on both sides. Appendix~\ref{sec:strong} constructs the
sheets. At a folded zero put
\[
 a=-A,\qquad e=G_{c,z},\qquad v=H_c .
\]
For $e\ne0$ we may translate $z$ with the parameters to keep
the zero at $x=z=0$. This condition means that the derivative
of $\cD$ along the fold is nonzero. On the regular surface
the $x$ velocity per unit of slow turn count is $-G_c/x$.
A crossing at speed $k>0$ would have $z/x\to v/k$ and hence
$k=a-ev/k$, in agreement with \eqref{eq:roots}.
When $k>l$ we call the direction with speed $k$ strong.
To resolve the normal displacement put
\begin{equation}\label{eq:height}
        c=f_c(0,0),\qquad M=\frac{y+x^2/2}{\eps}+c ,
        \qquad r=x/h ,
\end{equation}
where $c$ is constant on each parameter slice.

\begin{theorem}\label{thm:strong}
Suppose Definition~\ref{def:fold} holds, $G_c(0,0)=0$,
$e\ne0$, and the roots in \eqref{eq:roots} are real with
$k>0$ and $k>l$. Fix any $R_0>0$. For all sufficiently small
$\eps>0$, depending on $R_0$, there are slow sheets as in
Definition~\ref{def:pass} meeting transversely in the centre
slice. For $|r|\le R_0$ their intersection in a neighbourhood
of $(z/h,M)=((v/k)r,k)$ is a single local curve over $r$,
with
\begin{equation}\label{eq:centre}
        z=(v/k)x+O(\eps),\qquad M=k+O(h),\qquad
        M|_{x=0}=k+O(\eps).
\end{equation}
The curve extends by the return to fixed regular patches on
both sides and suspends to a passage cylinder. The estimates
are uniform on smaller parameter patches satisfying the strict
conditions, including at $B=0$ with $v=0$.
\end{theorem}

At a folded zero $G_c(0,0)=0$ and the other component
$v=H_c(0,0)$ of the drift per turn may vanish as well.
In this case $l=0$ by \eqref{eq:roots} and \eqref{eq:drift}.
Since the strong crossing speed $k$ remains positive, we can
still use $r$ as the independent variable near the strong
solution. A common tangent of the limiting traces would give
a polynomially bounded variation $\psi_1$ of the height $M$
at fixed $r$, satisfying
\[
       k\psi_1''-r\psi_1'+(l/k-1)\psi_1=0 .
\]
In the weighted integral \eqref{eq:gaussian} the coefficient
of $\psi_1^2$ is $1-l/k>0$, including when $l=0$.
Appendix~\ref{sec:tangents} gives the transversality argument
for the chosen sheets. Appendix~\ref{sec:continuation} proves
the improved central estimate in \eqref{eq:centre} and extends
the intersection to both regular patches. Here we construct
the transverse circles used in the return problem.

\bhead{Suspension in Theorem~\ref{thm:strong}.}
The return induces an increasing map
$r\mapsto p(r)=r+h(k+O(h))$ on the central curve, preserving
it on overlaps by local invariance and transverse uniqueness.
We seek a strictly increasing $A_0$ with $A_0(p(r))=A_0(r)+1$ near a
fundamental interval $[r_0,p(r_0)]$. We prescribe a positive
density $D$ near $r_0$, transport it by $D(p(r))p'(r)=D(r)$
to the other end and interpolate positively in between.
Normalizing the integral to one, we take a primitive and
extend by the functional equation. We choose the curve of
class at least $C^2$ and $A_0$ of the same finite regularity.

With $\theta\in[0,1]$ the increasing phase of a fast turn
starting at $r$, the function $A_0(r)+\theta$ agrees across
the seam with its derivatives. Its levels are transverse
circles. We move one level forward and backward by integer
numbers of turns under the flow divided by the phase speed.
This time change preserves transversality.

Between regular patches $x$ increases strictly at successive
hits (Appendix~\ref{sec:continuation}, Step~4). Each segment
thus meets the half-open fundamental interval exactly once.
Flow uniqueness gives an embedded strip between the cuts,
although later returns may revisit it.

At successive hits we have $c_1\eps\le\Delta x\le c_2\eps$
for fixed $0<c_1<c_2$. On each side we can choose a common
number of turns of order $1/\eps$ for all phases by fixing a
small interval of slow turn count, then a regular patch
containing the endpoints with a fixed margin. Physical turn
times are bounded above and away from zero. This proves the
cylinder assertion. Extending the transverse cuts into the tube
gives local sections through the end circles.

\subsection{A quadratic model with a specified passage}\label{sec:quadratic}

To prescribe a common orbit of the two sheets for later
return constructions, we use a quadratic model. Let
$\theta\in\T$ and let $\lambda$ range over a fixed compact
interval. Consider
\begin{equation}\label{eq:model}
 \dot\theta=1,\quad \dot x=y+x^2/2,\quad \dot w=\eps,\quad
 \dot y=\eps[-(1+\lambda)x+\lambda w] .
\end{equation}
The fold is at $x=y=0$. On the surface $y=-x^2/2$ the fast
return has multiplier $e^x$ and the slow drifts are
$(-(1+\lambda)x+\lambda w,1)$. The two speeds are $1,\lambda$.
For $\lambda<0$ the solution $x=w$, $y=-w^2/2+\eps$ has the
strong direction. For $\lambda>1$ the same solution has the
weak direction.

To choose flow-invariant sheets in both cases, we set
$M=(y+x^2/2)/\eps$ and, for $w\ne0$, write $U=x/w$,
$\xi=\eps/w^2$. Multiplying the vector field in $(U,M,\xi)$
by $-1/w$ orients the motion towards the fold on either side.
The resulting equations are
\begin{equation}\label{eq:homogeneous}
 U'=\xi(U-M),\qquad M'=-(M-1-\lambda)U-\lambda,\qquad
 \xi'=2\xi^2 .
\end{equation}
These equations are the same on both sides. There is a
locally invariant graph $M=m_+(U,\xi,\lambda)$ near $U=1$,
$\xi=0$, of any required finite regularity, with
\begin{equation}\label{eq:modelgraph}
 m_+(U,0,\lambda)=1+\lambda-\lambda/U,\qquad
 m_+(1,\xi,\lambda)=1 .
\end{equation}
Consider the time-one map of \eqref{eq:homogeneous} with
$\lambda'=0$. The first graph in \eqref{eq:modelgraph}
consists of equilibria at $\xi=0$. At $U=1$ the derivative
has one stable multiplier $e^{-1}$ and three centre multipliers
equal to one. We apply Step~1 of Lemma~\ref{lem:chart} with
only a stable block, cutting off the nonlinear terms before
taking the time-one map. We can impose slope and height bounds
strictly below one. Small time images of the fixed graph then
remain small graphs invariant under the time-one map by
commutation. Uniqueness gives flow invariance.

The orbit $U=M=1$ with $\xi\ge0$ small stays nearby in negative
time and tends to $\xi=0$. With only a stable normal block,
bounded negative iterates suffice for zero deviation. This
proves the second identity. Local choices suffice near each
fixed $\lambda$.

We use the same graph on both sides and continue it inward
by the flow. On fixed bands of $|w|$ we obtain the regular slow
sheet $y=-x^2/2+\eps m_+(x/w,\eps/w^2,\lambda)$. Both sheets
contain the specified solution for all fast phases, giving a
passage cylinder. We use these same sheets to find additional
orbits near an integer $\lambda$ in Section~\ref{sec:select}.
% BEGIN ILLUSTRATION crossing
\par
In Figure~\ref{fig:crossing}(a) each cut at fixed $r$ gives
one point of the local intersection curve in
Theorem~\ref{thm:strong}. A passage hits $\Sigma$ once per
fast turn. In (b) we take $\lambda=-1$, $\eps=1/16$ in
\eqref{eq:model} and set $x=w=t/16$ in physical time $t$.
We plot the solution (solid) and the layer profile $y=-x^2/2$
(dashed) on the same vertical scale, dividing both by $1/16$.
For $\theta(0)=1/4$ the dots mark $t+1/4\equiv0\bmod 1$. Each open circle
at $\theta=1$ repeats the hit at $\theta=0$ below it.
As the initial phase varies, the orbits fill the shaded strip.
Identifying its upper and lower edges gives the annulus.

\begin{figure}[htbp]
\centering
% Generated by tools/curves.py. Coordinates are for drawing only.
\def\ccLayer{%
  (-6,-1.125) .. controls (-2,0.375) and (2,0.375) .. (6,-1.125)}
\def\ccFinite{%
  (-6,-0.125) .. controls (-2,1.375) and (2,1.375) .. (6,-0.125)}
\def\ccVisitDots{%
  \fill[Passage] (-5.25,0.1386719) circle (1.9pt);
  \fill[Passage] (-4.25,0.4355469) circle (1.9pt);
  \fill[Passage] (-3.25,0.6699219) circle (1.9pt);
  \fill[Passage] (-2.25,0.8417969) circle (1.9pt);
  \fill[Passage] (-1.25,0.9511719) circle (1.9pt);
  \fill[Passage] (-0.25,0.9980469) circle (1.9pt);
  \fill[Passage] (0.75,0.9824219) circle (1.9pt);
  \fill[Passage] (1.75,0.9042969) circle (1.9pt);
  \fill[Passage] (2.75,0.7636719) circle (1.9pt);
  \fill[Passage] (3.75,0.5605469) circle (1.9pt);
  \fill[Passage] (4.75,0.2949219) circle (1.9pt);
  \fill[Passage] (5.75,-0.0332031) circle (1.9pt);}
\def\ccVisitGuides{%
  \draw[cc grid] (-5.25,0.1386719)--(-5.25,-2.4444444);
  \draw[cc grid] (-4.25,0.4355469)--(-4.25,-2.4444444);
  \draw[cc grid] (-3.25,0.6699219)--(-3.25,-2.4444444);
  \draw[cc grid] (-2.25,0.8417969)--(-2.25,-2.4444444);
  \draw[cc grid] (-1.25,0.9511719)--(-1.25,-2.4444444);
  \draw[cc grid] (-0.25,0.9980469)--(-0.25,-2.4444444);
  \draw[cc grid] (0.75,0.9824219)--(0.75,-2.4444444);
  \draw[cc grid] (1.75,0.9042969)--(1.75,-2.4444444);
  \draw[cc grid] (2.75,0.7636719)--(2.75,-2.4444444);
  \draw[cc grid] (3.75,0.5605469)--(3.75,-2.4444444);
  \draw[cc grid] (4.75,0.2949219)--(4.75,-2.4444444);
  \draw[cc grid] (5.75,-0.0332031)--(5.75,-2.4444444);}
\def\ccCrossingPhase{%
  \draw[cc selected] (-6,0.25)--(-5.25,1);
  \draw[cc selected] (-5.25,0)--(-4.25,1);
  \draw[cc selected] (-4.25,0)--(-3.25,1);
  \draw[cc selected] (-3.25,0)--(-2.25,1);
  \draw[cc selected] (-2.25,0)--(-1.25,1);
  \draw[cc selected] (-1.25,0)--(-0.25,1);
  \draw[cc selected] (-0.25,0)--(0.75,1);
  \draw[cc selected] (0.75,0)--(1.75,1);
  \draw[cc selected] (1.75,0)--(2.75,1);
  \draw[cc selected] (2.75,0)--(3.75,1);
  \draw[cc selected] (3.75,0)--(4.75,1);
  \draw[cc selected] (4.75,0)--(5.75,1);
  \draw[cc selected] (5.75,0)--(6,0.25);
  \draw[Passage,fill=white,line width=.65pt] (-5.25,1) circle (1.75pt);
  \fill[Passage] (-5.25,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (-4.25,1) circle (1.75pt);
  \fill[Passage] (-4.25,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (-3.25,1) circle (1.75pt);
  \fill[Passage] (-3.25,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (-2.25,1) circle (1.75pt);
  \fill[Passage] (-2.25,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (-1.25,1) circle (1.75pt);
  \fill[Passage] (-1.25,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (-0.25,1) circle (1.75pt);
  \fill[Passage] (-0.25,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (0.75,1) circle (1.75pt);
  \fill[Passage] (0.75,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (1.75,1) circle (1.75pt);
  \fill[Passage] (1.75,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (2.75,1) circle (1.75pt);
  \fill[Passage] (2.75,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (3.75,1) circle (1.75pt);
  \fill[Passage] (3.75,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (4.75,1) circle (1.75pt);
  \fill[Passage] (4.75,0) circle (1.9pt);
  \draw[Passage,fill=white,line width=.65pt] (5.75,1) circle (1.75pt);
  \fill[Passage] (5.75,0) circle (1.9pt);}
\begin{tikzpicture}[cc plot]
\node[cc head] at (0,61) {(a) Fixed $r$ (schematic)};
\node[cc head] at (50,61) {(b) A trajectory and its phase shifts};
\draw[cc axis] (4,22)--(4,54) node[above,black] {$M$};
\draw[cc axis] (4,22)--(39,22) node[right,black] {$z/h$};
\draw[cc negative] (7,52) .. controls (11,46) and (16,41) .. (21,39)
     .. controls (26,37) and (32,34) .. (36,26);
\draw[cc positive] (7,26) .. controls (12,29) and (17,34) .. (21,39)
     .. controls (25,44) and (31,48) .. (36,51);
\fill (21,39) circle (2.4pt);
\draw[cc negative] (3,14)--(11,14);
\node[cc leg] at (13,14) {from $x<0$};
\draw[cc positive] (3,7)--(11,7);
\node[cc leg] at (13,7) {from $x>0$};
% Both axes in (b) have the same physical clock.
\begin{scope}[shift={(88,42)},x=5.1mm,y=9mm]
\draw[cc axes] (-6,-1.25)--(-6,1.25);
\node at (-6.72,1.58) {$y/\eps$};
\foreach \v in {-1,0,1}
  \draw[cc axes] (-6,\v)--++(-2pt,0) node[left,black] {$\v$};
\draw[cc grid] (-6,0)--(6,0);
\ccVisitGuides
\draw[cc model,dash pattern=on 3pt off 2pt] \ccLayer;
\draw[cc selected] \ccFinite;
\ccVisitDots
\node[fill=white] at (0,-.59) {layer};
\end{scope}
\begin{scope}[shift={(88,7)},x=5.1mm,y=13mm]
\fill[Passage!10] (-6,0) rectangle (6,1);
\draw[cc axes] (-6,1)--(-6,0)--(6,0)--(6,1);
\draw[cc guide] (-6,1)--(6,1);
\foreach \v in {0,1}
  \node[left] at (-6,\v) {$\v$};
\node at (-7.1,.5) {$\theta$};
\ccCrossingPhase
\foreach \t in {-6,-4,-2,0,2,4,6}
  \draw[cc axes] (\t,0)--++(0,-2pt) node[below,black] {$\t$};
\node[right=1pt] at (6,0) {$t$};
\end{scope}
\end{tikzpicture}
\caption{Transverse traces in (a) and the exact solution
$y=-w^2/2+\eps$ of \eqref{eq:model} in (b), with dots at fast section hits.}
\label{fig:crossing}
\end{figure}
% END ILLUSTRATION crossing
\section{Closing a cylinder and testing a single phase}\label{sec:return}

Take sections $\Pi^-$ and $\Pi^+$ transverse to the slow motion
at the ends of a passage cylinder. We first prescribe the entire
trace of a torus on $\Pi^-$. To test a single entry point we
then locate all complete orbits in a given return tube.

\subsection{The trace of a closed cylinder}

Let $C^\pm\subset\Pi^\pm$ be the end circles. The local
transition $L$ maps $C^-$ diffeomorphically onto $C^+$. Here $L$ acts
between slow cuts, whereas in Section~\ref{sec:passage} it
denotes the linearization on a fast section. Let $G$ take a
neighbourhood of $C^+$ back to $\Pi^-$. Throughout this section
a transition follows the flow to a transverse first hit with
positive finite $C^1$ hit time on an open neighbourhood of
the initial data used. Assume $GL$ is the first return to the
entrance section. We consider tori swept out by these trips
without extra visits. We fix $\eps>0$, allowing unbounded
trip times as $\eps\to0$.

\begin{proposition}\label{prop:matching}
There is an invariant torus containing the selected cylinder
on this itinerary, with entire entrance trace $C^-$, exactly
when
\begin{equation}\label{eq:match}
            G(C^+)=C^-,\qquad \deg(GL|_{C^-})=1 .
\end{equation}
If product coordinates $(\theta,\xi)$ centred on $C^-$
are defined along $G(C^+)$, the first condition is equivalent
to
\[
            \pi_\xi GL(\theta,0)=0\qquad(\theta\in\T).
\]
For disjoint oriented entrance circles $C_1,\ldots,C_m$,
a connected torus with exactly this trace exists on the
itinerary if and only if, for some single $m$-cycle $\sigma$,
\[
  GL(C_j)=C_{\sigma(j)}\quad(1\le j\le m),\qquad
  \prod_{j=1}^m\deg(GL|_{C_j}\colon C_j\to C_{\sigma(j)})=+1 .
\]
\end{proposition}

\begin{proof}
On an invariant torus the first return maps the trace into
itself. It is locally invertible by transversality and injective
by uniqueness of the first backward visit. The image of each
circle is open and closed in the circle containing it by local
invertibility and compactness. Hence the return permutes the
circles. For one circle the same argument proves the equivalence
with vanishing of the normal components.

Whenever the return permutes the circles, the first-return
segments form the suspension with hit time as roof function.
Flow uniqueness and the first-hit assumption identify only
consecutive endpoints. The transverse section gives smooth
flow coordinates at the seams. Each permutation cycle gives
one connected component, the mapping torus of a circle
diffeomorphism whose degree is the product along the cycle.
A reversing diffeomorphism gives a nonorientable surface.
A preserving one is isotopic to the identity by interpolation
of an increasing lift with the identity, so its mapping torus
is a torus. This proves necessity and sufficiency.
\end{proof}

\subsection{Bounds on the individual transitions}

For a single prescribed point we seek the rest of the trace by
a graph transform, as in \cite{HPS} and the derivative tests
of \cite[Theorem~16]{CZ}. To avoid large forward derivatives,
we prescribe expanding coordinates at the end of each leg and
contracting coordinates at the beginning.

Consider finitely many sections $\Pi_i$ indexed cyclically, with
coordinates $(\theta,s,u)\in\R/\Z\times B_s\times B_u$.
Both balls are closed unit balls of fixed finite-dimensional
normed spaces, possibly of dimension zero. The normal norm is
the maximum of the two norms. The widths in physical
coordinates may depend on $\eps$. On these boxes we impose
three conditions.

\bhead{(H1) First hits.}
Each leg ends at the transverse first hit of the next section.
The hit time is positive, finite and $C^1$ on an open
neighbourhood of the initial data used. A circuit is the first
return to its starting section. A complete orbit on the
itinerary traverses the prescribed legs in succession and
visits the boxes in both time directions.

\bhead{(H2) Coverage of the tube.}
With primes denoting terminal coordinates, write the leg
from $i$ to $i+1$ as
\begin{equation}\label{eq:cross}
      \theta'=f_i(\theta,s,u'),\qquad
      s'=a_i(\theta,s,u'),\qquad
      u=b_i(\theta,s,u').
\end{equation}
For every $(\theta,s,u')\in\T\times B_s\times B_u$
there must be exactly one such trip in the prescribed tube
with both endpoints in the boxes. Conversely, \eqref{eq:cross}
must describe every trip in the tube between these boxes.

\bhead{(H3) Regularity and bounds.}
The functions in \eqref{eq:cross} are $C^1$ on neighbourhoods
of the closed mixed boxes. Orient the charts so that the lifts
of $f_i$ are increasing of degree one in $\theta$.
Use common bounds
\begin{equation}\label{eq:blocks}
\begin{aligned}
  0<\alpha\le \partial_\theta f_i\le\beta,\qquad
      &\|D_{s,u'} f_i\|\le C,\\
 \|(a_i,b_i)(\theta,0,0)\|\le r,\qquad
      &\|\partial_\theta(a_i,b_i)\|\le E,\qquad
      \|D_{s,u'}(a_i,b_i)\|\le D .
\end{aligned}
\end{equation}
For a candidate slope $p>0$ with $Cp<\min(1,\alpha)$ put
\begin{equation}\label{eq:constants}
\begin{aligned}
 g&=\frac C{1-Cp},&
 m&=\frac{\alpha-Cp}{1+Cp},&
 M&=\frac{\beta+Cp}{1-Cp},\\
 m_-&=\min(1,m),& M_+&=\max(1,M),&
 J&=g M_+ .
\end{aligned}
\end{equation}

For graphs of slope at most $p$, the slope of the map from
initial to terminal phase lies between $m$ and $M$. We use
$g$ to bound the change in terminal phase as the graph varies
and $J$ to bound the change in angular derivative as the
slopes vary on a fixed graph.

Given a forward transition $P$, one can check (H2) by solving
the terminal $u'$ equation for $u$ and verifying coverage and
injectivity on the whole mixed box. When the block $P_{u',u}$
is invertible, implicit differentiation gives
\[
 D_{u'}b_i=P_{u',u}^{-1},\qquad
 D_s b_i=-P_{u',u}^{-1}P_{u',s}.
\]
The other derivatives follow by the chain rule. Confinement
between the endpoints requires a separate check of the
intervening trajectory.

We use $a_i$ to update the stable graph at the terminal phase
and $b_i$ to update the unstable graph at the initial phase.
The first task is to relate the two phases.

\begin{construction}
Let $H=(H_i)_i$ be a family of graphs $H_i=(S_i,U_i)$ over
$\T$ in the boxes, with Lipschitz constant at most $p$.
Given $\theta$, solve
\[
   \Theta_i(\theta)=f_i\big(\theta,S_i(\theta),
                              U_{i+1}(\Theta_i(\theta))\big).
\]
Put $w_i=(\theta,S_i(\theta),U_{i+1}(\Theta_i(\theta)))$ and set
$\mathcal T H=(\widetilde S,\widetilde U)$ by
\begin{equation}\label{eq:transform}
       \widetilde U_i(\theta)=b_i(w_i),\qquad
       \widetilde S_{i+1}(\Theta_i(\theta))=a_i(w_i).
\end{equation}
\end{construction}

The following bounds ensure that \eqref{eq:transform} is well
defined for every such family and converges under iteration.
The norm of a graph family is the supremum over all sections
and phases.

\begin{theorem}\label{thm:blocks}
Assume \textup{(H1)--(H3)} for the cyclic sections and mixed
transitions \eqref{eq:cross}. With the bounds
\eqref{eq:blocks} and constants \eqref{eq:constants}, suppose
that for some $p>0$
\begin{equation}\label{eq:bounds}
 \begin{gathered}
 r+D<1,\quad Cp<\min(1,\alpha),\qquad
                 E+DpM_+\le p m_-,\\
 q=D(1+pg)+pg<1,\qquad
               \frac{D(M_++pJ)+pJ}{m_-}<1 .
 \end{gathered}
\end{equation}
There is a unique family of graphs
$H=(H_i)_i$ over the phase in the boxes that the transitions
carry onto one another. They are $C^1$ of slope at most $p$.
Their suspension $\mathcal S$ is an embedded invariant two-torus.
For every complete flow orbit $\mathcal O$ on the prescribed
itinerary, the successive visits to each $\Pi_i$ form a
bi-infinite orbit of the first return map on the trace of
$\mathcal S$. We have
\[
 \mathcal O\cap\Pi_i\subseteq\mathcal S\cap\Pi_i
       =\operatorname{graph} H_i,\qquad \mathcal O\subseteq\mathcal S .
\]

With $H^{(0)}=0$, $H^{(j+1)}=\mathcal T H^{(j)}$ and
$R=\|H^{(1)}\|_\infty$ one has
\begin{equation}\label{eq:cert}
        \|H-H^{(j)}\|_\infty\le q^j R/(1-q),\qquad
        R/(1+q)\le\|H\|_\infty\le R/(1-q).
\end{equation}
A passage through $(\theta,0,0)$ on section $i$ lies on
this torus exactly when $H_i(\theta)=0$. Thus
$\|H_i^{(j)}(\theta)\|>q^jR/(1-q)$ excludes the entry
point from every torus following this itinerary.
The estimate controls the graphs on the sections.
\end{theorem}

\begin{proof}
We prove contraction of \eqref{eq:transform}, establish
regularity and then locate every complete orbit in the itinerary.

\bhead{Step 1. A contraction of graphs.}
In the uniform norm the graph families in the construction
form a complete metric space. On the lift, the right side of
the equation for $\Theta_i(\theta)$ contracts by $Cp$. The
solution commutes with integer translation. For
$\Delta\theta>0$ the increments of the lifts satisfy
\[
   (\alpha-Cp)\Delta\theta
      \le\Delta\Theta_i+Cp|\Delta\Theta_i|,\qquad
   |\Delta\Theta_i|\le(\beta+Cp)\Delta\theta+Cp|\Delta\Theta_i|.
\]
Since $Cp<1$, the first inequality implies $\Delta\Theta_i>0$.
Together the inequalities give $m\le\Delta\Theta_i/\Delta\theta\le M$.
Thus $\Theta_i$ is a bi-Lipschitz circle homeomorphism, and
both outputs in \eqref{eq:transform} are defined at every phase.
Their norms are at most $r+D$. As functions of $\theta$ the
two normal inputs have joint Lipschitz bound $pM_+$, so the
output slopes are bounded by $(E+DpM_+)/m_-$.

For two graph families at uniform distance $\Delta$, the difference
$\eta$ in terminal phases at fixed input satisfies
$\eta\le C(\Delta+p\eta)$, so $\eta\le g\Delta$. The normal
outputs at their respective arguments thus differ by at most
$D(1+pg)\Delta$. Comparing stable outputs at the same terminal
phase adds at most $pg\Delta$ by the slope bound. Hence the
transform contracts by $q$.

Since every $\Theta_i$ is onto, the transitions carry the fixed
graphs onto one another. Geometric summation gives the upper
bounds in \eqref{eq:cert}. The lower bound follows from
$R\le\|\mathcal T0-\mathcal T H\|_\infty+\|H\|_\infty$.

\bhead{Step 2. Continuous derivatives.}
We now hold the graph fixed and solve for its derivatives.
The differentiated equations define a transform on continuous
slope fields $(P_i,Q_i)$ of norm at most $p$. At phase $\theta$
let $P=P_i(\theta)$ and $Q=Q_{i+1}(\Theta_i(\theta))$ denote
the trial slopes. Evaluating all partial derivatives at $w_i$
and suppressing the leg index on $a,b,f$, we obtain the trial
angular derivative $\tau$ and the two output slopes
\[
 \begin{aligned}
 \tau&=(f_\theta+f_sP)/(1-f_{u'}Q),\\
 \widetilde Q_i(\theta)&=b_\theta+b_sP+b_{u'}Q\tau,\\
 \widetilde P_{i+1}(\Theta_i(\theta))&=
                (a_\theta+a_sP+a_{u'}Q\tau)/\tau .
 \end{aligned}
\]
Here $m\le\tau\le M$ and the output norm is at most
$(E+DpM_+)/m_-\le p$. For input fields differing by at
most $\Delta$, subtract the equations
$\tau=f_\theta+f_sP+f_{u'}Q\tau$. By the joint derivative
norm in \eqref{eq:blocks},
\[
 |\Delta\tau|\le C(M_+\Delta+p|\Delta\tau|),
       \qquad |\Delta\tau|\le J\Delta.
\]
The changes in $\widetilde Q_i$ and in the numerator
$a_\theta+a_sP+a_{u'}Q\tau$ are at most $D(M_++pJ)\Delta$.
Writing $A_1,A_2$ for the values of this numerator for the
two fields, we have
\[
 \left\|\frac{A_1}{\tau_1}-\frac{A_2}{\tau_2}\right\|
 \le \frac{\|A_1-A_2\|+p|\tau_1-\tau_2|}{m_-}
\]
since $\|A_2/\tau_2\|\le p$. The last inequality in
\eqref{eq:bounds} gives contraction. Because $\Theta_i$ and its
inverse preserve null sets, the transform is also a contraction
on essentially bounded measurable slope fields of norm at most
$p$. By the chain rule, the almost-everywhere derivatives of
the Lipschitz graphs form a fixed field there. They must agree
almost everywhere with the continuous fixed field. Absolute
continuity now gives $C^1$ regularity.

\bhead{Step 3. All complete orbits.}
On a complete orbit $\mathcal O$ let $\Delta$ be the supremum of normal
distances to the graphs at the phases of the visits. For a
leg starting at $\theta$, the distance $\eta$ of the terminal
phase from $\Theta_i(\theta)$ satisfies $\eta\le C(\Delta+p\eta)$,
so $\eta\le g\Delta$. By \eqref{eq:cross} the initial unstable
error is at most $D(1+pg)\Delta$ and the terminal stable error
at most $D(1+pg)\Delta+pg\Delta$. Each visit ends one leg and
begins the next, so $\Delta\le q\Delta$ and $\Delta=0$.
Thus each visit to $\Pi_i$ lies on the graph of $H_i$.
Since $Cp<1$, implicit differentiation on the fixed graphs
gives $C^1$ phase maps $\Theta_i$ with $\Theta_i'\ge m>0$.
Their composition around the circuit gives the first return
by (H1). As in Proposition~\ref{prop:matching}, the graphs
therefore suspend to an embedded torus with the stated traces.
By flow uniqueness every segment between successive visits
lies in this suspension. These segments cover $\mathcal O$
since the hit times on the compact graphs are bounded away from zero.
\end{proof}

Suppose the transitions depend continuously on a parameter
$\lambda$ in a closed ball $D_0$ of dimension $\dim B_s+\dim B_u$,
with the bounds uniform. Suppose also that a prescribed passage
starts at $(\theta,0,0)$ on section $i$ for each $\lambda$.
Fix $\theta$ and put $F_j(\lambda)=H^{(j)}_{i,\lambda}(\theta)$.
A parameter placing the passage on the torus exists if
\begin{equation}\label{eq:degree}
 \deg(F_j,\operatorname{int} D_0,0)\ne0,\qquad
 \inf_{\partial D_0}\|F_j\|>\frac{q^j}{1-q}\sup_{D_0}R .
\end{equation}
Uniform contraction gives continuous dependence of the graphs
on the parameter. By \eqref{eq:cert} the straight homotopy from
$F_j$ to $H_{i,\lambda}(\theta)$ avoids zero on the boundary.
The latter map thus has nonzero degree and vanishes at an
interior parameter. This argument tests one orbit. For a
prescribed single entrance circle the matching conditions
are \eqref{eq:match}.

\subsection{A finite certificate for one prescribed phase}

One iterate suffices to exclude all phases at one parameter
and to prove existence of a parameter for each prescribed
phase. For scalar $s,u$, $\lambda=(\lambda_1,\lambda_2)$,
$\|\lambda\|_\infty\le1/8$ and $d=1/128$, consider the return
\begin{equation}\label{eq:mixedexample}
\begin{aligned}
 f&=\theta+(s+u')/16,\\
 a&=\lambda_1+d\sin(2\pi\theta)+s/8+u'/16,\\
 b&=\lambda_2+d\cos(2\pi\theta)-s/16+u'/8 .
\end{aligned}
\end{equation}
These data specify a return map. An application to a tube
still requires control between hits. The map is a diffeomorphism
on $\T\times\R^2$. Indeed $b=u$ determines $u'$. For the
inverse, at fixed outputs we solve $a=s'$ for $s$ in terms of
$\theta$. The resulting angular lift has derivative
$1-\pi d\cos(2\pi\theta)>0$. On the mixed box both $a$ and
$b$ lie in the interiors of the unit intervals.

We may take
\[
 \alpha=\beta=1,\quad C=1/8,\quad D=3/16,\quad
 E=1/16,\quad p=1/4,\quad r=17/128 .
\]
Substitution gives $m=31/33$, $M=33/31$, $q=7/31$ and verifies
\eqref{eq:bounds}. The first iterate from zero is
\[
 H_\lambda^{(1)}(\theta)=
      \lambda+d(\sin(2\pi\theta),\cos(2\pi\theta)).
\]
At $\lambda=0$, $R=d$ and for every $\theta$
\[
 \|H_0^{(1)}(\theta)\|_\infty\ge d/\sqrt2>7d/24=qR/(1-q).
\]
Thus no point $(\theta,0,0)$ lies on the invariant graph
at this parameter.

Now fix $\theta$ and vary $\lambda$ in the square
$D_0=\{\|\lambda\|_\infty\le1/8\}$. The map
$F_1\colon\lambda\mapsto H_\lambda^{(1)}(\theta)$ is a
translation by a vector of norm at most $d$, so its degree
about zero is one. Moreover,
\[
 \inf_{\partial D_0}\|F_1\|_\infty\ge15/128
    >(7/24)(17/128)\ge \frac q{1-q}\sup_{D_0}R .
\]
By \eqref{eq:degree}, for each $\theta$ there is a parameter
$\lambda$ with $H_\lambda(\theta)=0$. No parameter works
for the whole circle, since invariance of the zero graph
would require $b(\theta,0,0)\equiv0$.
% BEGIN ILLUSTRATION certificate
\par
For the return \eqref{eq:mixedexample}, Figure~\ref{fig:certificate}
shows $(S^{(1)},U^{(1)})/d$ on two scales. The dashed square
about the origin represents the error bound \eqref{eq:cert}
in the maximum norm.
In (a) the circle misses this square. In (b) the boundary
$F_1(\partial D_0)/d$ winds once around the square in the
positive direction, giving the degree in \eqref{eq:degree}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[cc plot]
\node[cc head] at (0,61) {(a) Fixed $\lambda=0$};
\node[cc head] at (64,61) {(b) Fixed $\theta=0$};
\begin{scope}[shift={(26,32)},x=18mm,y=18mm]
\fill[Escape!16] (-.29166667,-.29166667) rectangle (.29166667,.29166667);
\draw[Escape,line width=.7pt,densely dashed]
     (-.29166667,-.29166667) rectangle (.29166667,.29166667);
\draw[cc axis] (-1.30,0)--(1.37,0);
\draw[cc axis] (0,-1.25)--(0,1.26);
% Split the two semicircles at 45-degree intervals.
\draw[cc selected,cc flow=.145] (0,1)
     arc (90:45:1) arc (45:0:1) arc (0:-45:1) arc (-45:-90:1);
\draw[cc selected,cc flow=.145] (0,-1)
     arc (-90:-135:1) arc (-135:-180:1) arc (-180:-225:1) arc (-225:-270:1);
\fill (0,0) circle (1.6pt) node[below right] {$0$};
\fill[Passage] (0,1) circle (2pt);
\fill[Passage] (1,0) circle (2pt);
\node[right] at (.04,1.135) {$\theta=0$};
\node[right] at (1.02,-.16) {$\theta=1/4$};
\node[left] at (0,-1.14) {$-1$};
\node[above left] at (-1.025,0) {$-1$};
\end{scope}
\begin{scope}[shift={(90,31)},x=1.125mm,y=1.125mm]
\fill[Escape!16] (-4.95833333,-4.95833333) rectangle (4.95833333,4.95833333);
\draw[Escape,line width=.7pt,densely dashed]
    (-4.95833333,-4.95833333) rectangle (4.95833333,4.95833333);
\draw[cc axis] (-21,0)--(21,0);
\draw[cc axis] (0,-19)--(0,21);
\draw[cc selected] (-16,-15) rectangle (16,17);
\draw[cc selected,cc arrow] (-12,-15)--(-6,-15);
\draw[cc selected,cc arrow] (16,5)--(16,11);
\draw[cc selected,cc arrow] (12,17)--(6,17);
\draw[cc selected,cc arrow] (-16,-4)--(-16,-10);
\fill (0,0) circle (1.6pt) node[below right] {$0$};
\node[right] at (0,19) {$17$};
\node[left] at (0,-17) {$-15$};
\node[above left] at (-16.15,0) {$-16$};
\node[above right] at (16.15,0) {$16$};
\end{scope}
\node at (26,4) {Error radius $7/24$};
\node at (90,4) {Error radius $119/24$};
\end{tikzpicture}
\caption{First iterate $(S^{(1)},U^{(1)})/d$ for $d=1/128$,
with (a) varying phase and (b) varying parameter on $\partial D_0$.}
\label{fig:certificate}
\end{figure}
% END ILLUSTRATION certificate
\section{Three tori at a single fold in five dimensions}\label{sec:bridge}

In the two families of Theorem~\ref{thm:bridge} the canards
reach a fixed exit circle, whereas the two shrinking tori stay
inside the local tube. We use this difference twice. First we
change the fate of the canards by perturbing the flow beyond
the exit. We then work on the fast section to prove that both
families have an attracting torus and a saddle torus near the
same fold.

\subsection{The fast feedback and the slow drift}

Besides the phase, we use a second fast angle $u$. On the
surface carrying the selected passages, $u$ will advance at
slow speed.

Let $u,\theta\in\T$ and $g\in\R$ be fast variables and
$(y,z)\in\R^2$ slow variables. Choose smooth periodic functions
$p,q$ with
\[
 p(u)=-u^2/4,\qquad q(u)=u^3/192
\]
near zero, and write $Y=y-p(u)$, $Z=z-q(u)$. With $j=3/4$
the equations near $(u,Y,Z,g)=(0,0,0,0)$ are
\begin{equation}\label{eq:bridge}
 \begin{aligned}
 \dot\theta &=1+(Y-g)\cos(2\pi\theta),\qquad
 \dot u=\eps+Y+g,\\
 \dot g&=Y-g+(Y-g)^2\sin(2\pi\theta),\\
 \dot y&=\eps\bigl[p'(u)+(Z+\mu)/2\bigr],\\
 \dot z&=\eps\bigl[q'(u)-Z+jY\bigr].
 \end{aligned}
\end{equation}
The phase and the transverse variables are coupled in both
directions. To extend the vector field globally,
let $0\le\xi\le1$ be a smooth cutoff in
$(u,Y,Z,g)$ equal to one on a smaller box, supported near the
reference point with $|u|<1/8$, $|g|<1/2$, $|Y-g|<1/2$.
Outside the support use
\begin{equation}\label{eq:flatreturn}
  \dot\theta=1,\quad \dot u=\eps,\quad \dot g=-g,\quad
     \dot y=\eps p'(u),\quad \dot z=\eps q'(u).
\end{equation}
We interpolate by adding $\xi$ times the difference between
\eqref{eq:bridge} and \eqref{eq:flatreturn} to
\eqref{eq:flatreturn}.
The resulting global field is complete at each fixed parameter,
since the added terms are bounded and the exterior field grows
at most linearly. At $\eps=0$ the exterior equation
\eqref{eq:flatreturn} has a neutral $u$ direction.

Both families in Theorem~\ref{thm:bridge} will have $\mu=0$.
We retain $\mu$ for now to locate the crossing. At $\eps=0$
the local cycles have period one, $y=p(u)$ and $g=0$, with
$z$ free. For fixed slow variables the transverse fast
linearization is
\[
        A_f=\begin{pmatrix}r&1\\ r&-1\end{pmatrix},
              \qquad r=-p'(u)=u/2 .
\]
Angular variations do not enter the transverse return derivative
on a cycle, since the transverse field and its phase derivative
both vanish there. The logarithm $x$ of the multiplier near
one satisfies
\begin{equation}\label{eq:ufast}
   x^2+(1-r)x-2r=0,\qquad
   u=\frac{2x(1+x)}{2+x}=x+x^2/2+O(x^3).
\end{equation}
The other exponent is $-1$ at the fold. There $A_f$ has right
and left null vectors $(1,0)^T$ and $(1,1)$. The pairing of
the left vector with the $y$ derivative $(1,1)^T$ of the fast
field is two. Since $(1,1)A_f=0$, the corresponding pairing
for the return is the integral of this constant over one turn.
Moreover $\dd x/\dd u=1$ at zero. This verifies
\eqref{eq:fasttest}. Without the feedback from $g$ to $\dot u$,
the small exponent would be $r$, with a different linear term.

In the physical slow coordinates $(\bar y,z)=(2y,z)$ the
surface is $\bar y=m_f(x)=-u(x)^2/2$. The integrated drifts
on it are
\begin{equation}\label{eq:fiveGH}
       G_c=-u+z-q(u)+\mu,\qquad H_c=q'(u)-z+q(u).
\end{equation}
In these physical coordinates the surface need not have the
quadratic form of Lemma~\ref{lem:chart}. Its regular drift in
$(x,z)$ is $(G_c/m_f',H_c)$. Since $m_f'(x)=-x+O(x^2)$,
multiplication by $1-e^x$ gives the same derivative at a folded
zero as in \eqref{eq:drift}. The folded zero is at $x=0$,
$z=-\mu$, with $A=-1$, $B=\mu$.

At an ordinary zero both drift components vanish, so
$u=q'(u)+\mu$ and $z=q'(u)+q(u)$. Hence $x=\mu+O(\mu^2)$.
The ordinary zero crosses the fold transversely, as in the
type II crossing of \cite[Definition~2.1]{Lu}. At $\mu=0$
the strong speed is one, the other zero, and $G_{c,z}=1$.
Thus Theorem~\ref{thm:strong} applies.

\subsection{The chosen passage and the change to its return}

We take $\mu=0$ from now on. First consider the field
interpolating \eqref{eq:bridge} and \eqref{eq:flatreturn}.
On the surface $Y=Z=g=0$, both vector fields used in the
interpolation satisfy
\[
     \dot u=\eps,\quad \dot\theta=1,\quad
     \dot y=\eps p'(u),\quad \dot z=\eps q'(u),\quad
     \dot g=0 .
\]
The surface is therefore invariant. Its local segment crosses
the fold in the strong direction, since $x=u+O(u^2)$ on the
layer and the speed at zero in slow time is one.
Fix a small $d>0$ in the region where the cutoff is one.
The cuts $u=-d$ and $u=d$ on the surface give transverse
circles $C^-$ and $C^+$, respectively. For each $\eps>0$
the first-hit maps are defined on open neighbourhoods of these
circles by compactness, transversality and the identity
$\dot u=\eps$ along the entire circuit. On the entrance circle
$u=-d$ the first return is the rotation $\theta\mapsto\theta+1/\eps$ modulo one.
Thus \eqref{eq:match} holds, and the suspension in
Proposition~\ref{prop:matching} is the full graph
\begin{equation}\label{eq:carrying}
   \{(\theta,u,g,y,z):(\theta,u)\in\T^2,\ g=0,\ y=p(u),\ z=q(u)\}.
\end{equation}
Its part with $|u|\le d$ is the selected cylinder. Each
half of a passage in it lasts slow time $d$.

% BEGIN ILLUSTRATION circuit
Figure~\ref{fig:circuit} follows one orbit on \eqref{eq:carrying}.
We take $d=1/16$ with the cutoff equal to one along the local
segment, and $\eps=3/19$ to separate the fast section hits.
Starting at $u=-d$ with phase $1/3$, we have
$\theta=1/3+(u+d)/\eps$ on the lift. The two ends of the trip
lie on the same circle $C^-$ at different phases.
Panel~(c) compares the ranges of $u$ for the three tori of
Theorem~\ref{thm:bridge} in the small-$\eps$ regime.

\begin{figure}[htb]
\centering
% Generated by tools/curves.py. Coordinates are for drawing only.
\def\ccCircuitPath{%
  (-0.0625,0.3333333)--(0.9375,6.6666667)}
\def\ccCircuitDots{%
  \draw[Passage,fill=white,line width=.7pt] (0.0427632,1) circle (1.9pt);
  \draw[Passage,fill=white,line width=.7pt] (0.2006579,2) circle (1.9pt);
  \draw[Passage,fill=white,line width=.7pt] (0.3585526,3) circle (1.9pt);
  \draw[Passage,fill=white,line width=.7pt] (0.5164474,4) circle (1.9pt);
  \draw[Passage,fill=white,line width=.7pt] (0.6743421,5) circle (1.9pt);
  \draw[Passage,fill=white,line width=.7pt] (0.8322368,6) circle (1.9pt);}
\def\ccCircuitPins{%
  \begin{scope}[shift={(-0.0625,0.3333333)}]\pinA\end{scope}
  \begin{scope}[shift={(0.0625,1.125)}]\pinB\end{scope}
  \begin{scope}[shift={(0.9375,6.6666667)}]\pinC\end{scope}}
\begin{tikzpicture}[cc plot]
\def\pinA{\fill[Passage] (0,0) circle (2.6pt);}
\def\pinB{\fill (0,0) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);}
\def\pinC{\draw[Passage,line width=1pt,fill=white] (0,0) ++(0,3.4pt)
           --++(3.4pt,-3.4pt)--++(-3.4pt,-3.4pt)--++(-3.4pt,3.4pt)--cycle;}
\node[cc head] at (0,96) {(a) Slow cuts};
\node[anchor=east] at (120,96) {$d=1/16,\quad\eps=3/19$};
\foreach \a/\sign/\value in {12/-/{1/3},60/+/{1/8},108/-/{2/3}}{
 \begin{scope}[shift={(\a,83)}]
  \draw[cc axes] (0,0) circle (8mm);
  \draw[cc axes] (7.2,0)--(8.8,0) node[right,black] {$0$};
  \draw[cc arrow,black!75] (150:8mm) arc[start angle=150,end angle=205,radius=8mm];
  \node at (0,0) {$C^{\sign}$};
  \node at (0,-11.8) {$\theta=\value$};
 \end{scope}
}
\begin{scope}[shift={(12,83)},shift={(120:8mm)}]\pinA\end{scope}
\begin{scope}[shift={(60,83)},shift={(45:8mm)}]\pinB\end{scope}
\begin{scope}[shift={(108,83)},shift={(240:8mm)}]\pinC\end{scope}
\draw[cc selected,cc arrow] (28,83)--(48,83) node[midway,above,black] {local $L$};
\draw[cc selected,cc arrow] (76,83)--(96,83) node[midway,above,black] {exterior $G$};
\node[cc head] at (0,64) {(b) Lifted phase $\theta$};
\node[anchor=east] at (120,64) {Open circles at integer phase};
\begin{scope}[shift={(15,27)},x=108mm,y=4.5mm]
\fill[Passage!11] (-.0625,0) rectangle (.0625,7);
\foreach \v in {0,1,2,3,4,5,6,7}{
  \draw[cc grid] (-.0625,\v)--(.9375,\v);
  \node[left=1pt] at (-.0625,\v) {$\v$};
}
\foreach \a/\value in {-.0625/{-d},.0625/{d},.9375/{1-d}}{
  \draw[cc axes] (\a,0)--(\a,7);
  \node[below=2pt] at (\a,0) {$\value$};
}
\draw[cc axes] (-.0625,0)--(.9375,0) node[above right,black] {$u$};
\draw[cc guide] (0,0)--(0,7);
\node[below=2pt] at (0,0) {$0$};
\draw[cc selected,cc flow=.657] \ccCircuitPath;
\ccCircuitDots
\ccCircuitPins
\node[fill=white] at (.30,5.5) {$\theta=1/3+(u+d)/\eps$};
\end{scope}
\node[cc head] at (0,17) {(c) Extent in $u$ for small $\eps>0$ in the first family};
\draw[cc selected] (8.25,9.8)--(8.25,11)--(116.25,11)--(116.25,9.8);
\node[anchor=east] at (116.25,7.5) {third torus, all $u$};
\draw[cc selected,line width=2pt] (8.25,5)--(21.75,5);
\node[right] at (24,5) {passage cylinder};
\draw[cc model] (12.5,.2)--(12.5,-2.2) (17.5,.2)--(17.5,-2.2);
\draw[cc guide] (12.5,-1)--(17.5,-1);
\node[right] at (24,-1) {both shrinking tori, bound $|u|=O(h)$};
\end{tikzpicture}
\caption{One circuit on \eqref{eq:carrying} at $\mu=0$.
Matching symbols in (a,b) mark the same visit.
The strip in (b) lifts the cylinder. The dashed bound in (c) is schematic.}
\label{fig:circuit}
\end{figure}
% END ILLUSTRATION circuit
\bhead{Maximality of the selected passages.}
Theorem~\ref{thm:strong} gives a transverse intersection for
a choice of sheets. To prove maximality here we need sheets
containing the specified segments for every phase. We first
choose the centre manifold and then the two regular sheets
within it.

On the extended fast section $\theta=0$ use coordinates
$(u,Y,Z,g,\mu,\eps)$ with $u$ locally lifted to $\R$.
On the plane $Y=Z=g=\mu=0$ the restricted map is the linear
shear $(u,\eps)\mapsto(u+\eps,\eps)$. It agrees there with
the linearization, so the plane lies in the linear centre
space. The cutoff in Step~1 of the proof of
Lemma~\ref{lem:chart} preserves the shear on the whole extended
plane because the nonlinear part vanishes there. The linear
hyperbolic coordinate is zero. Hence on every full orbit in
the plane the vertical deviation is bounded by the supremum
norm of the centre graph, even for an unbounded base orbit.
The two-sided deviation estimate in that step shows that the
centre graph contains the plane.

For $\mu=0$ and fixed small $\eps>0$ the plane intersects the
section slice in the line $Y=Z=g=0$. On the centre graph we
choose compact regular patches about subintervals of this line
in $-d<u<0$ and $0<u<d$. On slightly larger patches the
critical normal multiplier on the negative side and its inverse
on the positive side have modulus less than one. We therefore
iterate inward on both sides. On the unperturbed sheet the
base map is the identity.

We use $(u,Z)$ as base coordinates and $Y$ as normal coordinate
on the centre graph. These are valid coordinates since the
fast kernel has nonzero $u$ component and the slow coordinates
are independent. At $\eps=0$ the sheet $Y=0$ is invariant.
For all small $\eps$ the inward map on $Y=Z=0$ is the shift
$u\mapsto u\pm\eps$. We can thus write the inward map as
\[
 \begin{aligned}
    \Delta(u,Z)&=(\pm\eps,0)+Y A_0+\eps Z B_0,\\
    Y^+&=a_0(u,Z,Y,\eps)Y+\eps Z b_0(u,Z,\eps).
 \end{aligned}
\]
Indeed, after subtracting the values at $Y=0$, we use the
identities on the layer sheet and on the line to factor the
remaining terms. We shrink the patches so that $\sup|a_0|<1$.
In the coefficients we replace each argument by a smooth
bounded function that agrees with the identity on the smaller
patch and takes values in the larger one. We use the same
replacement of $Z$ in $\eps Z$, fixing zero. Keeping the
shift and the factors $Y$ unchanged preserves both normal
contraction at the layer sheet and translation on the entire
extended line.

On a graph with values and first derivatives $O(\eps)$,
the base derivative is $I+O(\eps)$ even if the derivative
with respect to $Y$ is of order one. Composing the normal
output with the inverse base map gives a graph transform that
contracts in value by $\sup|a_0|+O(\eps)$. For sufficiently
large constants the transform preserves the value bound and
then, using that bound, the first derivative bound.
We start the iteration at the zero graph. Differentiating the
transform twice gives a bound on the second derivatives in
$(u,Z)$ uniform in the iteration index. Thus the iterates are
relatively compact in $C^1$ on compact patches.

Each iterate contains $Z=Y=0$
because the base shift on that line is onto. The fixed sheets
and their exact continuations therefore contain the local
segment of the line. Flow between hits covers every phase of
the cylinder. Each passage traverses fixed regular subintervals
on both sides in positive slow times independent of $\eps$,
as required in Definition~\ref{def:pass}.

\bhead{The second family.}
Choose a smooth $\psi\ge0$ supported in $(1/4,1/2)$ with
$\psi\ge1$ on $[3/8,7/16]$. We add
$\eps e^{-1/(16\eps)}\psi(u)$ to $\dot g$ for $\eps>0$ and
extend the term by zero for $\eps\le0$. Every derivative is
bounded by the exponential times a fixed power of $1/\eps$,
so the perturbation is smooth and flat at zero. It vanishes
throughout the local tube.

Following any selected passage backwards, we reach $u=1/2$
with $g=0$. From there to $u=1/4$ we have $\dot u=\eps$
and a linear equation for $g$. Variation of constants gives
\[
     g(1/4)=-e^{-1/(16\eps)}
        \int_{1/4}^{1/2} e^{(s-1/4)/\eps}\psi(s)\,\dd s
        \ \le -\tfrac1{16} e^{1/(16\eps)} .
\]
For small $\eps$ we thus have $g(1/4)<-1$. Whenever $g<-1$
the cutoff vanishes for all $u$ and $\dot g\ge-g$.
It follows that $g$ stays below $-1$ and tends to $-\infty$
in backward time. Hence no compact invariant set contains
the passage.

Figure~\ref{fig:outside} compares the two continuations.
The phase circles project to points. In panel (a) both the
selected cylinder and the layer cycles project onto
$y=-u^2/4$. The signs of $x$ refer to the critical fast
direction of the layer cycles. The strip indicates only a
bound on $u$ for both small tori. Panels (b) and (c) use the
lift $d\le u\le1-d$ of the exterior arc.
In (c) we start at $C^-$ and follow the
orbit backwards, so the forcing acts before we reach $u=1/4$.
% Schematic only. Each marked C projects an entire phase circle.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\footnotesize, x=1cm,y=1cm,
   axis/.style={black!65,thin,-{Stealth[length=1.7mm]}},
   guide/.style={black!55,thin,densely dashed},
   flow/.style={Passage,line width=1.2pt},
   timeheads/.style={postaction={decorate},decoration={markings,
      mark=at position .23 with {\arrow{Stealth[length=2.6mm,width=2.3mm]}},
      mark=at position .76 with {\arrow{Stealth[length=2.6mm,width=2.3mm]}}}},
   title/.style={anchor=west,inner sep=0pt,font=\small\bfseries}]
% In (a), y=0 at the vertex. The strip only indicates a bound on u.
\node[title] at (0,.99) {(a) Both families};
\node[anchor=east] at (11.9,.99) {Selected passage, forward time};
\fill[Passage!15] (5.35,.24) rectangle (6.65,-1.89);
\draw[axis] (.42,-1.86)--(.42,.38) node[left,black] {$y$};
\draw[axis] (.26,0)--(11.65,0) node[right,black] {$u$};
\foreach \x/\s in {1/{-d},11/d}{
  \draw[guide] (\x,0)--(\x,-1.56);
  \draw (\x,-.065)--(\x,.065) node[above] {$\s$};
  \fill[Passage] (\x,-1.56) circle (2pt);
}
\draw[flow,timeheads] (1,-1.56) .. controls (4.333333,.52) and
         (7.666667,.52) .. (11,-1.56);
\fill[Passage] (6,0) circle (2.15pt) node[above=2pt,black] {fold at $u=0$};
\node[below] at (1,-1.56) {$C^-$};
\node[below] at (11,-1.56) {$C^+$};
\node[align=center] at (2.86,-1.49) {Contracting\\$x<0$};
\node[align=center] at (9.14,-1.49) {Expanding\\$x>0$};
\node[align=center] at (6,-1.13) {Both shrinking tori\\$|u|=O(h)$};
% Same exterior lift in (b) and (c). The ordinate in (c) is schematic.
\begin{scope}[shift={(0,-3.54)}]
\node[title] at (0,1.01) {(b) First family};
\node[anchor=east] at (11.9,1.01) {Exterior arc, forward time};
\draw[axis] (.42,-.46)--(.42,.43) node[left,black] {$g$};
\draw[axis] (.27,0)--(11.65,0) node[right,black] {$u$};
\node[left] at (.36,0) {$0$};
\draw[flow,timeheads] (1,0)--(11,0);
\fill[Passage] (1,0) circle (2pt) node[above=1pt,black] {$C^+$};
\fill[Passage] (11,0) circle (2pt) node[above=1pt,black] {$C^-$};
\node[below] at (1,0) {$d$};
\node[below] at (11,0) {$1-d$};
\node at (6,-.38) {$G(C^+)=C^-$};
\end{scope}
\begin{scope}[shift={(0,-5.65)}]
\node[title] at (0,1.01) {(c) Second family};
\node[anchor=east] at (11.9,1.01) {Exterior arc, backward time};
\fill[Escape!12] (3.22,.02) rectangle (6,-2.08);
\draw[guide] (3.22,0)--(3.22,-1.66);
\draw[guide] (6,0)--(6,-2.08);
\draw[axis] (.42,-2.14)--(.42,.43) node[left,black] {$g$};
\draw[axis] (.27,0)--(11.65,0) node[right,black] {$u$};
\draw[guide] (.42,-.97)--(3.65,-.97);
\node[left] at (.36,0) {$0$};
\node[left] at (.42,-.97) {$-1$};
\foreach \x/\s in {1/d,3.22/{1/4},6/{1/2},11/{1-d}}{
  \draw (\x,-.065)--(\x,.065) node[above] {$\s$};
}
\draw[flow,-{Stealth[length=2.6mm,width=2.3mm]}] (11,0)--(7.85,0);
\draw[flow] (7.86,0)--(6,0);
\fill[Passage] (11,0) circle (2pt) node[below=1pt,black] {$C^-$};
\draw[Escape,line width=1.2pt,-{Stealth[length=2.6mm,width=2.3mm]}]
  (6,0)--(5.68,0).. controls (4.45,0) and (3.76,-.27) .. (3.22,-1.66)
        .. controls (3.13,-1.9) and (3.06,-2.18) .. (3.00,-2.48);
\fill[Escape] (3.22,-1.66) circle (2.1pt);
\node[anchor=west] at (3.47,-1.66) {$g(1/4)<-1$};
\node[align=center] at (5.10,-.93) {forcing\\window};
\node[align=center] at (8.96,-1.48) {$\dot g\ge -g$ once $g<-1$\\
                $g\to-\infty$ as $t\to-\infty$};
\end{scope}
\end{tikzpicture}
\caption{Schematic projections at $\mu=0$ for small $\eps>0$,
with forward return in (b) and backward escape in (c).}
\label{fig:outside}
\end{figure}

\subsection{The two tori confined near the fold}

We now look for the two tori that remain in the region where
the families agree. Their location depends on the product of
the three multipliers near one. To compute its logarithm we
must account for the fourth transverse multiplier as well.

A stationary transverse state on the periodic branch satisfies
\[
  Y=g=-\eps/2,\qquad Z=q'(u)-j\eps/2,\qquad u=Z+\mu .
\]
These equations give a smooth nearby solution by the implicit
function theorem. Its period is one and its transverse variational
matrix is constant, since the sine term vanishes to second
order there. In the variables $(u,g,y,z)$ it is
\[
 D=\begin{pmatrix}
 r&1&1&0\\
 r&-1&1&0\\
 -\eps(1+q')/2&0&0&\eps/2\\
 \eps(q''+q'+jr)&0&\eps j&-\eps
 \end{pmatrix}.
\]
At $\mu=0$, $r=-j\eps/4+O(\eps^2)$. At zero the right and
left eigenvectors for $-1$ are $(-1,1,0,0)^T$ and $(0,1,-1,0)$,
with pairing one. Applying the change in $D$ to the right
vector and pairing with the left gives the first-order
correction to the simple fast exponent. We obtain
$-1-r-\eps/2+O(\eps^2)$. Subtracting this exponent from
$\tr D=r-1-\eps$ gives
\begin{equation}\label{eq:centresum}
  S(\eps)=-\tfrac{1+j}{2}\eps+O(\eps^2)
         =-\tfrac78\eps+O(\eps^2),
\end{equation}
where $S$ is the logarithm of the product of the three
multipliers near one. The term $-r-\eps/2$ in the fast exponent
therefore affects the central drift at its first nonzero order.

We use $(x,\bar y,z)$ as coordinates for the exact first
return on the three-dimensional centre slice, extending $x$
by \eqref{eq:ufast}. Indeed the projection to $(u,y,z)$ has
full rank on the centre space. The two slow differentials are
independent there, and the remaining fast eigenvector projects
to the $u$ direction. The fixed point $(x_*,\bar y_*,z_*)$
belongs to this slice. Since $\bar y,z$ are physical slow
coordinates, their increments have a factor $\eps$. At
$\eps=0$ the coefficients restrict on the cycle surface to
\eqref{eq:fiveGH}, with expansions
\begin{equation}\label{eq:fivejets}
 \begin{aligned}
 G_c&=-x+z-x^2/2+O(x^3),\\
 H_c&=-z+x^2/64+O(x^3).
 \end{aligned}
\end{equation}

To compare with Lu \cite[Eqs.~(2.3), (2.4) and (2.9)]{Lu},
use $(\bar y,z)=(2y,z)$, with $m_f''(0)=-1$, and take the
drifts per turn $(U,V)=(G_c,H_c)$ on the cycle surface.
Here $x$ uses the critical multiplier alone and $V_x(0)=0$.
In the expansion $U=-ax+ez+\gamma x^2+\cdots$,
$V=\beta z+\eta x^2+\cdots$, the limiting cubic combination is
\[
  L_{\rm Lu}=\frac{\gamma-2e\eta/\beta}{2a},\qquad
  L_{\rm Lu}=0\ \Longleftrightarrow\ \gamma=2e\eta/\beta .
\]
Lu assumes this cancellation in \cite[Proposition~6.4]{Lu}.
In our example \eqref{eq:fivejets} gives
\[
    (a,e,\beta,\gamma,\eta)=(1,1,-1,-1/2,1/64),\qquad
    L_{\rm Lu}=-15/64 .
\]
The local cubic coefficient alone does not locate the two
tori. We need the drift around entire ovals at positive
energies. To compute it we rescale about the fixed point by
\begin{equation}\label{eq:scale}
 (x,\bar y,z)=(x_*,\bar y_*,z_*)+(hR,h^2Y_2,h^2Z_2).
\end{equation}
The leading field for one step of length $h$ is
$(Y_2+R^2/2,-R,0)$. Its nonconstant closed planar orbits have
energies $\ell>0$ given by
\begin{equation}\label{eq:energy}
    \ell=-Y_2-\log(1-Y_2-R^2/2).
\end{equation}
Set $s=-Y_2-\ell$ on such an oval. Then
$R^2=2(\ell-V(s))$ with $V(s)=e^s-1-s$. Define
\begin{equation}\label{eq:integrals}
\begin{aligned}
 A_o(\ell)&=\int_{V(s)<\ell}\sqrt{\ell-V(s)}\,\dd s,&
 E_o(\ell)&=\int_{V(s)<\ell}e^{-s}\sqrt{\ell-V(s)}\,\dd s,\\
 m&=A_o/A_o',& Q&=1-A_o/E_o,\qquad
 \Phi=m/32-Q .
\end{aligned}
\end{equation}
Here $m,Q,\Phi$ are functions of $\ell$.
In Appendix~\ref{sec:ovals} we prove the following relation
between the limiting ovals and circles of the exact return.

\begin{lemma}\label{lem:ovals}
For the fast return of \eqref{eq:bridge} at $\mu=0$,
with data \eqref{eq:centresum} and \eqref{eq:fivejets},
every simple positive root of
\begin{equation}\label{eq:level}
                         \Phi(\ell)=-1/4
\end{equation}
gives an invariant circle for all sufficiently small $\eps>0$.
In \eqref{eq:scale} the circle is $O_{C^1}(h)$ from the oval
\eqref{eq:energy} at $Z_2=m(\ell)/64$, using a smooth angle
coordinate on a collar of that oval. It attracts in both transverse directions
within the centre slice if $\Phi'(\ell)<0$, and is of saddle
type there if $\Phi'(\ell)>0$.

The function $\Phi$ decreases to a single strict minimum
and then increases, with nonzero derivative off that minimum.
It extends to $\Phi(0)=0$ and tends to infinity. For $\ell>0$
we have $m\le 2\ell$ and $Q\ge\ell/(3+\ell)$.
\end{lemma}

The level in \eqref{eq:level} depends on the full variational
matrix. By \eqref{eq:centresum}, $S'(0)-\beta=-7/8+1=1/8$.
At a zero of the averaged field \eqref{eq:avfield} we have
$Z_2=m/64$ and
\[
             0=1/8+m/64-Q/2=1/8+\Phi/2 .
\]
Thus the correction from the fast exponent enters the level
$-1/4$ even though \eqref{eq:fivejets} uses only layer cycles.
To finish the proof of Theorem~\ref{thm:bridge}, observe that
\[
                \Phi(4)\le 8/32-4/7<-1/4 .
\]
By Lemma~\ref{lem:ovals} there are two simple positive roots,
one below $4$ and one above it. Figure~\ref{fig:ovals} shows
$\Phi$ as a function of $\sqrt\ell$, evaluated by quadrature
of \eqref{eq:integrals}. At each root we sample the limiting
oval at $(R,Y_2)=(\pm\sqrt{2(\ell-V(s))},-s-\ell)$.
The logarithm in \eqref{eq:energy} has argument $e^s>0$.
Near the top of the oval in panel~(c), this quantity is so
small that rounding $R$ and $Y_2$ to six decimal places can
give $1-Y_2-R^2/2\le0$. Panels (b) and (c) use different
scales and different values of $Z_2$. The normal types refer
to the resulting tori for small $\eps>0$.
% No finite-epsilon trajectories. The two lower panels have independent axes.
\begin{figure}[htbp]
\centering
% Generated by checks/figures.py --write. Numeric illustrations only.
\def\PlotPhi{\draw[diagnostic] plot coordinates {
  (0.000000,0.000000) (0.031250,-0.000458) (0.062500,-0.001830) (0.093750,-0.004113)
  (0.125000,-0.007303) (0.156250,-0.011391) (0.187500,-0.016370) (0.218750,-0.022227)
  (0.250000,-0.028950) (0.281250,-0.036524) (0.312500,-0.044931) (0.343750,-0.054153)
  (0.375000,-0.064169) (0.406250,-0.074955) (0.437500,-0.086488) (0.468750,-0.098741)
  (0.500000,-0.111685) (0.531250,-0.125292) (0.562500,-0.139528) (0.593750,-0.154362)
  (0.625000,-0.169759) (0.656250,-0.185682) (0.687500,-0.202095) (0.718750,-0.218958)
  (0.750000,-0.236231) (0.781250,-0.253874) (0.812500,-0.271844) (0.843750,-0.290099)
  (0.875000,-0.308594) (0.906250,-0.327287) (0.937500,-0.346132) (0.968750,-0.365083)
  (1.000000,-0.384097) (1.031250,-0.403128) (1.062500,-0.422130) (1.093750,-0.441060)
  (1.125000,-0.459873) (1.156250,-0.478526) (1.187500,-0.496976) (1.218750,-0.515182)
  (1.250000,-0.533104) (1.281250,-0.550702) (1.312500,-0.567940) (1.343750,-0.584782)
  (1.375000,-0.601196) (1.406250,-0.617149) (1.437500,-0.632612) (1.468750,-0.647559)
  (1.500000,-0.661966) (1.531250,-0.675811) (1.562500,-0.689075) (1.593750,-0.701742)
  (1.625000,-0.713798) (1.656250,-0.725233) (1.687500,-0.736039) (1.718750,-0.746211)
  (1.750000,-0.755746) (1.781250,-0.764645) (1.812500,-0.772910) (1.843750,-0.780547)
  (1.875000,-0.787563) (1.906250,-0.793969) (1.937500,-0.799775) (1.968750,-0.804996)
  (2.000000,-0.809647) (2.031250,-0.813744) (2.062500,-0.817306) (2.093750,-0.820351)
  (2.125000,-0.822901) (2.156250,-0.824974) (2.187500,-0.826594) (2.218750,-0.827780)
  (2.250000,-0.828556) (2.281250,-0.828942) (2.312500,-0.828960) (2.343750,-0.828631)
  (2.375000,-0.827977) (2.406250,-0.827017) (2.437500,-0.825770) (2.468750,-0.824257)
  (2.500000,-0.822494) (2.531250,-0.820499) (2.562500,-0.818290) (2.593750,-0.815880)
  (2.625000,-0.813285) (2.656250,-0.810518) (2.687500,-0.807593) (2.718750,-0.804520)
  (2.750000,-0.801312) (2.781250,-0.797978) (2.812500,-0.794527) (2.843750,-0.790968)
  (2.875000,-0.787309) (2.906250,-0.783557) (2.937500,-0.779718) (2.968750,-0.775798)
  (3.000000,-0.771802) (3.031250,-0.767734) (3.062500,-0.763600) (3.093750,-0.759402)
  (3.125000,-0.755144) (3.156250,-0.750828) (3.187500,-0.746458) (3.218750,-0.742035)
  (3.250000,-0.737562) (3.281250,-0.733040) (3.312500,-0.728470) (3.343750,-0.723855)
  (3.375000,-0.719195) (3.406250,-0.714490) (3.437500,-0.709743) (3.468750,-0.704952)
  (3.500000,-0.700121) (3.531250,-0.695247) (3.562500,-0.690333) (3.593750,-0.685378)
  (3.625000,-0.680383) (3.656250,-0.675348) (3.687500,-0.670273) (3.718750,-0.665159)
  (3.750000,-0.660005) (3.781250,-0.654811) (3.812500,-0.649579) (3.843750,-0.644307)
  (3.875000,-0.638996) (3.906250,-0.633646) (3.937500,-0.628256) (3.968750,-0.622828)
  (4.000000,-0.617361) (4.031250,-0.611854) (4.062500,-0.606309) (4.093750,-0.600724)
  (4.125000,-0.595101) (4.156250,-0.589438) (4.187500,-0.583737) (4.218750,-0.577996)
  (4.250000,-0.572216) (4.281250,-0.566397) (4.312500,-0.560539) (4.343750,-0.554642)
  (4.375000,-0.548705) (4.406250,-0.542730) (4.437500,-0.536715) (4.468750,-0.530661)
  (4.500000,-0.524568) (4.531250,-0.518436) (4.562500,-0.512264) (4.593750,-0.506053)
  (4.625000,-0.499803) (4.656250,-0.493514) (4.687500,-0.487185) (4.718750,-0.480817)
  (4.750000,-0.474410) (4.781250,-0.467963) (4.812500,-0.461477) (4.843750,-0.454951)
  (4.875000,-0.448386) (4.906250,-0.441782) (4.937500,-0.435138) (4.968750,-0.428455)
  (5.000000,-0.421733) (5.031250,-0.414971) (5.062500,-0.408169) (5.093750,-0.401328)
  (5.125000,-0.394448) (5.156250,-0.387528) (5.187500,-0.380568) (5.218750,-0.373569)
  (5.250000,-0.366530) (5.281250,-0.359452) (5.312500,-0.352334) (5.343750,-0.345177)
  (5.375000,-0.337980) (5.406250,-0.330744) (5.437500,-0.323467) (5.468750,-0.316152)
  (5.500000,-0.308796) (5.531250,-0.301401) (5.562500,-0.293966) (5.593750,-0.286492)
  (5.625000,-0.278978) (5.656250,-0.271424) (5.687500,-0.263831) (5.718750,-0.256198)
  (5.750000,-0.248525) (5.781250,-0.240812) (5.812500,-0.233060) (5.843750,-0.225268)
  (5.875000,-0.217436) (5.906250,-0.209565) (5.937500,-0.201654) (5.968750,-0.193703)
  (6.000000,-0.185712) (6.031250,-0.177681) (6.062500,-0.169611) (6.093750,-0.161501)
  (6.125000,-0.153351) (6.156250,-0.145161) (6.187500,-0.136931) (6.218750,-0.128662)
  (6.250000,-0.120352)
};}
\def\RootLow{0.774441}
\def\EnergyLow{0.5998}
\def\HeightLow{0.00915}
\def\PlotLow{\draw[ovalLow] plot coordinates {
  (0.000000,0.737412) (0.017939,0.737194) (0.035874,0.736540) (0.053802,0.735449)
  (0.071718,0.733923) (0.089619,0.731961) (0.107500,0.729566) (0.125359,0.726737)
  (0.143191,0.723475) (0.160992,0.719783) (0.178759,0.715661) (0.196487,0.711111)
  (0.214173,0.706134) (0.231813,0.700734) (0.249403,0.694911) (0.266938,0.688667)
  (0.284416,0.682007) (0.301832,0.674931) (0.319181,0.667443) (0.336461,0.659545)
  (0.353666,0.651242) (0.370794,0.642534) (0.387839,0.633427) (0.404798,0.623924)
  (0.421667,0.614028) (0.438441,0.603743) (0.455116,0.593074) (0.471688,0.582023)
  (0.488153,0.570596) (0.504507,0.558797) (0.520744,0.546630) (0.536861,0.534101)
  (0.552854,0.521213) (0.568717,0.507973) (0.584447,0.494384) (0.600039,0.480453)
  (0.615488,0.466184) (0.630790,0.451583) (0.645940,0.436657) (0.660933,0.421409)
  (0.675766,0.405848) (0.690432,0.389977) (0.704927,0.373804) (0.719246,0.357335)
  (0.733385,0.340576) (0.747338,0.323533) (0.761101,0.306214) (0.774668,0.288625)
  (0.788034,0.270772) (0.801194,0.252662) (0.814144,0.234303) (0.826877,0.215702)
  (0.839388,0.196865) (0.851673,0.177800) (0.863725,0.158515) (0.875540,0.139016)
  (0.887111,0.119311) (0.898434,0.099409) (0.909503,0.079316) (0.920312,0.059040)
  (0.930856,0.038589) (0.941128,0.017972) (0.951124,-0.002805) (0.960838,-0.023733)
  (0.970263,-0.044803) (0.979394,-0.066009) (0.988226,-0.087341) (0.996752,-0.108792)
  (1.004967,-0.130353) (1.012864,-0.152016) (1.020438,-0.173772) (1.027683,-0.195614)
  (1.034593,-0.217532) (1.041162,-0.239518) (1.047385,-0.261565) (1.053255,-0.283662)
  (1.058766,-0.305803) (1.063914,-0.327977) (1.068691,-0.350177) (1.073092,-0.372395)
  (1.077112,-0.394621) (1.080745,-0.416847) (1.083985,-0.439064) (1.086826,-0.461265)
  (1.089264,-0.483439) (1.091292,-0.505580) (1.092906,-0.527677) (1.094100,-0.549723)
  (1.094869,-0.571710) (1.095207,-0.593628) (1.095111,-0.615470) (1.094575,-0.637226)
  (1.093595,-0.658889) (1.092166,-0.680450) (1.090284,-0.701901) (1.087944,-0.723233)
  (1.085144,-0.744438) (1.081878,-0.765509) (1.078144,-0.786437) (1.073937,-0.807214)
  (1.069256,-0.827831) (1.064097,-0.848282) (1.058456,-0.868558) (1.052333,-0.888651)
  (1.045725,-0.908553) (1.038629,-0.928258) (1.031045,-0.947756) (1.022971,-0.967042)
  (1.014406,-0.986107) (1.005349,-1.004943) (0.995800,-1.023545) (0.985760,-1.041904)
  (0.975228,-1.060013) (0.964206,-1.077866) (0.952694,-1.095456) (0.940694,-1.112775)
  (0.928207,-1.129818) (0.915237,-1.146577) (0.901785,-1.163046) (0.887855,-1.179219)
  (0.873451,-1.195089) (0.858575,-1.210651) (0.843233,-1.225899) (0.827429,-1.240825)
  (0.811169,-1.255426) (0.794458,-1.269695) (0.777302,-1.283626) (0.759708,-1.297215)
  (0.741682,-1.310455) (0.723232,-1.323343) (0.704366,-1.335872) (0.685092,-1.348039)
  (0.665419,-1.359838) (0.645356,-1.371265) (0.624912,-1.382316) (0.604098,-1.392985)
  (0.582923,-1.403270) (0.561399,-1.413166) (0.539538,-1.422669) (0.517349,-1.431776)
  (0.494846,-1.440483) (0.472040,-1.448787) (0.448946,-1.456685) (0.425574,-1.464173)
  (0.401940,-1.471249) (0.378056,-1.477909) (0.353937,-1.484152) (0.329597,-1.489975)
  (0.305050,-1.495376) (0.280312,-1.500352) (0.255397,-1.504903) (0.230322,-1.509025)
  (0.205100,-1.512717) (0.179749,-1.515978) (0.154283,-1.518808) (0.128720,-1.521203)
  (0.103074,-1.523165) (0.077363,-1.524691) (0.051603,-1.525782) (0.025810,-1.526436)
  (0.000000,-1.526654) (-0.025810,-1.526436) (-0.051603,-1.525782) (-0.077363,-1.524691)
  (-0.103074,-1.523165) (-0.128720,-1.521203) (-0.154283,-1.518808) (-0.179749,-1.515978)
  (-0.205100,-1.512717) (-0.230322,-1.509025) (-0.255397,-1.504903) (-0.280312,-1.500352)
  (-0.305050,-1.495376) (-0.329597,-1.489975) (-0.353937,-1.484152) (-0.378056,-1.477909)
  (-0.401940,-1.471249) (-0.425574,-1.464173) (-0.448946,-1.456685) (-0.472040,-1.448787)
  (-0.494846,-1.440483) (-0.517349,-1.431776) (-0.539538,-1.422669) (-0.561399,-1.413166)
  (-0.582923,-1.403270) (-0.604098,-1.392985) (-0.624912,-1.382316) (-0.645356,-1.371265)
  (-0.665419,-1.359838) (-0.685092,-1.348039) (-0.704366,-1.335872) (-0.723232,-1.323343)
  (-0.741682,-1.310455) (-0.759708,-1.297215) (-0.777302,-1.283626) (-0.794458,-1.269695)
  (-0.811169,-1.255426) (-0.827429,-1.240825) (-0.843233,-1.225899) (-0.858575,-1.210651)
  (-0.873451,-1.195089) (-0.887855,-1.179219) (-0.901785,-1.163046) (-0.915237,-1.146577)
  (-0.928207,-1.129818) (-0.940694,-1.112775) (-0.952694,-1.095456) (-0.964206,-1.077866)
  (-0.975228,-1.060013) (-0.985760,-1.041904) (-0.995800,-1.023545) (-1.005349,-1.004943)
  (-1.014406,-0.986107) (-1.022971,-0.967042) (-1.031045,-0.947756) (-1.038629,-0.928258)
  (-1.045725,-0.908553) (-1.052333,-0.888651) (-1.058456,-0.868558) (-1.064097,-0.848282)
  (-1.069256,-0.827831) (-1.073937,-0.807214) (-1.078144,-0.786437) (-1.081878,-0.765509)
  (-1.085144,-0.744438) (-1.087944,-0.723233) (-1.090284,-0.701901) (-1.092166,-0.680450)
  (-1.093595,-0.658889) (-1.094575,-0.637226) (-1.095111,-0.615470) (-1.095207,-0.593628)
  (-1.094869,-0.571710) (-1.094100,-0.549723) (-1.092906,-0.527677) (-1.091292,-0.505580)
  (-1.089264,-0.483439) (-1.086826,-0.461265) (-1.083985,-0.439064) (-1.080745,-0.416847)
  (-1.077112,-0.394621) (-1.073092,-0.372395) (-1.068691,-0.350177) (-1.063914,-0.327977)
  (-1.058766,-0.305803) (-1.053255,-0.283662) (-1.047385,-0.261565) (-1.041162,-0.239518)
  (-1.034593,-0.217532) (-1.027683,-0.195614) (-1.020438,-0.173772) (-1.012864,-0.152016)
  (-1.004967,-0.130353) (-0.996752,-0.108792) (-0.988226,-0.087341) (-0.979394,-0.066009)
  (-0.970263,-0.044803) (-0.960838,-0.023733) (-0.951124,-0.002805) (-0.941128,0.017972)
  (-0.930856,0.038589) (-0.920312,0.059040) (-0.909503,0.079316) (-0.898434,0.099409)
  (-0.887111,0.119311) (-0.875540,0.139016) (-0.863725,0.158515) (-0.851673,0.177800)
  (-0.839388,0.196865) (-0.826877,0.215702) (-0.814144,0.234303) (-0.801194,0.252662)
  (-0.788034,0.270772) (-0.774668,0.288625) (-0.761101,0.306214) (-0.747338,0.323533)
  (-0.733385,0.340576) (-0.719246,0.357335) (-0.704927,0.373804) (-0.690432,0.389977)
  (-0.675766,0.405848) (-0.660933,0.421409) (-0.645940,0.436657) (-0.630790,0.451583)
  (-0.615488,0.466184) (-0.600039,0.480453) (-0.584447,0.494384) (-0.568717,0.507973)
  (-0.552854,0.521213) (-0.536861,0.534101) (-0.520744,0.546630) (-0.504507,0.558797)
  (-0.488153,0.570596) (-0.471688,0.582023) (-0.455116,0.593074) (-0.438441,0.603743)
  (-0.421667,0.614028) (-0.404798,0.623924) (-0.387839,0.633427) (-0.370794,0.642534)
  (-0.353666,0.651242) (-0.336461,0.659545) (-0.319181,0.667443) (-0.301832,0.674931)
  (-0.284416,0.682007) (-0.266938,0.688667) (-0.249403,0.694911) (-0.231813,0.700734)
  (-0.214173,0.706134) (-0.196487,0.711111) (-0.178759,0.715661) (-0.160992,0.719783)
  (-0.143191,0.723475) (-0.125359,0.726737) (-0.107500,0.729566) (-0.089619,0.731961)
  (-0.071718,0.733923) (-0.053802,0.735449) (-0.035874,0.736540) (-0.017939,0.737194)
} -- cycle;}
\def\RootHigh{5.744005}
\def\EnergyHigh{32.9936}
\def\HeightHigh{0.37500}
\def\PlotHigh{\draw[ovalHigh] plot coordinates {
  (0.000000,1.000000) (0.042579,0.999093) (0.085158,0.996374) (0.127734,0.991842)
  (0.170307,0.985498) (0.212876,0.977342) (0.255440,0.967375) (0.297998,0.955599)
  (0.340549,0.942013) (0.383091,0.926621) (0.425624,0.909422) (0.468147,0.890419)
  (0.510659,0.869614) (0.553158,0.847008) (0.595645,0.822604) (0.638116,0.796404)
  (0.680573,0.768411) (0.723012,0.738627) (0.765435,0.707055) (0.807839,0.673698)
  (0.850224,0.638560) (0.892588,0.601644) (0.934930,0.562953) (0.977250,0.522491)
  (1.019547,0.480262) (1.061819,0.436270) (1.104065,0.390520) (1.146285,0.343015)
  (1.188477,0.293761) (1.230641,0.242762) (1.272774,0.190023) (1.314878,0.135548)
  (1.356949,0.079345) (1.398988,0.021416) (1.440993,-0.038230) (1.482963,-0.099590)
  (1.524898,-0.162657) (1.566796,-0.227425) (1.608656,-0.293887) (1.650477,-0.362038)
  (1.692259,-0.431870) (1.734000,-0.503378) (1.775699,-0.576553) (1.817355,-0.651390)
  (1.858968,-0.727880) (1.900535,-0.806017) (1.942057,-0.885793) (1.983532,-0.967200)
  (2.024960,-1.050231) (2.066338,-1.134877) (2.107667,-1.221130) (2.148945,-1.308982)
  (2.190171,-1.398424) (2.231344,-1.489449) (2.272464,-1.582046) (2.313529,-1.676208)
  (2.354538,-1.771924) (2.395490,-1.869187) (2.436385,-1.967986) (2.477221,-2.068311)
  (2.517997,-2.170155) (2.558713,-2.273505) (2.599367,-2.378353) (2.639958,-2.484689)
  (2.680486,-2.592501) (2.720949,-2.701781) (2.761346,-2.812516) (2.801677,-2.924698)
  (2.841941,-3.038313) (2.882136,-3.153353) (2.922261,-3.269805) (2.962316,-3.387659)
  (3.002300,-3.506903) (3.042212,-3.627526) (3.082050,-3.749515) (3.121814,-3.872860)
  (3.161502,-3.997548) (3.201115,-4.123568) (3.240650,-4.250906) (3.280107,-4.379552)
  (3.319485,-4.509492) (3.358784,-4.640714) (3.398001,-4.773205) (3.437136,-4.906953)
  (3.476189,-5.041945) (3.515158,-5.178167) (3.554042,-5.315607) (3.592840,-5.454251)
  (3.631552,-5.594086) (3.670177,-5.735099) (3.708713,-5.877275) (3.747159,-6.020602)
  (3.785516,-6.165064) (3.823781,-6.310650) (3.861954,-6.457343) (3.900034,-6.605131)
  (3.938020,-6.753999) (3.975911,-6.903933) (4.013706,-7.054918) (4.051404,-7.206939)
  (4.089005,-7.359982) (4.126508,-7.514033) (4.163911,-7.669076) (4.201213,-7.825097)
  (4.238415,-7.982080) (4.275514,-8.140010) (4.312510,-8.298872) (4.349403,-8.458651)
  (4.386190,-8.619332) (4.422872,-8.780898) (4.459447,-8.943335) (4.495915,-9.106626)
  (4.532275,-9.270756) (4.568525,-9.435710) (4.604665,-9.601470) (4.640694,-9.768022)
  (4.676612,-9.935348) (4.712416,-10.103434) (4.748108,-10.272263) (4.783684,-10.441818)
  (4.819146,-10.612084) (4.854491,-10.783043) (4.889720,-10.954680) (4.924830,-11.126977)
  (4.959822,-11.299919) (4.994695,-11.473488) (5.029447,-11.647667) (5.064078,-11.822441)
  (5.098587,-11.997792) (5.132973,-12.173704) (5.167235,-12.350158) (5.201373,-12.527139)
  (5.235385,-12.704629) (5.269272,-12.882611) (5.303031,-13.061068) (5.336662,-13.239983)
  (5.370165,-13.419339) (5.403539,-13.599117) (5.436782,-13.779302) (5.469895,-13.959875)
  (5.502875,-14.140819) (5.535723,-14.322117) (5.568438,-14.503751) (5.601019,-14.685704)
  (5.633464,-14.867958) (5.665774,-15.050496) (5.697947,-15.233300) (5.729983,-15.416352)
  (5.761881,-15.599635) (5.793640,-15.783131) (5.825259,-15.966822) (5.856738,-16.150691)
  (5.888076,-16.334720) (5.919272,-16.518892) (5.950326,-16.703188) (5.981236,-16.887590)
  (6.012002,-17.072082) (6.042623,-17.256644) (6.073098,-17.441261) (6.103427,-17.625912)
  (6.133609,-17.810582) (6.163644,-17.995251) (6.193529,-18.179903) (6.223266,-18.364519)
  (6.252852,-18.549082) (6.282288,-18.733573) (6.311573,-18.917976) (6.340705,-19.102272)
  (6.369685,-19.286443) (6.398511,-19.470472) (6.427183,-19.654341) (6.455700,-19.838033)
  (6.484061,-20.021528) (6.512267,-20.204811) (6.540315,-20.387864) (6.568206,-20.570667)
  (6.595938,-20.753205) (6.623512,-20.935459) (6.650926,-21.117412) (6.678179,-21.299046)
  (6.705272,-21.480344) (6.732203,-21.661288) (6.758971,-21.841862) (6.785577,-22.022046)
  (6.812019,-22.201825) (6.838297,-22.381180) (6.864410,-22.560095) (6.890358,-22.738552)
  (6.916139,-22.916534) (6.941754,-23.094024) (6.967201,-23.271005) (6.992480,-23.447460)
  (7.017590,-23.623371) (7.042531,-23.798722) (7.067301,-23.973496) (7.091901,-24.147676)
  (7.116330,-24.321245) (7.140586,-24.494186) (7.164669,-24.666484) (7.188579,-24.838120)
  (7.212314,-25.009080) (7.235875,-25.179345) (7.259259,-25.348900) (7.282467,-25.517729)
  (7.305497,-25.685815) (7.328349,-25.853142) (7.351021,-26.019693) (7.373513,-26.185454)
  (7.395824,-26.350407) (7.417951,-26.514537) (7.439895,-26.677829) (7.461654,-26.840265)
  (7.483226,-27.001831) (7.504609,-27.162512) (7.525802,-27.322291) (7.546803,-27.481153)
  (7.567610,-27.639084) (7.588219,-27.796067) (7.608630,-27.952087) (7.628838,-28.107130)
  (7.648840,-28.261181) (7.668633,-28.414224) (7.688212,-28.566246) (7.707573,-28.717231)
  (7.726710,-28.867164) (7.745618,-29.016032) (7.764291,-29.163820) (7.782720,-29.310514)
  (7.800899,-29.456099) (7.818818,-29.600562) (7.836466,-29.743888) (7.853834,-29.886065)
  (7.870908,-30.027077) (7.887674,-30.166912) (7.904118,-30.305556) (7.920222,-30.442996)
  (7.935968,-30.579219) (7.951335,-30.714210) (7.966300,-30.847958) (7.980837,-30.980450)
  (7.994920,-31.111672) (8.008518,-31.241612) (8.021598,-31.370257) (8.034124,-31.497596)
  (8.046055,-31.623615) (8.057350,-31.748303) (8.067962,-31.871648) (8.077839,-31.993638)
  (8.086928,-32.114260) (8.095169,-32.233504) (8.102499,-32.351358) (8.108849,-32.467810)
  (8.114148,-32.582850) (8.118315,-32.696466) (8.121268,-32.808647) (8.122919,-32.919383)
  (8.123174,-33.028662) (8.121931,-33.136475) (8.119088,-33.242810) (8.114532,-33.347658)
  (8.108148,-33.451009) (8.099813,-33.552852) (8.089400,-33.653178) (8.076777,-33.751977)
  (8.061805,-33.849239) (8.044343,-33.944956) (8.024243,-34.039117) (8.001353,-34.131715)
  (7.975518,-34.222739) (7.946578,-34.312182) (7.914372,-34.400034) (7.878736,-34.486287)
  (7.839502,-34.570933) (7.796502,-34.653963) (7.749569,-34.735370) (7.698535,-34.815146)
  (7.643230,-34.893283) (7.583491,-34.969773) (7.519153,-35.044610) (7.450057,-35.117786)
  (7.376047,-35.189293) (7.296973,-35.259126) (7.212690,-35.327276) (7.123061,-35.393739)
  (7.027956,-35.458506) (6.927257,-35.521573) (6.820851,-35.582933) (6.708640,-35.642580)
  (6.590536,-35.700508) (6.466463,-35.756712) (6.336360,-35.811186) (6.200179,-35.863925)
  (6.057887,-35.914925) (5.909468,-35.964179) (5.754921,-36.011683) (5.594262,-36.057434)
  (5.427524,-36.101425) (5.254759,-36.143654) (5.076036,-36.184116) (4.891442,-36.222807)
  (4.701085,-36.259723) (4.505088,-36.294861) (4.303594,-36.328218) (4.096766,-36.359790)
  (3.884783,-36.389574) (3.667842,-36.417567) (3.446158,-36.443767) (3.219962,-36.468171)
  (2.989504,-36.490777) (2.755045,-36.511582) (2.516864,-36.530585) (2.275253,-36.547784)
  (2.030516,-36.563177) (1.782970,-36.576762) (1.532942,-36.588538) (1.280768,-36.598505)
  (1.026794,-36.606661) (0.771371,-36.613005) (0.514856,-36.617537) (0.257611,-36.620257)
  (0.000000,-36.621163) (-0.257611,-36.620257) (-0.514856,-36.617537) (-0.771371,-36.613005)
  (-1.026794,-36.606661) (-1.280768,-36.598505) (-1.532942,-36.588538) (-1.782970,-36.576762)
  (-2.030516,-36.563177) (-2.275253,-36.547784) (-2.516864,-36.530585) (-2.755045,-36.511582)
  (-2.989504,-36.490777) (-3.219962,-36.468171) (-3.446158,-36.443767) (-3.667842,-36.417567)
  (-3.884783,-36.389574) (-4.096766,-36.359790) (-4.303594,-36.328218) (-4.505088,-36.294861)
  (-4.701085,-36.259723) (-4.891442,-36.222807) (-5.076036,-36.184116) (-5.254759,-36.143654)
  (-5.427524,-36.101425) (-5.594262,-36.057434) (-5.754921,-36.011683) (-5.909468,-35.964179)
  (-6.057887,-35.914925) (-6.200179,-35.863925) (-6.336360,-35.811186) (-6.466463,-35.756712)
  (-6.590536,-35.700508) (-6.708640,-35.642580) (-6.820851,-35.582933) (-6.927257,-35.521573)
  (-7.027956,-35.458506) (-7.123061,-35.393739) (-7.212690,-35.327276) (-7.296973,-35.259126)
  (-7.376047,-35.189293) (-7.450057,-35.117786) (-7.519153,-35.044610) (-7.583491,-34.969773)
  (-7.643230,-34.893283) (-7.698535,-34.815146) (-7.749569,-34.735370) (-7.796502,-34.653963)
  (-7.839502,-34.570933) (-7.878736,-34.486287) (-7.914372,-34.400034) (-7.946578,-34.312182)
  (-7.975518,-34.222739) (-8.001353,-34.131715) (-8.024243,-34.039117) (-8.044343,-33.944956)
  (-8.061805,-33.849239) (-8.076777,-33.751977) (-8.089400,-33.653178) (-8.099813,-33.552852)
  (-8.108148,-33.451009) (-8.114532,-33.347658) (-8.119088,-33.242810) (-8.121931,-33.136475)
  (-8.123174,-33.028662) (-8.122919,-32.919383) (-8.121268,-32.808647) (-8.118315,-32.696466)
  (-8.114148,-32.582850) (-8.108849,-32.467810) (-8.102499,-32.351358) (-8.095169,-32.233504)
  (-8.086928,-32.114260) (-8.077839,-31.993638) (-8.067962,-31.871648) (-8.057350,-31.748303)
  (-8.046055,-31.623615) (-8.034124,-31.497596) (-8.021598,-31.370257) (-8.008518,-31.241612)
  (-7.994920,-31.111672) (-7.980837,-30.980450) (-7.966300,-30.847958) (-7.951335,-30.714210)
  (-7.935968,-30.579219) (-7.920222,-30.442996) (-7.904118,-30.305556) (-7.887674,-30.166912)
  (-7.870908,-30.027077) (-7.853834,-29.886065) (-7.836466,-29.743888) (-7.818818,-29.600562)
  (-7.800899,-29.456099) (-7.782720,-29.310514) (-7.764291,-29.163820) (-7.745618,-29.016032)
  (-7.726710,-28.867164) (-7.707573,-28.717231) (-7.688212,-28.566246) (-7.668633,-28.414224)
  (-7.648840,-28.261181) (-7.628838,-28.107130) (-7.608630,-27.952087) (-7.588219,-27.796067)
  (-7.567610,-27.639084) (-7.546803,-27.481153) (-7.525802,-27.322291) (-7.504609,-27.162512)
  (-7.483226,-27.001831) (-7.461654,-26.840265) (-7.439895,-26.677829) (-7.417951,-26.514537)
  (-7.395824,-26.350407) (-7.373513,-26.185454) (-7.351021,-26.019693) (-7.328349,-25.853142)
  (-7.305497,-25.685815) (-7.282467,-25.517729) (-7.259259,-25.348900) (-7.235875,-25.179345)
  (-7.212314,-25.009080) (-7.188579,-24.838120) (-7.164669,-24.666484) (-7.140586,-24.494186)
  (-7.116330,-24.321245) (-7.091901,-24.147676) (-7.067301,-23.973496) (-7.042531,-23.798722)
  (-7.017590,-23.623371) (-6.992480,-23.447460) (-6.967201,-23.271005) (-6.941754,-23.094024)
  (-6.916139,-22.916534) (-6.890358,-22.738552) (-6.864410,-22.560095) (-6.838297,-22.381180)
  (-6.812019,-22.201825) (-6.785577,-22.022046) (-6.758971,-21.841862) (-6.732203,-21.661288)
  (-6.705272,-21.480344) (-6.678179,-21.299046) (-6.650926,-21.117412) (-6.623512,-20.935459)
  (-6.595938,-20.753205) (-6.568206,-20.570667) (-6.540315,-20.387864) (-6.512267,-20.204811)
  (-6.484061,-20.021528) (-6.455700,-19.838033) (-6.427183,-19.654341) (-6.398511,-19.470472)
  (-6.369685,-19.286443) (-6.340705,-19.102272) (-6.311573,-18.917976) (-6.282288,-18.733573)
  (-6.252852,-18.549082) (-6.223266,-18.364519) (-6.193529,-18.179903) (-6.163644,-17.995251)
  (-6.133609,-17.810582) (-6.103427,-17.625912) (-6.073098,-17.441261) (-6.042623,-17.256644)
  (-6.012002,-17.072082) (-5.981236,-16.887590) (-5.950326,-16.703188) (-5.919272,-16.518892)
  (-5.888076,-16.334720) (-5.856738,-16.150691) (-5.825259,-15.966822) (-5.793640,-15.783131)
  (-5.761881,-15.599635) (-5.729983,-15.416352) (-5.697947,-15.233300) (-5.665774,-15.050496)
  (-5.633464,-14.867958) (-5.601019,-14.685704) (-5.568438,-14.503751) (-5.535723,-14.322117)
  (-5.502875,-14.140819) (-5.469895,-13.959875) (-5.436782,-13.779302) (-5.403539,-13.599117)
  (-5.370165,-13.419339) (-5.336662,-13.239983) (-5.303031,-13.061068) (-5.269272,-12.882611)
  (-5.235385,-12.704629) (-5.201373,-12.527139) (-5.167235,-12.350158) (-5.132973,-12.173704)
  (-5.098587,-11.997792) (-5.064078,-11.822441) (-5.029447,-11.647667) (-4.994695,-11.473488)
  (-4.959822,-11.299919) (-4.924830,-11.126977) (-4.889720,-10.954680) (-4.854491,-10.783043)
  (-4.819146,-10.612084) (-4.783684,-10.441818) (-4.748108,-10.272263) (-4.712416,-10.103434)
  (-4.676612,-9.935348) (-4.640694,-9.768022) (-4.604665,-9.601470) (-4.568525,-9.435710)
  (-4.532275,-9.270756) (-4.495915,-9.106626) (-4.459447,-8.943335) (-4.422872,-8.780898)
  (-4.386190,-8.619332) (-4.349403,-8.458651) (-4.312510,-8.298872) (-4.275514,-8.140010)
  (-4.238415,-7.982080) (-4.201213,-7.825097) (-4.163911,-7.669076) (-4.126508,-7.514033)
  (-4.089005,-7.359982) (-4.051404,-7.206939) (-4.013706,-7.054918) (-3.975911,-6.903933)
  (-3.938020,-6.753999) (-3.900034,-6.605131) (-3.861954,-6.457343) (-3.823781,-6.310650)
  (-3.785516,-6.165064) (-3.747159,-6.020602) (-3.708713,-5.877275) (-3.670177,-5.735099)
  (-3.631552,-5.594086) (-3.592840,-5.454251) (-3.554042,-5.315607) (-3.515158,-5.178167)
  (-3.476189,-5.041945) (-3.437136,-4.906953) (-3.398001,-4.773205) (-3.358784,-4.640714)
  (-3.319485,-4.509492) (-3.280107,-4.379552) (-3.240650,-4.250906) (-3.201115,-4.123568)
  (-3.161502,-3.997548) (-3.121814,-3.872860) (-3.082050,-3.749515) (-3.042212,-3.627526)
  (-3.002300,-3.506903) (-2.962316,-3.387659) (-2.922261,-3.269805) (-2.882136,-3.153353)
  (-2.841941,-3.038313) (-2.801677,-2.924698) (-2.761346,-2.812516) (-2.720949,-2.701781)
  (-2.680486,-2.592501) (-2.639958,-2.484689) (-2.599367,-2.378353) (-2.558713,-2.273505)
  (-2.517997,-2.170155) (-2.477221,-2.068311) (-2.436385,-1.967986) (-2.395490,-1.869187)
  (-2.354538,-1.771924) (-2.313529,-1.676208) (-2.272464,-1.582046) (-2.231344,-1.489449)
  (-2.190171,-1.398424) (-2.148945,-1.308982) (-2.107667,-1.221130) (-2.066338,-1.134877)
  (-2.024960,-1.050231) (-1.983532,-0.967200) (-1.942057,-0.885793) (-1.900535,-0.806017)
  (-1.858968,-0.727880) (-1.817355,-0.651390) (-1.775699,-0.576553) (-1.734000,-0.503378)
  (-1.692259,-0.431870) (-1.650477,-0.362038) (-1.608656,-0.293887) (-1.566796,-0.227425)
  (-1.524898,-0.162657) (-1.482963,-0.099590) (-1.440993,-0.038230) (-1.398988,0.021416)
  (-1.356949,0.079345) (-1.314878,0.135548) (-1.272774,0.190023) (-1.230641,0.242762)
  (-1.188477,0.293761) (-1.146285,0.343015) (-1.104065,0.390520) (-1.061819,0.436270)
  (-1.019547,0.480262) (-0.977250,0.522491) (-0.934930,0.562953) (-0.892588,0.601644)
  (-0.850224,0.638560) (-0.807839,0.673698) (-0.765435,0.707055) (-0.723012,0.738627)
  (-0.680573,0.768411) (-0.638116,0.796404) (-0.595645,0.822604) (-0.553158,0.847008)
  (-0.510659,0.869614) (-0.468147,0.890419) (-0.425624,0.909422) (-0.383091,0.926621)
  (-0.340549,0.942013) (-0.297998,0.955599) (-0.255440,0.967375) (-0.212876,0.977342)
  (-0.170307,0.985498) (-0.127734,0.991842) (-0.085158,0.996374) (-0.042579,0.999093)
} -- cycle;}
\begin{tikzpicture}[font=\footnotesize,
   axis/.style={black!70,thin},
   gridline/.style={black!28,thin},
   diagnostic/.style={black!83,line width=1.0pt,line join=round},
   ovalLow/.style={OvalA,line width=1.1pt,line join=round},
   ovalHigh/.style={OvalS,line width=1.1pt,dash pattern=on 4pt off 1.75pt,
                    line join=round},
   title/.style={anchor=west,inner sep=0pt,font=\small\bfseries}]
\node[title] at (0,.90) {(a) The two roots of $\Phi(\ell)=-1/4$};
\begin{scope}[shift={(1.26,0)},x=1.58cm,y=3.5cm]
\draw[axis] (0,-.95)--(0,.04) (0,0)--(6.32,0);
\node at (-.41,.11) {$\Phi(\ell)$};
\node[right] at (6.32,0) {$\sqrt{\ell}$};
\foreach \x in {0,...,6}{
  \draw[axis] (\x,0)--++(0,2pt) node[above,black] {$\x$};
}
\foreach \y/\s in {-.25/{-1/4},-.5/{-1/2},-.75/{-3/4}}{
  \draw[axis] (0,\y)--++(-2pt,0) node[left,black] {$\s$};
}
\draw[gridline] (0,-.5)--(6.25,-.5) (0,-.75)--(6.25,-.75);
\draw[black!72,densely dashed] (0,-.25)--(6.25,-.25);
\PlotPhi
\fill[OvalA] (\RootLow,-.25) circle (2.85pt)
  node[above right=2pt,black] {$\ell\approx\EnergyLow$};
\draw[OvalS,line width=1.2pt,fill=white] (\RootHigh,-.25)
    ++(0,3.4pt) -- ++(3.4pt,-3.4pt) -- ++(-3.4pt,-3.4pt)
                 -- ++(-3.4pt,3.4pt) -- cycle;
\node[above left=3pt] at (\RootHigh,-.25) {$\ell\approx\EnergyHigh$};
\end{scope}
\fill[OvalA] (.17,-3.99) circle (2.85pt);
\node[title] at (.44,-3.99) {(b) Attracting torus};
\draw[OvalS,line width=1.2pt,fill=white] (6.31,-3.99)
    ++(0,3.4pt) -- ++(3.4pt,-3.4pt) -- ++(-3.4pt,-3.4pt)
                 -- ++(-3.4pt,3.4pt) -- cycle;
\node[title] at (6.61,-3.99) {(c) Saddle torus};
\node at (3.06,-4.48) {$Z_2\approx\HeightLow$};
\node at (9.25,-4.48) {$Z_2\approx\HeightHigh$};
\begin{scope}[shift={(3.13,-6.15)},x=1.80cm,y=1.25cm]
\draw[gridline] (-1.3,0)--(1.3,0) (0,-1.75)--(0,.95);
\draw[axis] (-1.3,.95) node[above,black] {$Y_2$}--(-1.3,-1.75)
   --(1.3,-1.75) node[right,black] {$R$};
\foreach \x in {-1,0,1}{
  \draw[axis] (\x,-1.75)--++(0,-2pt) node[below,black] {$\x$};}
\foreach \y/\s in {-1.5/{-1.5},-1/{-1},-.5/{-0.5},0/0,.5/{0.5}}{
  \draw[axis] (-1.3,\y)--++(-2pt,0) node[left,black] {$\s$};}
\PlotLow
\end{scope}
\begin{scope}[shift={(9.31,-5.2)},x=.26cm,y=.0815cm]
\draw[gridline] (-9,0)--(9,0) (0,-38.5)--(0,3);
\draw[axis] (-9,3) node[above,black] {$Y_2$}--(-9,-38.5)
  --(9,-38.5) node[right,black] {$R$};
\foreach \x in {-8,-4,0,4,8}{
  \draw[axis] (\x,-38.5)--++(0,-2pt) node[below,black] {$\x$};}
\foreach \y in {-36,-24,-12,0}{
  \draw[axis] (-9,\y)--++(-2pt,0) node[left,black] {$\y$};}
\PlotHigh
\end{scope}
\end{tikzpicture}
\caption{Numerical samples of the level test and the two limiting ovals
for $\mu=0$ in rescaled section coordinates.}
\label{fig:ovals}
\end{figure}

\bhead{Normal stability in the full system.}
The circles are disjoint for small $h$. Each has an additional
contracting fast direction. Indeed the derivative on the
one-dimensional quotient by the centre slice converges uniformly
to $e^{-1}$ on the shrinking circles, since the slice and the
map are $C^1$ through $\eps=0$. This contraction dominates
the rates in the centre slice, which tend to one in scaled
coordinates.

To lift the contracting direction, split the derivative along
the circle into the tangent space of the slice and a complementary
line, writing it as
$\left(\begin{smallmatrix}A&B\\0&C\end{smallmatrix}\right)$.
In the circle coordinates of Appendix~\ref{sec:exactcircle},
\eqref{eq:normalized}--\eqref{eq:circlemap}, we have
$\|A^{-1}\|=1+o(1)$ and $\|C\|\to e^{-1}$. A lift of slope
$K$ is invariant if $K=A^{-1}((K\circ P)C-B)$. The right side
contracts continuous slopes for each sufficiently small fixed
$h$, giving the required contracting direction.

On each circle the angular map is close to the identity in
oval coordinates, so it has degree one. Suspending the two
circles gives two tori. To transfer the normal estimates to
the flow, we take the quotient of the ambient tangent space
by the tangent plane of the torus. On the section this is the
section tangent space modulo the circle tangent. Differentiating
the return time contributes a multiple of the flow direction,
which vanishes in the quotient. The normal action between
successive hits is therefore exactly the one computed on the
section.

The return times are bounded above and away from zero, and
the flow derivative and its inverse are bounded between hits.
Thus normal contraction and expansion persist in physical time.
In the attracting case, uniform contraction of the normal
derivative and continuity imply that some iterate contracts
distances to the circle in a sufficiently small section tube.

By \eqref{eq:scale} the two circles are $O(h)$ from the
reference point on the section. Smooth dependence over each
fast turn gives the same distance bound from the reference
cycle, in particular $|u|=O(h)$ as in Figure~\ref{fig:outside}(a).
Both tori therefore shrink to this cycle and are unaffected
by the change on $1/4<u<1/2$.
The torus \eqref{eq:carrying} covers all $u$ and is distinct
from both. This proves Theorem~\ref{thm:bridge}.\qed
\section{An exponentially close torus and exact closure}\label{sec:forced}

In Theorem~\ref{thm:bridge} the perturbed passages escape in
backward time. Can a torus stay exponentially close to the
cylinder's interior and miss every passage? We show that it
can, then restore exact closure by adjusting the forcing on
two disjoint arcs.

\subsection{A cylinder through a folded saddle}

On $\T^2\times\R^2$ let $\theta,z\in\T$ and $x,y\in\R$,
with $\dot\theta=1$ and $\dot z=\eps$. The slow angle $z$
measures progress around the circuit. Choose a smooth periodic
function $\chi$ with $\chi(z)=z$ on $|z|\le d$, $0<d<1/4$.
We measure displacements from a reference graph by writing
\begin{equation}\label{eq:reference}
     x_*=\chi(z),\quad y_*=-\chi(z)^2/2+\eps\chi'(z),\qquad
     U=x-x_*,\quad V=y-y_* .
\end{equation}
For a constant $b>0$ consider the system
\begin{equation}\label{eq:forced}
 \dot U=\mathcal A(\theta,z,U,V)+f(\theta,z),\qquad
 \dot V=\eps b U .
\end{equation}
At each fixed $\eps>0$ take smooth data with
$\mathcal A(\theta,z,0,0)=0$ and the following global bounds
uniform in $\eps$,
\begin{equation}\label{eq:monotone}
        |\mathcal A_U|\le M,\qquad 0<m\le\mathcal A_V\le M ,
\end{equation}
where $m,M$ are positive constants. In a fixed tube about
$U=V=0$ on $|z|\le d$ prescribe
\[
            \mathcal A=z U+U^2/2+V,\qquad f=0 .
\]
For instance, outside the tube we may cut off the quadratic
term in $U$ smoothly while keeping the linear term in $V$.
On the rest of the circuit we allow arbitrary phase dependence
subject to \eqref{eq:monotone}.

In the local tube the original equations read
\[
  \dot x=y+x^2/2,\qquad
  \dot y=\eps[-z+b(x-z)],\qquad \dot z=\eps,\quad\dot\theta=1 .
\]
On the frozen cycles $y=-x^2/2$, the log multiplier is $x$
and $(G_c,H_c)=(bx-(1+b)z,1)$. Thus $A=b$, $B=-1-b$ and
$(k,l)=(1,-1-b)$. In Section~\ref{sec:quadratic} this corresponds
to $w=z$, $\lambda=-1-b$. We choose the sheets
\eqref{eq:modelgraph}. Their common solution $x=z$,
$y=-z^2/2+\eps$ is the segment $U=V=0$ in \eqref{eq:reference}.
It exists for every fixed $\eps>0$. For sufficiently small
$\eps$ the sheets reach fixed regular patches, so each phase at
$z=0$ specifies a maximal passage in Definition~\ref{def:pass}.
Here and in Section~\ref{sec:circuits}, $U$ denotes the
displacement in \eqref{eq:reference}.

\subsection{The invariant torus and its distance from the cylinder}

Let $D=\partial_\theta+\eps\partial_z$ and $F=\|f\|_\infty$.
We seek a graph over the entire $(\theta,z)$ torus.
Eliminating $U$ gives a scalar equation along the base flow.
We use a maximum principle to locate every compact invariant set.

\begin{theorem}\label{thm:forced}
For each fixed $\eps>0$ system \eqref{eq:forced} with
\eqref{eq:monotone} has a smooth invariant graph
$(U_f,V_f)$ containing every compact invariant set. It is the
only embedded invariant two-torus. For $0<\eps\le1$,
\begin{equation}\label{eq:boundsforced}
       \|V_f\|_\infty\le F/m,\qquad
       \|U_f\|_\infty\le C F/\eps .
\end{equation}
If also $F\le c\eps$ for a sufficiently small fixed $c>0$,
the graph stays in the prescribed tube over $|z|\le d$,
and for some $\gamma>0$ independent of $\eps$ we have
\begin{equation}\label{eq:exp}
 \begin{aligned}
 |V_f(\theta,z)|&\le (F/m)
                   \exp[-\gamma(d^2-z^2)/(2\eps)]
                                &&(|z|\le d),\\
 |U_f(\theta,z)|&\le C(F/\eps)
                   \exp[-\gamma(d^2-z^2)/(2\eps)]
                                &&(|z|\le d/2).
 \end{aligned}
\end{equation}
If $f\ge0$ and is strictly positive for all phases on some open
return arc, then $V_f<0$ everywhere. In this case the torus misses
every point of the selected cylinder. There also exist nonzero return
forcings of arbitrarily small size for which the whole selected
cylinder lies on the torus.
\end{theorem}

\begin{proof}
We first invert a scalar operator and use continuation to find
the graph. We then estimate the difference on the local arc
and determine when the torus misses the cylinder.

\bhead{Step 1. The inverse along the torus flow.}
Let $X$ be the space of continuous functions with continuous
derivatives $D V,D^2 V$ along the base flow, with the sum of
the three supremum norms. This is a Banach space by integration
on each flow line. For continuous coefficients $|a|\le M$,
$m\le c_1\le M$, consider
\[
          L V=D^2 V-a DV-\eps b c_1 V .
\]
At a positive maximum or negative minimum of $V$ we have
$DV=0$ and $D^2V$ has the opposite weak sign to $V$.
Hence $\|V\|\le\|L V\|/(\eps b m)$ in the supremum norm.
For fixed small $t>0$, Taylor's formula along the flow gives
\[
       \|DV\|\le 2\|V\|/t+(t/2)\|D^2V\|.
\]
Substituting $D^2V=LV+aDV+\eps b c_1 V$ and choosing $tM<1$,
we can absorb the term in $\|DV\|$. We obtain an $X$ norm
bound of $C\|LV\|/\eps$ for $0<\eps\le1$ and a finite multiple
of $\|LV\|$ for each fixed $\eps>0$.

For $a=0$, $c_1=m$ the inverse is convolution along each orbit
with $-e^{-\sqrt{\eps bm}|t|}/(2\sqrt{\eps bm})$.
The kernel and its first derivative are integrable, and the
equation gives continuity of $D^2V$. Along the line segment
from these coefficients to the given ones the estimates are
uniform. Invertibility is open by the Neumann series and closed
by the same series with the uniform inverse bound. Thus $L$
is an isomorphism from $X$ onto the continuous functions.

\bhead{Step 2. The nonlinear solution and uniqueness.}
We solve
\begin{equation}\label{eq:pde}
 D^2 V=\eps b\bigl[\mathcal A(\theta,z,DV/(\eps b),V)+f\bigr].
\end{equation}
The linearization of the left side minus the right side is
$L$ with $a=\mathcal A_U$, $c_1=\mathcal A_V$. With forcing
$\lambda f$, we continue the zero solution from $\lambda=0$
by the implicit function theorem. Step~1 applied to the
differentiated equation with right side $\eps b f$ bounds
the $\lambda$ derivative uniformly in $X$. Thus the solution
has a limit in $X$ at any finite endpoint, and continuation
reaches $\lambda=1$.

The difference of two solutions satisfies the homogeneous
equation with coefficients obtained by averaging
$\mathcal A_U,\mathcal A_V$ along the segment between the
arguments. These coefficients satisfy the same bounds, so
Step~1 gives uniqueness. Translating the data in both base
variables gives a smooth family of equations from $X$ to the
continuous functions. By uniqueness and the implicit function
theorem the translates of the solution depend smoothly on the
translation in $X$. Evaluation at a point gives a smooth graph
$V_f$, with $U_f=DV_f/(\eps b)$. Step~1 with mean coefficients
from zero gives \eqref{eq:boundsforced}.

On a compact invariant set consider the maximum of
$V-V_f(\theta,z)$. At a positive maximum, $\dot V-DV_f=0$
implies $U=U_f$. The second derivative of the difference
along the orbit is then at least $\eps b m(V-V_f)>0$, a
contradiction. The argument at a minimum gives the opposite
inequality. Thus $V=V_f$ along every such orbit, and
differentiation gives $U=U_f$. Any embedded invariant two-torus
is open in the graph by equality of dimensions and closed by
compactness. Since the graph is connected, the two coincide.

\bhead{Step 3. An interior barrier.}
Choose $c$ small enough for \eqref{eq:boundsforced} to place
the graph in the local tube. On $|z|\le d$ equation \eqref{eq:pde}
becomes
\[
    \mathcal P V:=D^2 V-z DV-\eps b V-(DV)^2/(2\eps b)=0 .
\]
Let $W=(F/m)e^{\gamma(z^2-d^2)/(2\eps)}$ with
$0<\gamma<\min(1,b)$. The linear part on $W$ is
$-[(b-\gamma)\eps+\gamma(1-\gamma)z^2] W$.
Thus $\mathcal P W\le0$. Since $W/\eps\le c/m$, taking
$c$ small ensures $\mathcal P(-W)\ge0$ as well.
At $z=\pm d$, \eqref{eq:boundsforced} gives the boundary values
\[
          -W=-F/m\le V_f(\theta,\pm d)\le F/m=W.
\]
At an interior positive maximum of $V_f-W$, the linear and
quadratic terms in the first derivative cancel. The second
derivative of the difference is nonpositive, so the zeroth-order
term gives $\mathcal P V_f-\mathcal P W<0$, a contradiction.
Comparison with $-W$ gives the lower bound.

For $|z|\le d/2$ let $V(t)=V_f(\theta+t,z+\eps t)$ on
$0\le t\le t_0=d/2$. Since $\eps\le1$, this arc stays in
$|z+\eps t|\le d$. We have $\ddot V=a(t)\dot V+\eps b V$,
where $a(t)=z+\eps t+U_f(\theta+t,z+\eps t)/2$ satisfies
$|a(t)|\le A$ by \eqref{eq:boundsforced}. With
$K(t)=\exp(\int_0^t a(s)\,\dd s)$ we integrate
$(\dot V/K)'=\eps b V/K$ and then $\dot V$ to obtain
\[
 V(t_0)-V(0)=\dot V(0)\int_0^{t_0}K(t)\,\dd t
      +O\bigl(\eps t_0^2\max_{[0,t_0]}|V|\bigr).
\]
Since $e^{-At_0}\le K\le e^{At_0}$, the integral is at least
$t_0 e^{-At_0}$. Also $W(z+\eps t)=W(z)e^{\gamma(zt+\eps t^2/2)}$.
Thus $\eps b|U_f(\theta,z)|=|\dot V(0)|\le C\max|V|\le C'W(z)$,
which proves \eqref{eq:exp}.

\bhead{Step 4. Containment and exclusion.}
If $f\ge0$, a positive maximum of $V_f$ contradicts
\eqref{eq:pde}. At a zero of $V_f$ we would also have $DV_f=0$.
Along the forward orbit from this point, $(V_f,DV_f)$ solves
a linear system with mean coefficients, matrix
$\left(\begin{smallmatrix}0&1\\ \eps b c_1&a\end{smallmatrix}\right)$
and forcing $(0,\eps b f)$. Both off-diagonal entries are
positive. By the integral equation the nonnegative quadrant
is invariant, and both coordinates become positive after
the orbit crosses an arc of strictly positive forcing. This
contradicts $V_f\le0$.

To obtain containment, choose a nonzero smooth $V$ supported
in the return arc and set
\[
       f=D^2V/(\eps b)-\mathcal A(\theta,z,DV/(\eps b),V).
\]
For example, $V=\eps^4\psi(\theta,z)$ with fixed nonzero
smooth compactly supported $\psi$ gives $F=O(\eps^3)$.
The solution for this forcing is the prescribed $V$.
Uniqueness excludes zero forcing, and the graph contains the
entire selected cylinder.
\end{proof}

\subsection{Two separated controls give exact closure}

For a given forcing on the return, we now seek corrections
that restore the zero normal state after one circuit. We lift
the slow coordinate to $0\le z\le1$ between consecutive visits
to the central cut. Choose disjoint compact intervals
$J_1<J_0<J_2$ in $(d,1-d)$ in order of increasing $z$.
Let $f_0$ be supported in $J_0$ in its slow argument. For
$i=1,2$ let $\psi_i\ge0$ be smooth, supported in $J_i$, with
$\int\psi_i\,\dd z>0$. The two strengths may depend on the
starting phase $\theta_0$. We set
\begin{equation}\label{eq:control}
       f(\theta,z)=f_0(\theta,z)+
             \sum_{i=1}^2 \lambda_i(\theta-z/\eps)\psi_i(z).
\end{equation}
On the supports we use the indicated lift of $z$, so the
forcing vanishes smoothly across the seam. We construct the
phase-dependent controls separately for each positive $\eps$.

\begin{theorem}\label{thm:compensate}
Under \eqref{eq:monotone}, for each $0<\eps\le1$ there is a unique
pair of smooth periodic strengths in \eqref{eq:control} for which
the entire selected cylinder closes on a torus. They satisfy
\begin{equation}\label{eq:controlcost}
          \max_i\|\lambda_i\|_\infty
                     \le C\|f_0\|_\infty ,
\end{equation}
with $C$ independent of $\eps$. For fixed $\mathcal A,\psi_1,\psi_2$ the same bound
holds for differences of strengths in terms of differences
of $f_0$.
Each strength is strictly negative at any starting phase for
which $z\mapsto f_0(\theta_0+z/\eps,z)$ is nonnegative
and not identically zero.
The order in \eqref{eq:controlcost} is sharp.
If $f_0$ and $\mathcal A$ are independent of the fast angle,
two constants suffice.
If $\|f_0\|\le c_0\eps$ for small $c_0$, the closed torus
is in the tube of Theorem~\ref{thm:forced}.
\end{theorem}

\begin{proof}
We solve the two endpoint conditions for each phase, with a
bound uniform in the duration of the trip.

\bhead{Step 1. Independence of the endpoint conditions.}
Starting at $U=V=0$, $z=0$ with phase $\theta_0$, we require
$(V,\dot V)=0$ at $T=1/\eps$. The phase in the controls stays
constant. Bounded normal derivatives give smooth dependence of
the endpoint on the two strengths. A variation $\mathcal X$
of $(V,\dot V)$, or a finite difference with mean derivatives,
satisfies
\begin{equation}\label{eq:positive}
     \dot{\mathcal X}=\begin{pmatrix}0&1\\ \eps b c_1(t)&a(t)\end{pmatrix}\mathcal X
                    +\eps b e_2\,g(t)
\end{equation}
with $e_2=(0,1)^T$, $m\le c_1\le M$, $|a|\le M$ and $g$
the total change in forcing. Let $E(t,s)$ be the homogeneous
transition matrix and $K(t)=E(T,t)e_2$. For $t_1<t_2$,
\begin{equation}\label{eq:det}
   \det[K(t_1),K(t_2)]=\det E(T,t_2)\,E_{12}(t_2,t_1)>0 .
\end{equation}
Both off-diagonal entries in the system are positive, so $E_{12}(t_2,t_1)>0$.
Liouville's formula gives $\det E(T,t_2)>0$. The derivative
columns are $\eps b\int K(t)\psi_i(\eps t)\,\dd t$. Since
the supports are ordered, integrating \eqref{eq:det} against
the profiles gives a positive determinant. The same calculation
with mean coefficients proves global injectivity in the
strengths without any smallness assumption.

\bhead{Step 2. A uniform estimate.}
To bound the first control we use positivity over a slow
interval. Write $I_j=\{t:\eps t\in J_j\}$ and fix $t_2\in I_2$.
Let
\[
 X(s)=E_{11}(t_2,s),\qquad Y(s)=E_{12}(t_2,s).
\]
These are positive for $s<t_2$, with
\[
 X'=-\eps b c_1 Y,\qquad Y'=-X-aY,\qquad
 X(t_2)=1,\quad Y(t_2)=0 .
\]
For $s_0=\min I_0$ and $\eta=\min(1,\dist(J_1,J_0))>0$,
monotonicity of $X$ gives
\begin{equation}\label{eq:E22}
 \begin{aligned}
  \int_{I_0}Y(s)\,\dd s &\le X(s_0)/(\eps b m),\\
  Y(s)&=\int_s^{t_2}\exp\left(\int_s^t a(v)\,\dd v\right)
                       X(t)\,\dd t
            \ \ge\ \eta e^{-M\eta}X(s_0)\qquad (s\in I_1).
 \end{aligned}
\end{equation}
For the lower bound we integrate over $[s,s+\eta]$, where
$s+\eta\le s_0$ since $\eps\le1$. Hence the integral of $Y$
on $I_0$ is at most $C\int_{I_1}Y(s)\psi_1(\eps s)\,\dd s$,
with $C=e^{M\eta}/(\eta b m\int\psi_1\,\dd z)$.
Let $W(t_2)=\det E(T,t_2)\psi_2(\eps t_2)$. Suppose $f_0$
changes by $g_0$ along the trip and both endpoint conditions
are preserved. Cramer's rule and \eqref{eq:det} give
\[
 \Delta\lambda_1=-
 \frac{\int_{I_2} W(t_2)\int_{I_0} E_{12}(t_2,s)g_0(s)\,\dd s\,\dd t_2}
      {\int_{I_2} W(t_2)\int_{I_1} E_{12}(t_2,s)\psi_1(\eps s)\,\dd s\,\dd t_2}.
\]
Consequently $|\Delta\lambda_1|\le C\|g_0\|_\infty$ and
$\Delta\lambda_1<0$ for nonzero nonnegative $g_0$.

To estimate the second strength we reverse time and change
the sign of the derivative coordinate. The differences vanish
at both endpoints. In the reversed system the coefficients are
$c_1(T-t),-a(T-t)$, the forcing retains its sign and the
controls occur in the opposite order. We thus obtain the same
bound and sign for the second strength. Both arguments apply
to the linearized equations and, with mean coefficients, to
finite differences.

\bhead{Step 3. Simultaneous closure.}
Starting with zero strengths, we continue along the segment
from zero forcing to $f_0$. The derivative bound gives a finite
limit for the strengths at any endpoint. There the determinant
remains positive, so continuation reaches $f_0$ and
\eqref{eq:controlcost} holds. Uniqueness and smooth dependence
give smooth periodic functions of $\theta_0$.

For every initial phase $\theta_0$ the normal state returns
to $U=V=0$ after one circuit. On the central circle the
return is the degree-one rotation $\theta_0\mapsto\theta_0+1/\eps$.
By Proposition~\ref{prop:matching} this circle suspends to a
torus. Uniqueness for the unforced local equation gives $U=V=0$
throughout the local segment, so the torus contains the cylinder.
Conversely, by Theorem~\ref{thm:forced} any torus containing
the cylinder is a graph with zero normal state at $z=0$ for
every phase. Hence both normal endpoint conditions are necessary.
For data independent of
$\theta$, uniqueness gives constant strengths. By
\eqref{eq:controlcost} the total forcing has norm at most
$C'\|f_0\|_\infty$, so \eqref{eq:boundsforced} gives the
tube assertion.

\bhead{Step 4. Sharpness.}
Choose $\mathcal A=-U+V$ on the convex hull of
the three intervals, smoothly interpolated to the prescribed
local nonlinearity. Take $f_0=\psi_0(z)$ nonnegative and nonzero.
On this part of the route
\[
 Y(s)=\frac{\exp(r_+(t_2-s))-\exp(r_-(t_2-s))}{r_+-r_-},
 \qquad r_\pm=(-1\pm\sqrt{1+4\eps b})/2.
\]
Since the intervals are separated,
$Y(s)=e^{b\eps t_2}(e^{-b\eps s}+o(1))$ uniformly for
$s\in I_0\cup I_1$. In the quotient for $\Delta\lambda_1$
in Step~2 take $g_0(s)=\psi_0(\eps s)$ and $\Delta\lambda_1=\lambda_1$.
The common positive factor
$\int_{I_2}e^{b\eps t_2}W(t_2)\,\dd t_2$ cancels from the leading
terms, and uniformity controls the relative errors even when
this factor is small. Thus
\[
           \lambda_1\longrightarrow
          -\frac{\int e^{-bz}\psi_0(z)\,\dd z}
                 {\int e^{-bz}\psi_1(z)\,\dd z}\ne0 .
\]
For $f_0=\rho\psi_0$, $\rho>0$, this limit holds for
$\lambda_1/\rho$ even when $\rho$ depends on $\eps$. The linear
equation on the support interval and zero endpoint data give
this scaling exactly. Reversal, with $\mathcal A=U+V$ on the
interval, shows sharpness for the second strength.
\end{proof}

\subsection{Smooth dependence at zero for a linear return arc}

We proved \eqref{eq:controlcost} at each positive $\eps$.
The phase argument in \eqref{eq:control} can oscillate arbitrarily
rapidly as $\eps\to0$. On the linear interval used to prove
sharpness we can separate the oscillatory terms and construct
two smooth families with identical jets along the entire circuit.

Take a common smooth $\mathcal A$ independent of $\eps$, equal
to $-U+V$ on the convex hull of the three intervals and to
the prescribed nonlinear saddle on the local tube. With
nonnegative nonzero smooth $\psi_i$ supported in $J_i$, now
including $i=0$, put
\begin{equation}\label{eq:threeforces}
       f_0(\theta,z)=a_0\eps\,\psi_0(z)(1+\delta\cos(2\pi\theta)),
              \qquad a_0>0,\quad 0<\delta<1 .
\end{equation}
We take $a_0$ sufficiently small. An exact local passage at
phase $\theta_0$ returns to the same zero normal state if and
only if both integrals
\begin{equation}\label{eq:weightedclosure}
 \int_0^1 e^{-r_\pm z/\eps}
 \left[f_0(\theta_0+z/\eps,z)
                  +\lambda_1(\theta_0)\psi_1(z)
                  +\lambda_2(\theta_0)\psi_2(z)\right]\dd z
\end{equation}
vanish, where $r_\pm=(-1\pm\sqrt{1+4\eps b})/2$.
Indeed the solution is zero before the support if it starts
at zero, and must be zero after the support if it returns to
zero. Diagonalization of \eqref{eq:positive} on the support
interval gives exactly \eqref{eq:weightedclosure}.

Put $p_0(z)=f_0(\theta_0+z/\eps,z)$ and $p_i(z)=\psi_i(z)$
for $i=1,2$. Define the moments
\[
 L_i=\int_0^1 e^{-r_+z/\eps}p_i(z)\,\dd z,\qquad
 R_i=\int_0^1 e^{-r_-z/\eps}p_i(z)\,\dd z .
\]
Write $\bar L_0=\int_0^1 L_0(\theta_0)\,\dd\theta_0$
for the phase average. Since $0<\delta<1$, all three $L_i$
are positive. The quotient of the weights
$e^{-r_-z/\eps}/e^{-r_+z/\eps}=e^{(r_+-r_-)z/\eps}$
increases strictly with $z$. Its averages with weights
$e^{-r_+z/\eps}p_i(z)$ on $J_1<J_0<J_2$ satisfy
$R_1/L_1<R_0/L_0<R_2/L_2$. In particular
$R_2-R_1L_2/L_1>0$. Thus \eqref{eq:weightedclosure} gives
\[
 \lambda_2=-\frac{R_0/R_2-(R_1/R_2)L_0/L_1}
                  {1-(R_1/R_2)L_2/L_1}<0,\qquad
 \lambda_1=-L_0/L_1-\lambda_2 L_2/L_1 .
\]

We show that $\lambda_2$ and $\lambda_1+\bar L_0/L_1$ are flat
at $\eps=0$. Since $r_+/\eps=2b/(1+\sqrt{1+4\eps b})$, both
$L_1,L_2$ extend smoothly with positive limits. The mean
$\bar L_0=a_0\eps\int_0^1 e^{-r_+z/\eps}\psi_0(z)\,\dd z$
is smooth as well. In $L_0-\bar L_0$ the oscillation is the
real part of $e^{2\pi\ii(\theta_0+z/\eps)}$. Each integration
by parts in $z$ gains a factor of $\eps$ and there are no
boundary terms. Any fixed number of derivatives in
$\theta_0,\eps$ introduces at most a power of $1/\eps$.
Repeated integration by parts therefore proves flatness.

Next, fix a closed subinterval of $J_2$ of positive length
where $\psi_2$ is bounded below by a positive constant.
Its distance from $J_0\cup J_1$ is positive and $-r_-\ge1$.
For every mixed derivative $\partial^\alpha$ in $(\theta_0,\eps)$
we therefore have, with constants $C_\alpha,M_\alpha,c>0$,
\[
 \frac{|\partial^\alpha R_i|}{R_2}
 \le C_\alpha\eps^{-M_\alpha}
 \begin{cases}
       e^{-c/\eps} & i=0,1,\\
       1 & i=2 .
 \end{cases}
\]
Indeed the subinterval gives a lower bound for $R_2$ when
$i=0,1$. For $i=2$ use positivity inside the integral.
Thus $R_0/R_2$ and $R_1/R_2$ are flat by differentiation of
the quotients. The denominator $1-(R_1/R_2)L_2/L_1$ in
$\lambda_2$ tends to one, which proves both flatness claims.
Inserting $\theta_0=\theta-z/\eps$ preserves flatness because
derivatives cost only additional powers of $1/\eps$. We extend
the flat parts by zero across $\eps=0$.

The exact controls in \eqref{eq:control} thus give a smooth
vector field for which the cylinder closes for every small
positive $\eps$. We obtain a second smooth field by retaining
the exact first strength and removing the second. Since
$\lambda_2$ is flat, the two fields have identical jets in
$\eps$ along the entire circuit.

Strict negativity of $\lambda_2$ implies that the change in
forcing is nonnegative everywhere and positive for every phase
on an arc. Subtracting \eqref{eq:pde} for the two graphs and
applying Step~4 of Theorem~\ref{thm:forced} with the mean
derivatives of $\mathcal A$, we obtain
$V_{\rm new}<V_{\rm old}$ everywhere. Thus the new torus
misses every selected passage. For small $a_0$ both tori stay
in the prescribed tube and satisfy \eqref{eq:exp}.

Constants alone cannot close the whole cylinder in
\eqref{eq:threeforces} outside a discrete set of positive
$\eps$. Otherwise the first Fourier coefficient of $L_0$
would vanish, requiring
\[
         \int_0^1 e^{(-r_++2\pi\ii)z/\eps}\psi_0(z)\,\dd z=0 .
\]
This is a real analytic function of $\eps>0$ which tends to
$\int_0^1\psi_0(z)\,\dd z>0$ as $\eps\to\infty$, hence has isolated
zeros.
% BEGIN ILLUSTRATION control
\par
How small can the second control be? Figure~\ref{fig:control}
uses the phase-independent example from Step~4 of the proof
of Theorem~\ref{thm:compensate}. Take $b=1$, $d=1/8$,
$f_0=\rho\psi_0$ with $\rho>0$ and $\mathcal A=-U+V$ on the
support interval. The three profiles are translates of the
same nonnegative nonzero smooth bump on $[-1/16,1/16]$.
For each weight in \eqref{eq:weightedclosure}, translation
gives a common integral that cancels. We solve the resulting
two linear equations with 256-bit ball arithmetic at
$1/\eps=4^j$, $j=0,\ldots,5$. Even at $\eps=1/1024$, where
$-\lambda_2/\rho\approx5.15\times10^{-112}$, omitting the
second control would leave a nonzero endpoint displacement.

\begin{figure}[htbp]
\centering
% Generated by tools/curves.py. Coordinates are for drawing only.
\def\ccFirstControl{%
  \fill[Passage] (0,0.5451407) circle (2.7pt);
  \fill[Passage] (1,0.6539473) circle (2.7pt);
  \fill[Passage] (2,0.7808079) circle (2.7pt);
  \fill[Passage] (3,0.781757) circle (2.7pt);
  \fill[Passage] (4,0.7795558) circle (2.7pt);
  \fill[Passage] (5,0.7789906) circle (2.7pt);}
\def\ccSecondControl{%
  \draw[Escape,fill=white,line width=1pt] (0,-0.372065) ++(0,3.1pt)--++(3.1pt,-3.1pt)--++(-3.1pt,-3.1pt)--++(-3.1pt,3.1pt)--cycle;
  \draw[Escape,fill=white,line width=1pt] (1,-0.6187517) ++(0,3.1pt)--++(3.1pt,-3.1pt)--++(-3.1pt,-3.1pt)--++(-3.1pt,3.1pt)--cycle;
  \draw[Escape,fill=white,line width=1pt] (2,-1.8446337) ++(0,3.1pt)--++(3.1pt,-3.1pt)--++(-3.1pt,-3.1pt)--++(-3.1pt,3.1pt)--cycle;
  \draw[Escape,fill=white,line width=1pt] (3,-7.0556399) ++(0,3.1pt)--++(3.1pt,-3.1pt)--++(-3.1pt,-3.1pt)--++(-3.1pt,3.1pt)--cycle;
  \draw[Escape,fill=white,line width=1pt] (4,-27.9029996) ++(0,3.1pt)--++(3.1pt,-3.1pt)--++(-3.1pt,-3.1pt)--++(-3.1pt,3.1pt)--cycle;
  \draw[Escape,fill=white,line width=1pt] (5,-111.2878552) ++(0,3.1pt)--++(3.1pt,-3.1pt)--++(-3.1pt,-3.1pt)--++(-3.1pt,3.1pt)--cycle;}
\begin{tikzpicture}[cc plot]
\node[cc head] at (0,72) {(a) Order of the supports};
\begin{scope}[shift={(6,61)},x=108mm]
\node at (.0625,4.9) {local};
\node at (.9375,4.9) {local};
\fill[black!11] (0,-2) rectangle (.125,2);
\fill[black!11] (.875,-2) rectangle (1,2);
\draw[cc axis] (0,0) --(1.035,0) node[right,black] {$z$};
\draw[cc axes] (0,-1)--(0,1) (1,-1)--(1,1);
\foreach \u/\name in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}
    \node[below] at (\u,-2) {$\name$};
\draw[Passage,fill=Passage!15] (.1875,-2) rectangle (.3125,2);
\draw[black!70,fill=black!8] (.4375,-2) rectangle (.5625,2);
\draw[Escape,fill=Escape!13,densely dashed] (.6875,-2) rectangle (.8125,2);
\foreach \u/\idx/\lab in {.25/1/{\lambda_1},.5/0/\rho,.75/2/{\lambda_2}}{
  \node at (\u,0) {$J_{\idx}$};
  \node at (\u,4.9) {$\lab\psi_{\idx}$};
}
\end{scope}
\node[cc head] at (0,49) {(b) First control};
\node[cc head] at (63,49) {(c) Second control};
\node at (30,43) {$-\lambda_1/\rho$};
\node at (96,43) {$-\lambda_2/\rho$};
\begin{scope}[shift={(10,11)},x=8mm,y=28mm]
\foreach \val/\lab in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}{
  \draw[cc grid] (-.38,\val)--(5.34,\val);
  \node[left] at (-.38,\val) {$\lab$};
}
\draw[cc axes] (-.38,1)--(-.38,0)--(5.34,0);
\foreach \n [count=\i from 0] in {1,4,16,64,256,1024}
   \draw[cc axes] (\i,0)--++(0,-2pt) node[below,black] {$\n$};
\ccFirstControl
\end{scope}
\begin{scope}[shift={(76,39)},x=8mm,y=.233333333mm]
\foreach \val in {0,-40,-80,-120}{
  \draw[cc grid] (-.38,\val)--(5.34,\val);
  \node[left] at (-.38,\val) {$10^{\val}$};
}
\draw[cc axes] (-.38,0)--(-.38,-120)--(5.34,-120);
\foreach \n [count=\i from 0] in {1,4,16,64,256,1024}
   \draw[cc axes] (\i,-120)--++(0,-2pt) node[below,black] {$\n$};
\ccSecondControl
\node[left] at (4.65,-107) {$\approx 5.15\times10^{-112}$};
\end{scope}
\node at (30,1.6) {$1/\eps$};
\node at (96,1.6) {$1/\eps$};
\end{tikzpicture}
\caption{Ordered supports in (a) and scaled control strengths
on linear (b) and logarithmic (c) vertical axes.}
\label{fig:control}
\end{figure}
% END ILLUSTRATION control
\section{Expansion on the return and loss of confinement}\label{sec:circuits}

The torus in Section~\ref{sec:forced} can stay close to the
cylinder while missing every passage. We add a fast direction
that contracts near the folded saddle but can expand elsewhere.
For nonzero net exponent we reduce confinement to a bound
on the height over the whole circuit. We compute its logarithmic
growth rate for a class of forcings and its leading factor in
an example. At zero net exponent even the existence of a
nonempty compact invariant set can depend on the rotation number.

\subsection{Reduction of all compact invariant sets}

We keep the displacements $U,V$ of \eqref{eq:reference},
with $\chi(z)=z$ on $|z|\le d<1/4$ and $b>0$ as in
\eqref{eq:forced}. We add a fast scalar $g\in\R$ and consider
on $\T^2\times\R^3$ the system
\begin{equation}\label{eq:gate}
\begin{aligned}
 \dot z&=\eps,\qquad \dot\theta=1+\omega(z)U^2,\\
 \dot U&=\chi(z)U+U^2/2+(1+\omega(z)g^2)V,\\
 \dot V&=\eps b(1+\omega(z)g^2)U,\\
 \dot g&=\lambda(z)g+F_\eps(\theta,z)+\omega(z) U .
\end{aligned}
\end{equation}
All data are smooth and periodic. We assume $\omega\ge0$,
with $\omega$ nonzero on some return arc. On $|z|\le d$,
$\omega,F_\eps$ vanish and $\lambda(z)<0$. On the return $g$ receives
feedback from $U$ and affects both displacement equations.
At the fold it supplies an additional stable multiplier
$\exp(\lambda(0))$. The local passage $U=V=g=0$ belongs to
the sheets in $g=0$. We need completeness only on compact
invariant sets and on the three-dimensional invariant
submanifold $U=V=0$ with coordinates $(\theta,z,g)$.

At an extremum of $V$ on a nonempty compact invariant set,
$U=0$ and
\[
                \ddot V=\eps b(1+\omega(z)g^2)^2 V .
\]
The maximum of $V$ is therefore nonpositive and the minimum
nonnegative. Hence $V=0$ throughout the set and $\dot V=0$
implies $U=0$. On $U=V=0$ the angular speed is one.
With
\[
          L(z)=\int_0^z\lambda(s)\,\dd s,\qquad
          \Lambda=L(1),\qquad \Omega=1/\eps\pmod1 ,
\]
the exact return at $z=0$ is
\begin{equation}\label{eq:affine}
 (\theta,g)\longmapsto
  (\theta+\Omega,\ e^{\Lambda/\eps}g+I_\eps(\theta)),\qquad
 I_\eps(\theta)=\frac1\eps\int_0^1 e^{(\Lambda-L(s))/\eps}
                  F_\eps(\theta+s/\eps,s)\,\dd s .
\end{equation}
Here $L$ is defined on the real lift of $z$. By
Proposition~\ref{prop:matching} a torus with trace exactly
$\{(\theta,0):\theta\in\T\}$ in \eqref{eq:affine} exists if
and only if $I_\eps\equiv0$. On $U=V=0$, a solution with
$g=0$ at the cut has $g=0$ throughout the local crossing by
uniqueness. For a multiplier different from one, boundedness
in both time directions determines the height at each phase.

\begin{proposition}\label{prop:nonneutral}
If $\Lambda\ne0$, every compact invariant set of \eqref{eq:gate}
lies on a single smooth invariant graph $g=G(\theta,z)$ in
$U=V=0$. Thus a torus with $|g|<r$ exists if and only if
$\|G\|_\infty<r$. The torus given by the graph contains
the passage through $(\theta,z,U,V,g)=(\theta_0,0,0,0,0)$
exactly when $G(\theta_0,0)=0$.
For $\Lambda<0$ the graph is given by
\begin{equation}\label{eq:series}
  G(\theta,0)=\sum_{j=1}^\infty
       e^{(j-1)\Lambda/\eps}I_\eps(\theta-j\Omega).
\end{equation}
For $\Lambda>0$ it is
$-\sum_{j\ge0}e^{-(j+1)\Lambda/\eps}I_\eps(\theta+j\Omega)$.
\end{proposition}

\begin{proof}
For fixed $\eps$ the series and all their phase derivatives
converge geometrically. The resulting graphs on the cut satisfy
\eqref{eq:affine} and extend by the flow. A nonzero difference
from the graph grows without bound under forward iteration
for $\Lambda>0$ and backward iteration for $\Lambda<0$.
An embedded invariant torus in the graph equals the graph
by dimension and compactness.
\end{proof}

\subsection{The confinement threshold and its leading factor}

To isolate the amplification during an excursion take
\[
   F_\eps=b_\eps\psi(z)f(\theta),\qquad
   \psi\ge0,\quad\psi\not\equiv0,\qquad f>0 ,
\]
where $\psi$ vanishes on $|z|\le d$ and both profiles are smooth
and periodic. Write $\bar f=\int_0^1 f(\theta)\,\dd\theta$.
To test confinement we need the maximum
$\|G\|_\infty=\max_{(\theta,z)\in\T^2}|G(\theta,z)|$, which
depends on amplification over parts of the circuit.

\begin{theorem}\label{thm:threshold}
Let $\Lambda\ne0$. With $\psi,\lambda$ extended periodically
to the lift, put
\begin{equation}\label{eq:rate}
   J=\max_{\substack{s\in\operatorname{supp}\psi,\ 0\le s\le1\\
                        s\le z\le s+1}}
          \bigl[L(z)-L(s)\bigr]-\max(0,\Lambda) .
\end{equation}
Along any sequence $\eps\downarrow0$ with $b_\eps\ne0$ we have
\[
          \lim_{\eps\downarrow0}\eps\log(\|G\|_\infty/|b_\eps|)=J .
\]
If $\lambda(z)=-1/2-\cos(2\pi z)$ and $\psi(1/3)>0$, then
\begin{equation}\label{eq:prefactor}
 \begin{aligned}
 J&=\sqrt3/(2\pi)-1/6>0,\\
 \frac{\|G\|_\infty}{|b_\eps|}
    &\sim \bar f\,\psi(1/3)\sqrt{\frac{2}{\sqrt3\,\eps}}\,
                                                 e^{J/\eps}.
 \end{aligned}
\end{equation}
Thus for $b_\eps=B_0\sqrt\eps\,e^{-J/\eps}$ and a fixed
tube radius $r$, a torus in the tube exists if
$|B_0|\bar f\psi(1/3)\sqrt{2/\sqrt3}<r$ and is excluded for
the strict reverse inequality, for all small $\eps>0$.
In the existence case with $B_0\ne0$ it misses every selected
exact local passage.
\end{theorem}

% BEGIN ILLUSTRATION gain
For the rate in Figure~\ref{fig:gain}, $L$ falls by $1/2$
over one turn and rises by $J$ from $s_*=1/3$ to $z_*=2/3$.
When $\psi(s_*)>0$, this rise enters \eqref{eq:prefactor}
through the maximum over the circuit in \eqref{eq:rate}.

\begin{figure}[htbp]
\centering
% Generated by tools/curves.py. Coordinates are for drawing only.
\def\ccRate{%
  plot coordinates {
      (0,-1.5) (0.0052083,-1.4994646) (0.0104167,-1.4978589) (0.015625,-1.4951847)
      (0.0208333,-1.4914449) (0.0260417,-1.4866433) (0.03125,-1.4807853) (0.0364583,-1.473877)
      (0.0416667,-1.4659258) (0.046875,-1.4569403) (0.0520833,-1.4469301) (0.0572917,-1.4359059)
      (0.0625,-1.4238795) (0.0677083,-1.4108638) (0.0729167,-1.3968727) (0.078125,-1.3819213)
      (0.0833333,-1.3660254) (0.0885417,-1.3492022) (0.09375,-1.3314696) (0.0989583,-1.3128467)
      (0.1041667,-1.2933533) (0.109375,-1.2730105) (0.1145833,-1.2518398) (0.1197917,-1.2298641)
      (0.125,-1.2071068) (0.1302083,-1.1835923) (0.1354167,-1.1593458) (0.140625,-1.1343933)
      (0.1458333,-1.1087614) (0.1510417,-1.0824777) (0.15625,-1.0555702) (0.1614583,-1.0280679)
      (0.1666667,-1) (0.171875,-0.9713967) (0.1770833,-0.9422887) (0.1822917,-0.912707)
      (0.1875,-0.8826834) (0.1927083,-0.85225) (0.1979167,-0.8214395) (0.203125,-0.7902847)
      (0.2083333,-0.758819) (0.2135417,-0.7270763) (0.21875,-0.6950903) (0.2239583,-0.6628955)
      (0.2291667,-0.6305262) (0.234375,-0.5980171) (0.2395833,-0.5654031) (0.2447917,-0.5327191)
      (0.25,-0.5) (0.2552083,-0.4672809) (0.2604167,-0.4345969) (0.265625,-0.4019829)
      (0.2708333,-0.3694738) (0.2760417,-0.3371045) (0.28125,-0.3049097) (0.2864583,-0.2729237)
      (0.2916667,-0.241181) (0.296875,-0.2097153) (0.3020833,-0.1785605) (0.3072917,-0.14775)
      (0.3125,-0.1173166) (0.3177083,-0.087293) (0.3229167,-0.0577113) (0.328125,-0.0286033)
      (0.3333333,0) (0.3385417,0.0280679) (0.34375,0.0555702) (0.3489583,0.0824777)
      (0.3541667,0.1087614) (0.359375,0.1343933) (0.3645833,0.1593458) (0.3697917,0.1835923)
      (0.375,0.2071068) (0.3802083,0.2298641) (0.3854167,0.2518398) (0.390625,0.2730105)
      (0.3958333,0.2933533) (0.4010417,0.3128467) (0.40625,0.3314696) (0.4114583,0.3492022)
      (0.4166667,0.3660254) (0.421875,0.3819213) (0.4270833,0.3968727) (0.4322917,0.4108638)
      (0.4375,0.4238795) (0.4427083,0.4359059) (0.4479167,0.4469301) (0.453125,0.4569403)
      (0.4583333,0.4659258) (0.4635417,0.473877) (0.46875,0.4807853) (0.4739583,0.4866433)
      (0.4791667,0.4914449) (0.484375,0.4951847) (0.4895833,0.4978589) (0.4947917,0.4994646)
      (0.5,0.5) (0.5052083,0.4994646) (0.5104167,0.4978589) (0.515625,0.4951847)
      (0.5208333,0.4914449) (0.5260417,0.4866433) (0.53125,0.4807853) (0.5364583,0.473877)
      (0.5416667,0.4659258) (0.546875,0.4569403) (0.5520833,0.4469301) (0.5572917,0.4359059)
      (0.5625,0.4238795) (0.5677083,0.4108638) (0.5729167,0.3968727) (0.578125,0.3819213)
      (0.5833333,0.3660254) (0.5885417,0.3492022) (0.59375,0.3314696) (0.5989583,0.3128467)
      (0.6041667,0.2933533) (0.609375,0.2730105) (0.6145833,0.2518398) (0.6197917,0.2298641)
      (0.625,0.2071068) (0.6302083,0.1835923) (0.6354167,0.1593458) (0.640625,0.1343933)
      (0.6458333,0.1087614) (0.6510417,0.0824777) (0.65625,0.0555702) (0.6614583,0.0280679)
      (0.6666667,0) (0.671875,-0.0286033) (0.6770833,-0.0577113) (0.6822917,-0.087293)
      (0.6875,-0.1173166) (0.6927083,-0.14775) (0.6979167,-0.1785605) (0.703125,-0.2097153)
      (0.7083333,-0.241181) (0.7135417,-0.2729237) (0.71875,-0.3049097) (0.7239583,-0.3371045)
      (0.7291667,-0.3694738) (0.734375,-0.4019829) (0.7395833,-0.4345969) (0.7447917,-0.4672809)
      (0.75,-0.5) (0.7552083,-0.5327191) (0.7604167,-0.5654031) (0.765625,-0.5980171)
      (0.7708333,-0.6305262) (0.7760417,-0.6628955) (0.78125,-0.6950903) (0.7864583,-0.7270763)
      (0.7916667,-0.758819) (0.796875,-0.7902847) (0.8020833,-0.8214395) (0.8072917,-0.85225)
      (0.8125,-0.8826834) (0.8177083,-0.912707) (0.8229167,-0.9422887) (0.828125,-0.9713967)
      (0.8333333,-1) (0.8385417,-1.0280679) (0.84375,-1.0555702) (0.8489583,-1.0824777)
      (0.8541667,-1.1087614) (0.859375,-1.1343933) (0.8645833,-1.1593458) (0.8697917,-1.1835923)
      (0.875,-1.2071068) (0.8802083,-1.2298641) (0.8854167,-1.2518398) (0.890625,-1.2730105)
      (0.8958333,-1.2933533) (0.9010417,-1.3128467) (0.90625,-1.3314696) (0.9114583,-1.3492022)
      (0.9166667,-1.3660254) (0.921875,-1.3819213) (0.9270833,-1.3968727) (0.9322917,-1.4108638)
      (0.9375,-1.4238795) (0.9427083,-1.4359059) (0.9479167,-1.4469301) (0.953125,-1.4569403)
      (0.9583333,-1.4659258) (0.9635417,-1.473877) (0.96875,-1.4807853) (0.9739583,-1.4866433)
      (0.9791667,-1.4914449) (0.984375,-1.4951847) (0.9895833,-1.4978589) (0.9947917,-1.4994646)
      (1,-1.5)
  }}
\def\ccPrimitive{%
  plot coordinates {
      (0,0) (0.0052083,-0.0078116) (0.0104167,-0.0156176) (0.015625,-0.0234124)
      (0.0208333,-0.0311906) (0.0260417,-0.0389465) (0.03125,-0.0466746) (0.0364583,-0.0543695)
      (0.0416667,-0.0620257) (0.046875,-0.0696377) (0.0520833,-0.0772003) (0.0572917,-0.0847082)
      (0.0625,-0.092156) (0.0677083,-0.0995385) (0.0729167,-0.1068508) (0.078125,-0.1140876)
      (0.0833333,-0.1212441) (0.0885417,-0.1283154) (0.09375,-0.1352967) (0.0989583,-0.1421834)
      (0.1041667,-0.1489707) (0.109375,-0.1556543) (0.1145833,-0.1622298) (0.1197917,-0.1686929)
      (0.125,-0.1750395) (0.1302083,-0.1812656) (0.1354167,-0.1873674) (0.140625,-0.1933409)
      (0.1458333,-0.1991828) (0.1510417,-0.2048894) (0.15625,-0.2104575) (0.1614583,-0.2158839)
      (0.1666667,-0.2211656) (0.171875,-0.2262996) (0.1770833,-0.2312834) (0.1822917,-0.2361143)
      (0.1875,-0.24079) (0.1927083,-0.2453082) (0.1979167,-0.2496669) (0.203125,-0.2538643)
      (0.2083333,-0.2578985) (0.2135417,-0.2617682) (0.21875,-0.2654718) (0.2239583,-0.2690083)
      (0.2291667,-0.2723767) (0.234375,-0.2755761) (0.2395833,-0.2786058) (0.2447917,-0.2814656)
      (0.25,-0.2841549) (0.2552083,-0.2866739) (0.2604167,-0.2890225) (0.265625,-0.2912011)
      (0.2708333,-0.29321) (0.2760417,-0.29505) (0.28125,-0.2967218) (0.2864583,-0.2982265)
      (0.2916667,-0.2995652) (0.296875,-0.3007393) (0.3020833,-0.3017503) (0.3072917,-0.3025999)
      (0.3125,-0.30329) (0.3177083,-0.3038226) (0.3229167,-0.3042001) (0.328125,-0.3044246)
      (0.3333333,-0.3044989) (0.3385417,-0.3044256) (0.34375,-0.3042075) (0.3489583,-0.3038477)
      (0.3541667,-0.3033494) (0.359375,-0.3027159) (0.3645833,-0.3019507) (0.3697917,-0.3010573)
      (0.375,-0.3000395) (0.3802083,-0.2989013) (0.3854167,-0.2976465) (0.390625,-0.2962793)
      (0.3958333,-0.2948041) (0.4010417,-0.293225) (0.40625,-0.2915467) (0.4114583,-0.2897738)
      (0.4166667,-0.2879108) (0.421875,-0.2859626) (0.4270833,-0.2839341) (0.4322917,-0.2818302)
      (0.4375,-0.279656) (0.4427083,-0.2774165) (0.4479167,-0.275117) (0.453125,-0.2727627)
      (0.4583333,-0.270359) (0.4635417,-0.2679111) (0.46875,-0.2654246) (0.4739583,-0.2629048)
      (0.4791667,-0.2603572) (0.484375,-0.2577874) (0.4895833,-0.2552009) (0.4947917,-0.2526032)
      (0.5,-0.25) (0.5052083,-0.2473968) (0.5104167,-0.2447991) (0.515625,-0.2422126)
      (0.5208333,-0.2396428) (0.5260417,-0.2370952) (0.53125,-0.2345754) (0.5364583,-0.2320889)
      (0.5416667,-0.229641) (0.546875,-0.2272373) (0.5520833,-0.224883) (0.5572917,-0.2225835)
      (0.5625,-0.220344) (0.5677083,-0.2181698) (0.5729167,-0.2160659) (0.578125,-0.2140374)
      (0.5833333,-0.2120892) (0.5885417,-0.2102262) (0.59375,-0.2084533) (0.5989583,-0.206775)
      (0.6041667,-0.2051959) (0.609375,-0.2037207) (0.6145833,-0.2023535) (0.6197917,-0.2010987)
      (0.625,-0.1999605) (0.6302083,-0.1989427) (0.6354167,-0.1980493) (0.640625,-0.1972841)
      (0.6458333,-0.1966506) (0.6510417,-0.1961523) (0.65625,-0.1957925) (0.6614583,-0.1955744)
      (0.6666667,-0.1955011) (0.671875,-0.1955754) (0.6770833,-0.1957999) (0.6822917,-0.1961774)
      (0.6875,-0.19671) (0.6927083,-0.1974001) (0.6979167,-0.1982497) (0.703125,-0.1992607)
      (0.7083333,-0.2004348) (0.7135417,-0.2017735) (0.71875,-0.2032782) (0.7239583,-0.20495)
      (0.7291667,-0.20679) (0.734375,-0.2087989) (0.7395833,-0.2109775) (0.7447917,-0.2133261)
      (0.75,-0.2158451) (0.7552083,-0.2185344) (0.7604167,-0.2213942) (0.765625,-0.2244239)
      (0.7708333,-0.2276233) (0.7760417,-0.2309917) (0.78125,-0.2345282) (0.7864583,-0.2382318)
      (0.7916667,-0.2421015) (0.796875,-0.2461357) (0.8020833,-0.2503331) (0.8072917,-0.2546918)
      (0.8125,-0.25921) (0.8177083,-0.2638857) (0.8229167,-0.2687166) (0.828125,-0.2737004)
      (0.8333333,-0.2788344) (0.8385417,-0.2841161) (0.84375,-0.2895425) (0.8489583,-0.2951106)
      (0.8541667,-0.3008172) (0.859375,-0.3066591) (0.8645833,-0.3126326) (0.8697917,-0.3187344)
      (0.875,-0.3249605) (0.8802083,-0.3313071) (0.8854167,-0.3377702) (0.890625,-0.3443457)
      (0.8958333,-0.3510293) (0.9010417,-0.3578166) (0.90625,-0.3647033) (0.9114583,-0.3716846)
      (0.9166667,-0.3787559) (0.921875,-0.3859124) (0.9270833,-0.3931492) (0.9322917,-0.4004615)
      (0.9375,-0.407844) (0.9427083,-0.4152918) (0.9479167,-0.4227997) (0.953125,-0.4303623)
      (0.9583333,-0.4379743) (0.9635417,-0.4456305) (0.96875,-0.4533254) (0.9739583,-0.4610535)
      (0.9791667,-0.4688094) (0.984375,-0.4765876) (0.9895833,-0.4843824) (0.9947917,-0.4921884)
      (1,-0.5)
  }}
\def\ccIncrease{%
  plot coordinates {
      (0.3333333,-0.3044989) (0.3385417,-0.3044256) (0.34375,-0.3042075) (0.3489583,-0.3038477)
      (0.3541667,-0.3033494) (0.359375,-0.3027159) (0.3645833,-0.3019507) (0.3697917,-0.3010573)
      (0.375,-0.3000395) (0.3802083,-0.2989013) (0.3854167,-0.2976465) (0.390625,-0.2962793)
      (0.3958333,-0.2948041) (0.4010417,-0.293225) (0.40625,-0.2915467) (0.4114583,-0.2897738)
      (0.4166667,-0.2879108) (0.421875,-0.2859626) (0.4270833,-0.2839341) (0.4322917,-0.2818302)
      (0.4375,-0.279656) (0.4427083,-0.2774165) (0.4479167,-0.275117) (0.453125,-0.2727627)
      (0.4583333,-0.270359) (0.4635417,-0.2679111) (0.46875,-0.2654246) (0.4739583,-0.2629048)
      (0.4791667,-0.2603572) (0.484375,-0.2577874) (0.4895833,-0.2552009) (0.4947917,-0.2526032)
      (0.5,-0.25) (0.5052083,-0.2473968) (0.5104167,-0.2447991) (0.515625,-0.2422126)
      (0.5208333,-0.2396428) (0.5260417,-0.2370952) (0.53125,-0.2345754) (0.5364583,-0.2320889)
      (0.5416667,-0.229641) (0.546875,-0.2272373) (0.5520833,-0.224883) (0.5572917,-0.2225835)
      (0.5625,-0.220344) (0.5677083,-0.2181698) (0.5729167,-0.2160659) (0.578125,-0.2140374)
      (0.5833333,-0.2120892) (0.5885417,-0.2102262) (0.59375,-0.2084533) (0.5989583,-0.206775)
      (0.6041667,-0.2051959) (0.609375,-0.2037207) (0.6145833,-0.2023535) (0.6197917,-0.2010987)
      (0.625,-0.1999605) (0.6302083,-0.1989427) (0.6354167,-0.1980493) (0.640625,-0.1972841)
      (0.6458333,-0.1966506) (0.6510417,-0.1961523) (0.65625,-0.1957925) (0.6614583,-0.1955744)
      (0.6666667,-0.1955011)
  }}
\def\ccArc{%
  plot coordinates {
      (0.3333333,0) (0.3385417,0.0280679) (0.34375,0.0555702) (0.3489583,0.0824777)
      (0.3541667,0.1087614) (0.359375,0.1343933) (0.3645833,0.1593458) (0.3697917,0.1835923)
      (0.375,0.2071068) (0.3802083,0.2298641) (0.3854167,0.2518398) (0.390625,0.2730105)
      (0.3958333,0.2933533) (0.4010417,0.3128467) (0.40625,0.3314696) (0.4114583,0.3492022)
      (0.4166667,0.3660254) (0.421875,0.3819213) (0.4270833,0.3968727) (0.4322917,0.4108638)
      (0.4375,0.4238795) (0.4427083,0.4359059) (0.4479167,0.4469301) (0.453125,0.4569403)
      (0.4583333,0.4659258) (0.4635417,0.473877) (0.46875,0.4807853) (0.4739583,0.4866433)
      (0.4791667,0.4914449) (0.484375,0.4951847) (0.4895833,0.4978589) (0.4947917,0.4994646)
      (0.5,0.5) (0.5052083,0.4994646) (0.5104167,0.4978589) (0.515625,0.4951847)
      (0.5208333,0.4914449) (0.5260417,0.4866433) (0.53125,0.4807853) (0.5364583,0.473877)
      (0.5416667,0.4659258) (0.546875,0.4569403) (0.5520833,0.4469301) (0.5572917,0.4359059)
      (0.5625,0.4238795) (0.5677083,0.4108638) (0.5729167,0.3968727) (0.578125,0.3819213)
      (0.5833333,0.3660254) (0.5885417,0.3492022) (0.59375,0.3314696) (0.5989583,0.3128467)
      (0.6041667,0.2933533) (0.609375,0.2730105) (0.6145833,0.2518398) (0.6197917,0.2298641)
      (0.625,0.2071068) (0.6302083,0.1835923) (0.6354167,0.1593458) (0.640625,0.1343933)
      (0.6458333,0.1087614) (0.6510417,0.0824777) (0.65625,0.0555702) (0.6614583,0.0280679)
      (0.6666667,0)
  }}
\def\ccMinL{%
  -0.3044989}
\def\ccMaxL{%
  -0.1955011}
\begin{tikzpicture}[cc plot]
\node[cc head] at (0,80) {(a) Instantaneous rate};
\node[anchor=east] at (121,80) {$\lambda(z)=-1/2-\cos(2\pi z)$};
\begin{scope}[shift={(13,68)},x=102mm,y=12mm]
\fill[Escape!18] \ccArc -- cycle;
\draw[cc axes] (0,.58)--(0,-1.55);
\draw[cc axis] (0,0)--(1.045,0) node[right,black] {$z$};
\foreach \v/\lab in {.5/{1/2},0/0,-1/{-1},-1.5/{-3/2}}
   \draw[cc axes] (0,\v)--++(-2pt,0) node[left,black] {$\lab$};
\foreach \u in {.33333333,.66666667}
  \draw[cc guide] (\u,0)--(\u,-1.55);
\draw[cc model] \ccRate;
\fill[Escape] (.33333333,0) circle (2.1pt);
\fill[Escape] (.66666667,0) circle (2.1pt);
\node[above left] at (.328,0) {$1/3$};
\node[above right] at (.672,0) {$2/3$};
\node at (.50,-.66) {positive area $J$};
\draw[cc axis] (.5,-.46)--(.5,.12);
\node[above] at (1,0) {$1$};
\end{scope}
\node[cc head] at (0,43) {(b) Accumulated rate};
\node[anchor=east] at (121,43) {$L(z)=-z/2-\sin(2\pi z)/(2\pi)$};
\begin{scope}[shift={(13,36)},x=102mm,y=60mm]
\draw[cc axes] (0,0)--(0,-.51);
\draw[cc axis] (0,0)--(1.045,0) node[right,black] {$z$};
\foreach \v/\lab in {0/0,-.25/{-1/4},-.5/{-1/2}}
   \draw[cc axes] (0,\v)--++(-2pt,0) node[left,black] {$\lab$};
\draw[cc grid] (0,-.5)--(1,-.5);
\draw[cc guide] (.33333333,0)--(.33333333,\ccMinL);
\draw[cc guide] (.66666667,0)--(.66666667,\ccMaxL);
\draw[cc guide] (.33333333,\ccMinL)--(.94,\ccMinL);
\draw[cc guide] (.66666667,\ccMaxL)--(.94,\ccMaxL);
\draw[cc model] \ccPrimitive;
\draw[white,line width=1.6pt] \ccIncrease;
\draw[cc loss,dash pattern=on 3.6pt off 1.5pt] \ccIncrease;
\fill[Escape] (.33333333,\ccMinL) circle (2.2pt);
\fill[Escape] (.66666667,\ccMaxL) circle (2.2pt);
\node[above] at (.33333333,0) {$s_*$};
\node[above] at (.66666667,0) {$z_*$};
\draw[cc axes,{Stealth[length=1.4mm]}-{Stealth[length=1.4mm]}]
    (.937,\ccMinL)--(.937,\ccMaxL) node[midway,right,black] {$J$};
\fill (1,-.5) circle (2.2pt);
\node at (.805,-.444) {$\Lambda=-1/2$};
\node[above] at (1,0) {$1$};
\end{scope}
\end{tikzpicture}
\caption{The shaded integral in (a) equals the dashed rise in (b).
The curves sample $\lambda$ and its primitive in the example
of Theorem~\ref{thm:threshold}.}
\label{fig:gain}
\end{figure}
% END ILLUSTRATION gain
\begin{proof}
We compute the rate, evaluate the leading factor in
\eqref{eq:prefactor} and test the condition $\|G\|_\infty<r$
of Proposition~\ref{prop:nonneutral}.

\bhead{Step 1. Growth over one circuit.}
For $\Lambda<0$, integration from $z-1$ to $z$ gives
\[
 G(\theta,z)=e^{\Lambda/\eps}G(\theta-\Omega,z)+
 \frac{b_\eps}{\eps}\int_{z-1}^z e^{(L(z)-L(s))/\eps}
       \psi(s) f(\theta+(s-z)/\eps)\,\dd s .
\]
For $\Lambda>0$ we solve backwards over $[z,z+1]$. Writing
the future integration variable as $s+1$ and using
$L(s+1)=L(s)+\Lambda$, we obtain
\[
 \begin{aligned}
 G(\theta,z)&=e^{-\Lambda/\eps}G(\theta+\Omega,z)\\
 &\quad-\frac{b_\eps}{\eps}\int_{z-1}^z
 e^{(L(z)-L(s)-\Lambda)/\eps}
       \psi(s) f(\theta+(s-z)/\eps+\Omega)\,\dd s .
 \end{aligned}
\]
For $b_\eps\ne0$ all terms in either iteration have the same
sign since $\psi\ge0$ and $f>0$. We sum the geometric weights
at fixed $z$ and then maximize to obtain
\[
 \begin{gathered}
  (\min f)K_\eps\le\frac{\|G\|_\infty}{|b_\eps|}
                        \le(\max f)K_\eps,\\
  K_\eps=\frac{\displaystyle\max_{0\le z\le1}
       \int_{z-1}^{z} e^{(L(z)-L(s)-\max(0,\Lambda))/\eps}
                        \psi(s)\,\dd s}
                  {\eps(1-e^{-|\Lambda|/\eps})}.
 \end{gathered}
\]
Simultaneous integer shifts of $s,z$ preserve $L(z)-L(s)$.
Thus \eqref{eq:rate} bounds the exponential by $e^{J/\eps}$ on the support.
For any rate just below $J$, continuity and the definition of
support give a fixed $z$ and an interval of $s$ on which the
rate exceeds this value and $\psi$ has a positive lower bound.
We may approximate endpoints by interior points. Taking
$\eps\log$ gives the asserted limit with $J$ as in \eqref{eq:rate}.

\bhead{Step 2. The leading factor.}
For the specified $\lambda$ we have $\Lambda=-1/2$. The only
positive arc in a turn is $(1/3,2/3)$, with integral $J$ in
\eqref{eq:prefactor}. The maximizing pair is unique modulo
translation, with $s_*=1/3$, $z_*=2/3$ and $L''(s_*)=\pi\sqrt3$.
Outside a small neighbourhood of this pair the rate drops by
a fixed amount.

For $z$ near $z_*$ we localize by a cutoff equal to one near
$s_*$ and factor out $e^{(L(z)-L(s_*))/\eps}$. Replacing $f$
by $\bar f$ in the remaining integral incurs an error $O(\eps)$
uniformly in $\theta,z$ before multiplication by $1/\eps$.
Indeed, we integrate by parts with a bounded periodic primitive
of $f-\bar f$. The smooth amplitude times
$e^{-(L(s)-L(s_*))/\eps}$ has uniformly bounded variation by
monotonicity of the exponential on either side of $s_*$.
For the mean term, $s=s_*+\sqrt\eps\,t$, Taylor's formula and
Gaussian domination give
$\sqrt\eps\,\bar f\psi(s_*)\sqrt{2\pi/L''(s_*)}(1+o(1))$.
The remaining factor is largest at $z_*$. Later circuits
contribute exponentially less.

\bhead{Step 3. Confinement and the selected passages.}
For $B_0\ne0$, substituting $b_\eps=B_0\sqrt\eps\,e^{-J/\eps}$
in \eqref{eq:prefactor} gives
$\|G\|_\infty\to |B_0|\bar f\psi(1/3)\sqrt{2/\sqrt3}$.
Comparing this limit with $r$ gives the two strict alternatives
by Proposition~\ref{prop:nonneutral}. The product $\psi f$ is
nonnegative everywhere and positive for every phase on an
arc about $1/3$. The kernel in \eqref{eq:affine} is positive,
as are all weights in \eqref{eq:series} since $\Lambda=-1/2$.
Hence for every $\theta$
\[
  \sgn G(\theta,0)=\sgn I_\eps(\theta)
           =\sgn b_\eps=\sgn B_0 .
\]
By Proposition~\ref{prop:nonneutral} the torus misses every
selected passage. For $B_0=0$ the graph is identically zero.
\end{proof}

If $|B_0|\bar f\psi(1/3)\sqrt{2/\sqrt3}=r$, the leading term
in \eqref{eq:prefactor} does not decide the strict inequality
$\|G\|_\infty<r$ of Proposition~\ref{prop:nonneutral}. Since
the specified $b_\eps$ is flat, the two strict alternatives can
occur for vector fields with identical jets in $\eps$ at zero.

\subsection{Neutral transport and an arithmetic obstruction}

Suppose $\Lambda=0$. In \eqref{eq:affine} write $I=I_\eps$.
The equation for a graph at the cut is the classical additive
cohomological equation
\begin{equation}\label{eq:cohom}
                 G(\theta+\Omega)-G(\theta)=I(\theta).
\end{equation}
For an irrational rotation the Gottschalk--Hedlund theorem
\cite[p.~9]{CNP} gives a continuous solution if the partial
sums of $I$ along one forward orbit are bounded. The Fourier
divisors for smooth solutions appear in the proof of
\cite[Proposition~2.3]{AK}. We also need to know whether every
embedded torus is a graph. For rational rotations a compact
invariant set, a torus and a graph have three distinct existence
criteria.

\begin{proposition}\label{prop:neutral}
Suppose $\Lambda=0$ in \eqref{eq:gate}.
If $\Omega=p/q$ in lowest terms, put
$S_q(\theta)=\sum_{j=0}^{q-1} I(\theta+j\Omega)$.
The following conditions are necessary and sufficient in the
respective cases.
\[
\begin{array}{ll}
 \text{Nonempty compact invariant set} & S_q^{-1}(0)\ne\varnothing,\\
 \text{Embedded invariant two-torus} & \operatorname{int} S_q^{-1}(0)\ne\varnothing,\\
 \text{Invariant graph over the whole base} & S_q\equiv0 .
\end{array}
\]

If $\Omega$ is irrational, a nonempty compact invariant set exists
exactly when \eqref{eq:cohom} has a continuous solution.
An embedded $C^1$ invariant torus exists exactly when it has a
$C^1$ solution, and each such torus is a graph. For $j=0,1$
the corresponding $C^j$ test is zero mean of $I$ and convergence
in $C^j$ of the Fej\'er sums with coefficients
\begin{equation}\label{eq:fourier}
 \widehat G_n=\frac{\widehat I_n}{e^{2\pi\ii n\Omega}-1}
          \quad(n\ne0),\qquad \widehat G_0=0 .
\end{equation}
\end{proposition}

\begin{proof}
The two cases differ in how a compact invariant set projects
onto the phase circle.

\bhead{Case 1. Rational rotation.}
The $q$th return adds $S_q$ to the height. Every point of a
compact invariant set on $z=0$ must satisfy $S_q(\theta)=0$.
Conversely, each zero gives a periodic orbit through any
height at that phase.

Since $\dot z=\eps>0$, a torus meets $z=0$ in a nonempty
compact one-manifold. No circle there lies in a vertical line,
so its projection contains an interval. Conversely, in an open
interval of zeros we choose a smooth oval whose projection
misses its first $q-1$ translates. The $q$th return fixes this
oval pointwise, so its iterates suspend to a torus by
Proposition~\ref{prop:matching}. A graph requires $S_q\equiv0$,
which suffices since then $G=q^{-1}\sum_{j=0}^{q-1}j I(\theta+j\Omega)$
solves the equation.

\bhead{Case 2. Irrational rotation.}
By density a nonempty compact invariant set on the section
projects onto the whole circle. The fibre maximum is upper semicontinuous
and the minimum lower semicontinuous. Both obey \eqref{eq:cohom}.
Their difference is invariant and upper semicontinuous, so its
closed maximum set contains a dense orbit. The difference is
constant and both functions are continuous. Conversely, a
continuous solution suspends to a compact invariant set.
Subtracting it from the height conjugates the return to a
rotation times the identity. In these coordinates each orbit closure on the section is
a horizontal circle. In the original coordinates it is a translate
of the solution graph.

For an embedded $C^1$ torus the section is a compact
one-manifold. Each graph circle in it is a component by
openness and compactness. Each component is invariant, so
connectedness of the torus allows only one. A vertical tangent
would remain vertical along a dense orbit and hence everywhere,
contradicting full projection. Thus the graph is $C^1$. The
converse follows by suspension.

Taking Fourier coefficients in \eqref{eq:cohom} gives zero
mean of $I$ and, after normalization, \eqref{eq:fourier}.
Fej\'er means of continuous functions converge uniformly since
their nonnegative kernels have mass one and their mass outside
any neighbourhood of zero tends to zero. Differentiation
commutes with the means for $C^1$ functions. Conversely, if
the prescribed means converge, their limit solves the equation
by convergence of the corresponding means of $I$.
\end{proof}

\bhead{Two sequences in one smooth family.}
With a single forcing profile we exclude every nonempty compact
invariant set along one sequence of parameters. Along another,
each passage lies on some torus, yet no torus contains the
whole cylinder.
Take $\lambda(z)=-\cos(2\pi z)$, so
$L(z)=-\sin(2\pi z)/(2\pi)$. Choose $\psi$ supported in
$(d,1-d)$ with integral one and $D_0>1/(2\pi)$. Set
\begin{equation}\label{eq:flat}
   F_\eps(\theta,z)=\eps\,\psi(z)
        e^{(L(z)-D_0)/\eps}\,R(\theta-z/\eps).
\end{equation}
We use the lift on the support and set $F_\eps=0$ for
$\eps\le0$. For every smooth periodic $R$ this extension is
smooth and flat, since $L(z)-D_0$ is uniformly negative and
each finite derivative introduces at most a power of $1/\eps$.
Substitution in \eqref{eq:affine} gives $I=e^{-D_0/\eps}R$.

Set
\[
    \omega_L=\sum_{n=1}^\infty 10^{-n!},\qquad
    q_n=10^{n!},\qquad
    R(\theta)=\sum_{n=3}^\infty q_n^{-n/2}
                              \cos(2\pi q_n\theta).
\]
The series for $R$ has mean zero and all its derivative series
converge absolutely. The nonperiodic decimal expansion of
$\omega_L$ gives an irrational number with
$\dist(q_n\omega_L,\Z)\le 2 q_n^{-n}$. At each
$\eps_j=1/(j+\omega_L)$ the numerator in \eqref{eq:fourier}
at $q_n$ has modulus $e^{-D_0/\eps_j}q_n^{-n/2}/2$, whereas
the denominator has modulus at most $4\pi q_n^{-n}$.
The coefficients are therefore unbounded as $n\to\infty$.
There is no continuous solution and hence no nonempty compact
invariant set. For large $j$ the local maximal passage persists.

For $\tilde\eps_j=1/(j+\sqrt2-1)$ we have
$\dist(n(\sqrt2-1),\Z)\ge c/|n|$ for $n\ne0$. Indeed, if $m$
is the nearest integer to $n\sqrt2$, multiplying the difference
by the conjugate sum gives the nonzero integer $2n^2-m^2$.
By rapid decay of the coefficients of $R$, \eqref{eq:fourier}
now gives a smooth solution of size $O(e^{-D_0/\tilde\eps_j})$
at the cut. Along the whole trip variation of constants bounds
its size by $C\exp[-(D_0-\max L)/\tilde\eps_j]$.

For each $\theta_0$ we may replace the solution $G$ at the cut
by $G-G(\theta_0)$. The change in height at $z$ is
$-e^{L(z)/\tilde\eps_j}G(\theta_0)$, which satisfies the same
bound. This torus contains the passage through
$(\theta_0,0,0,0,0)$ in coordinates $(\theta,z,U,V,g)$.
Since $\Omega=\sqrt2-1$ at $\tilde\eps_j$, the irrational case
of Proposition~\ref{prop:neutral} implies that every invariant
torus is a graph. To contain the entire cylinder it would need $G\equiv0$
on the cut, impossible by \eqref{eq:cohom} since $R\not\equiv0$.
For $R=0$ the whole cylinder closes. Thus the full local
dynamics and all global parameter jets together leave closure
undetermined.
\section{Closing selected passages near a resonant folded node}
\label{sec:select}

So far we have fixed one cylinder of strong passages at a time.
Can a single return distinguish several cylinders approaching
the same weak direction? In the model below the intersections
of the sheets coalesce on a central section as $\eps\to0$.
Their continuations remain separated at a fixed exit. We use
the exit heights to prescribe which cylinders close.

\subsection{Intersections near the weak solution}

In \eqref{eq:model} take $\lambda=N+\delta$ near a fixed integer
$N\ge2$, with the same graph \eqref{eq:modelgraph} at both
ends. At $\delta=0$ the ratio of strong to weak speed is $N$.
The reversible bifurcation at this ratio is known
\cite[Theorem~1.4]{K}. To estimate separation at the exit we
compute its coefficients for these sheets in a fixed coordinate
on the central section.

Set $p=N-1$. We take one of the following smooth detunings, with
$\nu$ fixed independently of $\eps$,
\begin{equation}\label{eq:selectedratios}
 \delta=
 \begin{cases}
       \nu\eps^{p/2},\quad \nu\ne0 & N\ \text{odd},\\
       \nu\eps^p,\quad \nu<0 & N\ \text{even}.
 \end{cases}
\end{equation}
For the calculation we first treat $\delta$ as a free small
parameter. With $t=w/h$ as independent variable and $u=x/h-t$,
$b=M-1$ in the notation of Section~\ref{sec:quadratic}, we obtain
\begin{equation}\label{eq:weber}
 u'=b,\qquad b'=tb-Nu+ub-\delta u,\qquad
 \mathcal H_N u:=u''-tu'+Nu=uu'-\delta u .
\end{equation}
In the coordinates of \cite[Eq.~(1.1)]{K} the same equations
have $(X,Y,Z)=(y/(2\eps),w/h,x/(2h))$, with
$X'=\lambda Y/2-(1+\lambda)Z$, $Y'=1$ and $Z'=X+Z^2$.
Thus the parameter denoted by $\mu$ there is $\lambda$ here.

The exact weak solution of \eqref{eq:weber} is $(u,b)=(0,0)$.
For large fixed $K$ the data on the two sheets at $t=\pm K$
satisfy
\begin{equation}\label{eq:endgraph}
 b=m_+(1+u/t,t^{-2},N+\delta)-1 .
\end{equation}
Transporting these data to $t=0$ gives two curves through the
origin, independent of $h$. We study the curves near the origin,
choosing the graph in \eqref{eq:endgraph} with at least six
continuous derivatives.

Let $H_j$ be the monic Hermite polynomials given by
$\exp(tz-z^2/2)=\sum_{j\ge0}H_j(t)z^j/j!$. Write $\av{f}$ for
the integral against standard normal probability on $\R$.
Differentiation and Gaussian integration of products of generating
functions give
\[
 H'_j=jH_{j-1},\quad
 \mathcal H_N H_j=(N-j)H_j,\quad
 \av{H_iH_j}=i!\,\mathbf1_{i=j}.
\]
The derivative identity holds for $j\ge1$. Put
$H=H_N$, $c=(H(0),H'(0))$ and $n=(-H'(0),H(0))$.
For $V_\pm=(u_\pm(0),b_\pm(0))$ transported from $\pm K$,
we use the component along $c$ as parameter and define the gap by
\begin{equation}\label{eq:gapF}
 c\cdot V_\pm=|c|^2s,\qquad
 \cF(s,\delta)=\frac{n\cdot(V_--V_+)}{\sqrt{2\pi}\,N!}.
\end{equation}
The following calculation justifies the parametrization and
counts the zeros of $\cF$ near $s=0$.

\begin{lemma}\label{lem:resroots}
The projections in \eqref{eq:gapF} are regular on a fixed
neighbourhood of zero for small $\delta$. In that neighbourhood
$s=0$ is the only intersection at $\delta=0$. For
\eqref{eq:selectedratios} and all sufficiently small $\eps>0$,
the intersections consist of $s_0=0$ and the following additional
values.
\[
 \begin{array}{ll}
 N\ \mathrm{odd}:&
     s_1\sim \delta/Q_N,\qquad Q_N=\av{H^2H'}/N!>0,\\
 N\ \mathrm{even}:&
     s_\pm\sim\pm\sqrt{\delta/D_N},\qquad
        D_N=\av{H(HW)'}/N!<0 .
 \end{array}
\]
For even $N$, $W$ is the odd polynomial satisfying
$\mathcal H_N W=HH'$. In particular $s_i/h^p$ tends to a finite
nonzero limit for each $i\ne0$.
\end{lemma}

\begin{proof}
We identify the common tangent at resonance, compute the first
nonzero coefficients of the gap using \eqref{eq:weber} and
then count the nearby zeros.

\bhead{Step 1. The two half-lines.}
On each end $|t|\ge K$ we differentiate solutions on
\eqref{eq:endgraph} at the weak solution over finite intervals.
The required derivatives in the initial coordinate and $\delta$
grow at most polynomially. Indeed the linear coefficient of
$u'=m_+(1+u/t,t^{-2},N+\delta)-1$ at $u=0$ is $O(1/|t|)$.
Thus the propagator from $|t|=r$ to $|t|=R\ge r$ is bounded
by $(R/r)^C$. Higher derivatives have forcing terms formed from
products of lower derivatives with bounded coefficients. Variation
of constants gives the bounds inductively, also for $b$ by
\eqref{eq:endgraph}. On arbitrarily long intervals we need
derivatives only at the weak solution.

At $\delta=0$ either tangent therefore solves
$\mathcal H_N U=0$ with $U,U'$ polynomially bounded at the
corresponding end. For $\mathcal H_N U=f$ we have
\begin{equation}\label{eq:adjoint}
 (e^{-t^2/2}(H U'-H'U))'=e^{-t^2/2}H f .
\end{equation}
For $f=0$ the weighted Wronskian is constant and tends to zero
at that end, so $U$ is a multiple of $H$. Invertibility of the
flow gives a nonzero tangent and uniqueness for the equation
gives $c\ne0$. Thus the projections are regular at the origin
and nearby. At $(s,\delta)=(0,0)$ the normalized derivatives
in $s$ are $(H,H')$ on both halves. For given $f$ the same
argument applied to differences proves uniqueness, if a solution
exists, with prescribed projection at zero and polynomial growth
at the chosen end.

\bhead{Step 2. The first nonzero terms.}
The weak solution gives $\cF(0,\delta)=0$. For any Taylor
coefficient at $(0,0)$ with common forcing $f$, we integrate
\eqref{eq:adjoint} from each end to zero. Subtraction in the
order $V_--V_+$ gives $\av{Hf}/N!$ for the gap coefficient.
Hence the coefficient of $s\delta$ is $-\av{H^2}/N!=-1$ and
that of $s^2$ is $\av{H^2H'}/N!$. The generating function gives
\begin{equation}\label{eq:product}
 H_i H_j=\sum_{r=0}^{\min(i,j)}
       r!\binom{i}{r}\binom{j}{r}H_{i+j-2r}.
\end{equation}
In $HH'$ the coefficient of $H_N$ is positive for odd $N$
and zero for even $N$. In the even case $\mathcal H_N$ is
invertible on odd polynomials, so we obtain $W$. Since $c$
is horizontal and $W(0)=0$, the projection of $(W(0),W'(0))$
along $c$ vanishes. By Step~1, $W$ is the coefficient of
$s^2$ in $u$ on both halves. The cubic forcing is then
$(HW)'$, giving the stated $D_N$.

To find its sign, integrate by parts to get
$\av{H(HW)'}=\av{H_{N+1}H W}$. In degree $m=2N-1-2j$,
$0\le j\le N-1$, the coefficients of $HH'$ and $H_{N+1}H$
in the Hermite basis are, by \eqref{eq:product},
\[
        a_j=\frac{(N!)^2}{j!(N-j)!(N-1-j)!},\qquad
        b_j=\frac{N+1}{j+1}a_j .
\]
Thus $N!D_N=\sum_j a_j b_j m!/(N-m)$ for the ordered
difference $V_--V_+$ in \eqref{eq:gapF}. Following
\cite[Eqs.~(3.15)--(3.16)]{K}, we pair each $j<(N-1)/2$
with $N-1-j$. The denominators have opposite signs and
equal absolute values. After cancellation of factorials,
the ratio of the absolute value of the negative summand
to the positive summand is
\[
              \frac{\binom{2(N-j)}{N-j}}{\binom{2(j+1)}{j+1}}>1 ,
\]
since $N-j>j+1$. Hence $D_N<0$. For example $D_2=-24$
and $Q_3=18$.

\bhead{Step 3. Zeros near the weak solution.}
By division $J(s,\delta)=\cF(s,\delta)/s$ extends to a $C^5$
function with $J(0,\delta)=-\delta+O(\delta^2)$. For odd $N$,
$J_s(0,0)=Q_N>0$, so the implicit function theorem gives one
nearby root of $J$, nonzero for small nonzero $\delta$.

For even $N$, reflection $(t,u,b)\mapsto(-t,-u,b)$ interchanges
the graphs and replaces $s$ by $-s$. Thus $\cF$ is odd in $s$ and $J$
is even. Since $J_{ss}(0,0)=2D_N<0$, $J$ is strictly concave
on a fixed small interval with negative endpoint values. Its
maximum is at zero, giving two nonzero roots for small $\delta<0$
and none for $\delta\ge0$. Taylor's formula gives the stated
asymptotics.
\end{proof}

The additional solutions oscillate about the weak solution.
Indeed $u_i/s_i\to H_N$ in $C^1[-K,K]$ by Step~1 and smooth
dependence on the central data. Orthogonality to all polynomials
of degree $<N$ implies that $H_N$ has $N$ simple real roots.
Otherwise the product of $H_N$ with the polynomial having
simple roots exactly at its sign changes would have constant
sign and nonzero integral, contradicting orthogonality. For
$K$ beyond all the roots, each additional solution therefore
crosses $u=0$ exactly $N$ times on this interval.

% BEGIN ILLUSTRATION resonance
In Figure~\ref{fig:resonance}(a,b) the dashed line $s=0$ is
exact and the solid curves show the leading terms in
Lemma~\ref{lem:resroots}. For example, at negative detuning
in (a) the polynomial has three roots. Each additional
solution has the same limiting profile $H_2$ after division
by $s_i$, with two zeros in (c).

\begin{figure}[htb]
\centering
% Generated by tools/curves.py. Coordinates are for drawing only.
\def\ccEvenGap{%
  (-6,-50) .. controls (2,-16.6666667) and (2,16.6666667) .. (-6,50)}
\def\ccOddGap{%
  (-9,-5) .. controls (-3,-1.6666667) and (3,1.6666667) .. (9,5)}
\def\ccEvenLimit{%
  (-2,3)
  .. controls (-1.3333333,0.3333333) and (-0.6666667,-1) .. (0,-1)
  .. controls (0.6666667,-1) and (1.3333333,0.3333333) .. (2,3)}
\def\ccOddLimit{%
  (-2,-2)
  .. controls (-1.6666667,1) and (-1.3333333,2) .. (-1,2)
  .. controls (-0.3333333,2) and (0.3333333,-2) .. (1,-2)
  .. controls (1.3333333,-2) and (1.6666667,-1) .. (2,2)}
\def\ccEvenZeros{%
  \draw[Passage,fill=white,line width=.8pt] (-1,0) circle (2.1pt);
  \draw[Passage,fill=white,line width=.8pt] (1,0) circle (2.1pt);}
\def\ccOddZeros{%
  \draw[Passage,fill=white,line width=.8pt] (-1.7320508,0) circle (2.1pt);
  \draw[Passage,fill=white,line width=.8pt] (0,0) circle (2.1pt);
  \draw[Passage,fill=white,line width=.8pt] (1.7320508,0) circle (2.1pt);}
\begin{tikzpicture}[cc plot]
\node[cc head] at (0,82) {(a) $N=2$};
\node[anchor=east] at (57,82) {$s(-\delta-24s^2)=0$};
\node[cc head] at (64,82) {(b) $N=3$};
\node[anchor=east] at (121,82) {$s(-\delta+18s)=0$};
% Plot units are 100 delta horizontally and 1000 s vertically.
\begin{scope}[shift={(32,60)},x=3.5mm,y=.255mm]
\draw[cc grid] (0,-50)--(0,50);
\draw[cc axes] (-6,50) node[above=2pt,black] {$s$}--(-6,-50)--(6,-50)
   node[right=3pt,black] {$\delta$};
\foreach \v/\lab in {-50/-0.05,0/0,50/0.05} \node[left=1pt] at (-6,\v) {$\lab$};
\foreach \u/\lab in {-6/-0.06,0/0,6/0.06} \node[below=2pt] at (\u,-50) {$\lab$};
\draw[cc positive] (-6,0)--(6,0);
\draw[cc selected] \ccEvenGap;
\fill (0,0) circle (2pt);
\end{scope}
\begin{scope}[shift={(96,60)},x=2.333333mm,y=2.55mm]
\draw[cc grid] (0,-5)--(0,5);
\draw[cc axes] (-9,5) node[above=2pt,black] {$s$}--(-9,-5)--(9,-5)
    node[right=3pt,black] {$\delta$};
\foreach \v/\lab in {-5/-0.005,0/0,5/0.005} \node[left=1pt] at (-9,\v) {$\lab$};
\foreach \u/\lab in {-9/-0.09,0/0,9/0.09} \node[below=2pt] at (\u,-5) {$\lab$};
\draw[cc positive] (-9,0)--(9,0);
\draw[cc selected] \ccOddGap;
\fill (0,0) circle (2pt);
\end{scope}
\node[cc head] at (0,36) {(c) $H_2(t)=t^2-1$};
\node[cc head] at (64,36) {(d) $H_3(t)=t^3-3t$};
\foreach \base in {32,96}{
  \begin{scope}[shift={(\base,15)},x=10.5mm,y=5mm]
   \draw[cc axes] (-2,3)--(-2,-2.38)--(2,-2.38) node[right=2pt,black] {$t$};
   \draw[cc grid] (-2,0)--(2,0);
   \foreach \u in {-2,-1,0,1,2}
      \draw[cc axes] (\u,-2.38)--++(0,-2pt) node[below,black] {$\u$};
   \foreach \v in {-2,0,2,3}
      \node[left=1pt] at (-2,\v) {$\v$};
  \end{scope}
}
\begin{scope}[shift={(32,15)},x=10.5mm,y=5mm]
 \draw[cc selected] \ccEvenLimit;
 \ccEvenZeros
\end{scope}
\begin{scope}[shift={(96,15)},x=10.5mm,y=5mm]
 \draw[cc selected] \ccOddLimit;
 \ccOddZeros
\end{scope}
\end{tikzpicture}
\caption{Leading zero sets of the gap \eqref{eq:gapF} in
(a,b) and limiting profiles in (c,d), with open circles at
the zeros of $H_N$ in $t=w/h$.}
\label{fig:resonance}
\end{figure}
% END ILLUSTRATION resonance
\subsection{Separation at a fixed exit}

To prove maximality we must continue the solutions
$x_i(w),y_i(w)$ from Lemma~\ref{lem:resroots} to fixed regular
patches on both sides. We show that growth away from the centre
compensates for the initial separation of order $h^p$.

\begin{lemma}\label{lem:exitvalues}
For every sufficiently small fixed $a_0>0$ and all sufficiently
small $\eps>0$ depending on $a_0$, the solutions exist on
$[-a_0,a_0]$ and give cylinders of maximal passages for all
fast phases. The numbers $y_i(a_0)$ lie in pairwise disjoint
fixed closed intervals, one for each index. For $i\ne0$,
\[
  \sgn(y_i(a_0)-y_0(a_0))=-\sgn s_i,\qquad
  |y_i(a_0)-y_0(a_0)|\asymp a_0^{p+2}.
\]
The comparison constants can depend on $N,\nu$.
\end{lemma}

\begin{proof}
We estimate growth on both ends and compare the exit heights.

\bhead{Step 1. Growth on the sheets.}
For each additional solution let $W_1=x_i(w)/w-1$. At
$w=\pm Kh$ comparison with the weak solution $x_0(w)=w$
at the same $\delta$ gives
\[
 W_1(\pm Kh)=\left(H_N(\pm K)/(\pm K)+o(1)\right)s_i .
\]
Both coefficients are nonzero and the positive-end coefficient
is positive. Now $M=m_+(1+W_1,\eps/w^2,N+\delta)$ and
$\dd x_i/\dd w=M$. By \eqref{eq:modelgraph},
\begin{equation}\label{eq:selectgrowth}
 \frac{\dd W_1}{\dd\log |w|}=M-1-W_1
       =\left(p+\delta+O(|W_1|+\eps/w^2)\right)W_1 .
\end{equation}
We fix $K$ large and a threshold for $|W_1|$ small enough
that the coefficient is at least $p/2$. Up to this threshold,
$\int |W_1|\dd\log|w|\le2|W_1(w)|/p$ on the outward interval
ending at $w$. Also $\int_{Kh}^{a_0}\eps r^{-2}\dd\log r\le1/(2K^2)$.
Integrating the logarithmic growth rate now gives
\[
 |W_1(w)|\asymp h^p(|w|/(Kh))^{p+\delta}\asymp |w|^p
\]
since $\delta\log h\to0$. The upper bound on $\eps$ may depend
on $a_0$, but the comparison constants are uniform for $a_0$
in a small fixed range. Choosing $a_0$ small prevents $|W_1|$
from reaching the threshold. Thus each end extends on its
regular sheet across, for example, $a_0/4\le |w|\le a_0/2$
in slow time $a_0/4$. The same holds for the weak solution.
Independence of the normal variables from phase gives the
cylinders.

\bhead{Step 2. Exit heights.}
At $w=a_0$ we have
\[
 y_i-y_0=-a_0^2 W_1(1+W_1/2)+\eps\,O(|W_1|),\qquad
 y_0=-a_0^2/2+\eps .
\]
By \eqref{eq:selectgrowth}, $W_1$ retains the sign of $s_i$
on the positive end. At most one solution has each nonzero
sign there. For fixed $a_0$, the common shift $\eps$ eventually
falls below any prescribed fraction of $a_0^{p+2}$. The height
estimate and the fixed disjoint intervals follow.
\end{proof}

\subsection{Exact control of the closing subset}

We can now modify the return separately on the intervals of
Lemma~\ref{lem:exitvalues}. Fix $N,\nu$ as in
\eqref{eq:selectedratios} and $a_0$ as in the lemma. Let $z$
be a periodic slow coordinate of speed $\eps$. Choose a smooth
periodic $w=\chi(z)$ equal to $z$ on $|z|\le a_0/2$ in the
local lift. It increases to $a_0$, stays there on
$[z_a,z_b]\subset(0,1)$, decreases to $-a_0$ and increases
to zero at $1$. We obtain $\chi$ by integrating smooth
derivatives with the prescribed signs and integrals and unit
value near zero. For $(x,y)\in\R^2$ choose smooth bounded
functions $P,Q$ with bounded spatial derivatives. On a fixed
local box set
\[
      P=y+x^2/2,\qquad Q=-(1+N+\delta)x+(N+\delta)w .
\]
Take this box large enough to contain the small profiles on
$|w|\le a_0$. Smooth cutoffs outside also give complete
equations for every fixed $\eps>0$.

Let $\psi,\psi_0$ be smooth with supports in $(z_a,z_b)$,
$\int\psi=1$, $\psi_0$ nonconstant. Put $\tau=e^{-1/\eps}$
for $\eps>0$, and let $B_0(y)$ be a bounded smooth scalar
function. For a smooth $R$ on $\T$ consider
\begin{equation}\label{eq:selectsys}
 \begin{aligned}
 \dot z&=\eps,\qquad
 \dot\theta=1+\chi'(z)H(\chi(z),x,y),\\
 \dot x&=\chi'(z)P(x,y,\chi(z))
   +\eps\tau\bigl[\psi(z)B_0(y)R(\vartheta)
                          +\psi_0'(z)\cos(2\pi\vartheta)\bigr],\\
 \dot y&=\eps\chi'(z)Q(x,y,\chi(z)),\qquad
                     \vartheta=\theta-(z-z_a)/\eps .
 \end{aligned}
\end{equation}
Here $\theta\in\T$ and we suppress the dependence of $Q$
on $\delta$. We use the indicated lift of $z$ only in the
supported term, which extends smoothly by zero for $\eps\le0$
by flatness. The smooth function $H$ in \eqref{eq:selectsys}
vanishes for $|w|\le a_0/2$, depends nontrivially on $x$
elsewhere and satisfies $\|\chi'H\|_\infty<1/2$. When $\tau>0$
the phase affects the transverse motion on one arc and receives
feedback on another. Near the fold the system is exactly
\eqref{eq:model} with $w=z$ and $\lambda=N+\delta$.
The cylinder of index $i$ is the local annulus
\[
 \big\{(\theta,z,x_i(z),y_i(z)):\theta\in\T,\ |z|\le a_0/2\big\}
\]
in the coordinate order $(\theta,z,x,y)$, with the solutions
of Lemma~\ref{lem:exitvalues}. The motion on the constant part
of $\chi$ determines which of these cylinders close.

\begin{theorem}\label{thm:select}
Fix $N,\nu$ as in \eqref{eq:selectedratios} and $a_0$ as in
Lemma~\ref{lem:exitvalues}. Let $\mathcal I=\{0,1\}$ for odd
$N$ and $\mathcal I=\{0,+,-\}$ for even $N$.
For each $S\subseteq\mathcal I$ there are fixed profiles $B_0,R$
for which the smooth family \eqref{eq:selectsys} with
$\tau=e^{-1/\eps}$ has the following properties for all
sufficiently small $\eps>0$. For each $i\in S$ there is a smooth
embedded invariant two-torus containing cylinder $i$. For each
$i\in\mathcal I\setminus S$ no passage of cylinder $i$ belongs
to a compact invariant set. All these families agree on the
local arc and have identical jets of every order at $\eps=0$
throughout the manifold.

In a separate family we allow the coefficient to vanish at
positive $\eps$. Take $B_0=R=1$ and replace $\tau$ throughout
\eqref{eq:selectsys} by
\[
      \widetilde\tau(\eps)=e^{-1/\eps}\bigl(1-\cos(2\pi/\eps)\bigr)
      \qquad(\eps>0),
\]
extended by zero for $\eps\le0$. This single smooth family has
the same local dynamics and jets at zero. For every sufficiently large
integer $j$, each indexed cylinder lies on a smooth embedded
invariant two-torus at $\eps=1/j$, and no nonempty compact
invariant set exists at $\eps=1/(j+1/2)$.
\end{theorem}

\begin{proof}
We compute the return and use its translation to prescribe a
subset or to alternate between the two extreme cases.

\bhead{Step 1. The return at the exit.}
At $z=z_a$ the exact return is
\begin{equation}\label{eq:shelfmap}
     (\theta,x,y)\longmapsto
           (\theta+1/\eps,\ x+\tau B_0(y)R(\theta),\ y).
\end{equation}
On $[z_a,z_b]$ both $\vartheta$ and $y$ are constant. Integration
gives the stated translation in $x$, since $\psi_0'$ integrates
to zero. On the remaining arc the solution in $(x,y)$ is
the value at $w=\chi(z)$ of the solution of
\[
            \dd x/\dd w=P/\eps,\qquad \dd y/\dd w=Q
\]
started at $w=a_0$ with the translated data. The chain rule
verifies this representation even at turning points. The path
from $a_0$ to $-a_0$ and back ends at the same data. Along
this path the angular correction is the integral of
$H(w,x(w),y(w))\,\dd w/\eps$, so the two directions cancel.

\bhead{Step 2. A prescribed subset.}
Let $R=1$. By Lemma~\ref{lem:exitvalues} we may choose one
$B_0$ equal to zero on the closed intervals indexed by $S$
and one on the others. From $z=a_0/2$ to $z_a$ the passages
of cylinder $i$ continue as $(x_i(\chi(z)),y_i(\chi(z)))$.
The angular correction is independent of the initial phase,
so their trace at $z_a$ is the full phase circle at
$(x_i(a_0),y_i(a_0))$. For $i\in S$, \eqref{eq:shelfmap} acts by rotation
on this circle. Since $z$ has positive constant speed, this
is a first return. Proposition~\ref{prop:matching} gives the
torus by suspension.

For $i\notin S$ successive visits have the same $y$, so $x$
increases by $\tau$ each time and is unbounded at fixed $\eps>0$.
The cutoffs ensure that \eqref{eq:shelfmap} holds throughout
$\T\times\R^2$.

\bhead{Step 3. Two sequences for one family.}
For $B_0=R=1$ and the modified coefficient $\widetilde\tau$,
Step~1 gives \eqref{eq:shelfmap} with translation
$\widetilde\tau(\eps)$. Derivatives of the oscillatory factors
in the supported term grow at most as powers of $1/\eps$.
In both constructions this term is flat at zero and vanishes
on the local arc. At $\eps=1/j$ the translation is zero, so
each indexed circle suspends as in Step~2 for large $j$.
At $\eps=1/(j+1/2)$ every visit increases $x$ by
$2e^{-1/\eps}>0$. Every orbit visits $z_a$ once per circuit,
so no nonempty compact invariant set exists.
\end{proof}

% BEGIN ILLUSTRATION selection
Figure~\ref{fig:selection}(a) uses \eqref{eq:shelfmap} with
$N=2$, $\nu<0$, $R=1$ and $S=\{+,-\}$. At $z=z_a$ we measure
$x$ from the first visit on each cylinder and suppress the
phase. The five visits $n=0,\ldots,4$ project to a single
point on each selected row and to five distinct points on
the middle row. Panel~(b) uses the separate family with
$B_0=R=1$ and coefficient $\widetilde\tau$. Here the horizontal
variable is the fractional part of $1/\eps$.

\begin{figure}[htbp]
\centering
% Generated by tools/curves.py. Coordinates are for drawing only.
\def\ccDrift{%
  \draw[Escape,fill=white,line width=.9pt] (0,0) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);
  \draw[Escape,fill=white,line width=.9pt] (1,0) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);
  \draw[Escape,fill=white,line width=.9pt] (2,0) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);
  \draw[Escape,fill=white,line width=.9pt] (3,0) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);
  \draw[Escape,fill=white,line width=.9pt] (4,0) ++(-2.2pt,-2.2pt) rectangle ++(4.4pt,4.4pt);}
\def\ccReplace{%
  plot coordinates {
      (0,0) (0.00625,0.000771) (0.0125,0.0030827) (0.01875,0.0069315)
      (0.025,0.0123117) (0.03125,0.0192147) (0.0375,0.0276301) (0.04375,0.0375448)
      (0.05,0.0489435) (0.05625,0.0618087) (0.0625,0.0761205) (0.06875,0.0918568)
      (0.075,0.1089935) (0.08125,0.127504) (0.0875,0.1473598) (0.09375,0.1685304)
      (0.1,0.190983) (0.10625,0.2146831) (0.1125,0.239594) (0.11875,0.2656775)
      (0.125,0.2928932) (0.13125,0.3211993) (0.1375,0.350552) (0.14375,0.3809061)
      (0.15,0.4122147) (0.15625,0.4444298) (0.1625,0.4775014) (0.16875,0.5113788)
      (0.175,0.5460095) (0.18125,0.5813403) (0.1875,0.6173166) (0.19375,0.6538829)
      (0.2,0.690983) (0.20625,0.7285596) (0.2125,0.7665546) (0.21875,0.8049097)
      (0.225,0.8435655) (0.23125,0.8824626) (0.2375,0.9215409) (0.24375,0.9607402)
      (0.25,1) (0.25625,1.0392598) (0.2625,1.0784591) (0.26875,1.1175374)
      (0.275,1.1564345) (0.28125,1.1950903) (0.2875,1.2334454) (0.29375,1.2714404)
      (0.3,1.309017) (0.30625,1.3461171) (0.3125,1.3826834) (0.31875,1.4186597)
      (0.325,1.4539905) (0.33125,1.4886212) (0.3375,1.5224986) (0.34375,1.5555702)
      (0.35,1.5877853) (0.35625,1.6190939) (0.3625,1.649448) (0.36875,1.6788007)
      (0.375,1.7071068) (0.38125,1.7343225) (0.3875,1.760406) (0.39375,1.7853169)
      (0.4,1.809017) (0.40625,1.8314696) (0.4125,1.8526402) (0.41875,1.872496)
      (0.425,1.8910065) (0.43125,1.9081432) (0.4375,1.9238795) (0.44375,1.9381913)
      (0.45,1.9510565) (0.45625,1.9624552) (0.4625,1.9723699) (0.46875,1.9807853)
      (0.475,1.9876883) (0.48125,1.9930685) (0.4875,1.9969173) (0.49375,1.999229)
      (0.5,2) (0.50625,1.999229) (0.5125,1.9969173) (0.51875,1.9930685)
      (0.525,1.9876883) (0.53125,1.9807853) (0.5375,1.9723699) (0.54375,1.9624552)
      (0.55,1.9510565) (0.55625,1.9381913) (0.5625,1.9238795) (0.56875,1.9081432)
      (0.575,1.8910065) (0.58125,1.872496) (0.5875,1.8526402) (0.59375,1.8314696)
      (0.6,1.809017) (0.60625,1.7853169) (0.6125,1.760406) (0.61875,1.7343225)
      (0.625,1.7071068) (0.63125,1.6788007) (0.6375,1.649448) (0.64375,1.6190939)
      (0.65,1.5877853) (0.65625,1.5555702) (0.6625,1.5224986) (0.66875,1.4886212)
      (0.675,1.4539905) (0.68125,1.4186597) (0.6875,1.3826834) (0.69375,1.3461171)
      (0.7,1.309017) (0.70625,1.2714404) (0.7125,1.2334454) (0.71875,1.1950903)
      (0.725,1.1564345) (0.73125,1.1175374) (0.7375,1.0784591) (0.74375,1.0392598)
      (0.75,1) (0.75625,0.9607402) (0.7625,0.9215409) (0.76875,0.8824626)
      (0.775,0.8435655) (0.78125,0.8049097) (0.7875,0.7665546) (0.79375,0.7285596)
      (0.8,0.690983) (0.80625,0.6538829) (0.8125,0.6173166) (0.81875,0.5813403)
      (0.825,0.5460095) (0.83125,0.5113788) (0.8375,0.4775014) (0.84375,0.4444298)
      (0.85,0.4122147) (0.85625,0.3809061) (0.8625,0.350552) (0.86875,0.3211993)
      (0.875,0.2928932) (0.88125,0.2656775) (0.8875,0.239594) (0.89375,0.2146831)
      (0.9,0.190983) (0.90625,0.1685304) (0.9125,0.1473598) (0.91875,0.127504)
      (0.925,0.1089935) (0.93125,0.0918568) (0.9375,0.0761205) (0.94375,0.0618087)
      (0.95,0.0489435) (0.95625,0.0375448) (0.9625,0.0276301) (0.96875,0.0192147)
      (0.975,0.0123117) (0.98125,0.0069315) (0.9875,0.0030827) (0.99375,0.000771)
      (1,0)
  }}
\begin{tikzpicture}[cc plot]
\node[cc head] at (0,60) {(a) Prescribed subset};
\node[cc head] at (65,60) {(b) Modified coefficient};
\node at (29,53) {$S=\{+,-\}$};
\node at (94,53) {$\widetilde\tau/e^{-1/\eps}=1-\cos(2\pi/\eps)$};
\begin{scope}[shift={(18,29)},x=9mm,y=12.5mm]
\foreach \v/\idx in {1/-,-1/+}{
   \fill[Passage!10] (-.33,{\v-.19}) rectangle (4.33,{\v+.19});
   \draw[Passage!68,line width=.5pt] (-.33,{\v-.19})--(4.33,{\v-.19})
                                      (-.33,{\v+.19})--(4.33,{\v+.19});
   \fill[Passage] (0,\v) circle (2.5pt);
   \node at (2.3,\v) {$B_0=0$};
   \node[left] at (-.48,\v) {$y_{\idx}(a_0)$};
}
\fill[Escape!11] (-.33,-.19) rectangle (4.33,.19);
\draw[Escape!78,densely dashed,line width=.55pt] (-.33,-.19)--(4.33,-.19)
                                                 (-.33,.19)--(4.33,.19);
\node[left] at (-.48,0) {$y_0(a_0)$};
\node at (2,.43) {$B_0=1$};
\ccDrift
\draw[cc axes] (-.33,-1.52)--(4.33,-1.52);
\foreach \u in {0,1,2,3,4}
  \draw[cc axes] (\u,-1.52)--++(0,-2pt) node[below,black] {$\u$};
\end{scope}
\node at (36,0) {shift in $x$ divided by $e^{-1/\eps}$};
\begin{scope}[shift={(74,10)},x=43mm,y=17mm]
\draw[cc axes] (0,2.12)--(0,0)--(1,0);
\foreach \v in {0,1,2}
   \node[left=2pt] at (0,\v) {$\v$};
\draw[cc grid] (0,1)--(1,1) (0,2)--(1,2);
\draw[cc guide] (.5,0)--(.5,2);
\draw[cc model] \ccReplace;
\fill[Passage] (0,0) circle (2.65pt);
\draw[Passage,fill=white,line width=1pt] (1,0) circle (2.55pt);
\draw[Escape,line width=.9pt,fill=white] (.5,2)
       ++(-2.3pt,-2.3pt) rectangle ++(4.6pt,4.6pt);
\foreach \x/\lab in {0/0,.5/{1/2},1/1} \node[below=2pt] at (\x,0) {$\lab$};
\end{scope}
\node at (95.5,0) {$1/\eps\bmod 1$};
\end{tikzpicture}
\caption{Two families in Theorem~\ref{thm:select}.
Panel (a) shows exact shifts at schematic exit heights.
Panel (b) samples the modified translation, with $0$ and $1$
identified on the horizontal axis.}
\label{fig:selection}
\end{figure}
% END ILLUSTRATION selection
In this construction the flow outside the local region retraces
the normal motion, and the layer has neutral directions on an
interval where $\chi$ is constant. Thus the conclusion concerns
the possible closure of a specified set of canards. Persistence
of that choice under perturbations of the return would require
additional hypotheses.
\appendix
\section{Proof of the strong passage theorem}\label{sec:strong}

To prove Theorem~\ref{thm:strong} we must follow the intersection
of the two sheets from the scale $\sqrt\eps$ out to fixed regular
patches. We construct the sheets for the exact return by iterating
inward. A finite-order interpolating field then allows us to
compare their tangents on the central scale. For the outward
iteration we approximate the common orbit to sufficiently high
order that the error remains small over many turns.

\subsection{An inward graph on each side}

We return to $(x,z,M)$ in \eqref{eq:height} and to the
folded zero at $x=z=0$. By \eqref{eq:roots} and \eqref{eq:drift},
\[
 a=-A=-G_{c,x}(0,0),\quad e=G_{c,z}(0,0),\quad
 v=H_c(0,0).
\]
We take $k>l$ with $k>0$, so $k+l=a$ and $kl=ev$.
For bounded heights the increments extend smoothly through
$\eps=0$ and take the form
\begin{equation}\label{eq:increments}
 \begin{aligned}
  \Delta x&=\eps p,\qquad \Delta z=\eps g,\qquad \Delta M=q,\\
  p&=b(x)(M-c)+f+\eps b_1(M-c)^2,\\
  g&=H+\eps b_3(M-c)^2,\\
  q&=G+xp+\eps\big(b_2(M-c)^2+p^2/2\big).
 \end{aligned}
\end{equation}
These expressions follow by substituting $y=-x^2/2+\eps(M-c)$
in \eqref{eq:adapted}. We assign weight one to $x,z$, two to
$\eps$ and zero to $M$. Write $O_j$ for a term whose Taylor
expansion vanishes below weight $j$. Then
\begin{equation}\label{eq:weighted}
    p=M+O_1,\qquad g=v+O_1,\qquad
    q=(M-a)x+ez+O_2 .
\end{equation}
We allow additional parameters in a small compact patch on
which $e\ne0$, $k>0$ and $k-l>0$ hold with uniform margins.
We choose the centre graph with enough regularity for the
finitely many differentiations below.

Write $x=\sigma d$, $\sigma=\pm1$, $d>0$, and set $u=z/x$,
$\xi=\eps/d^2$. In this subsection $+$ denotes one inward
step, the forward return for $\sigma=-1$ and its inverse for
$\sigma=1$. For $u$ near $u_0=v/k$ let $m^0(u)=a-eu$, so
$m^0(u_0)=k$. In a box where $M$ is positive and close to
$m^0$ and $\xi\ge0$ is small, we have
\begin{equation}\label{eq:inwardmap}
 \begin{aligned}
 d^+&=d(1-d\xi(M+O(d))),\qquad \xi^+=\xi(d/d^+)^2,\\
 u^+&=u+d\xi(uM-v+O(d)),\\
 M^+&=M-d(M-m^0(u))+O(d^2).
 \end{aligned}
\end{equation}
For the inverse step we evaluate the original increments at
the preimage. This changes $x,z$ by $O(d^2)$ and $M$ by
$O(d)$, preserving the indicated orders. Each $O(d^j)$ is
$d^j$ times a function with bounded derivatives in the displayed
variables on the box. The normal factor is
$1-d+O(d^2)$, while $u$ changes by only $O(d\xi)$ per step.

To control the derivatives of the exact sheets near the fold,
we compare them with invariant graphs of a vector field. The
comparison requires compatible extensions at the patch boundaries.

\begin{lemma}\label{lem:graphs}
There are $d_0,\xi_0>0$ and locally invariant graphs
$M=m_\sigma(\log d,\xi,u)$ of \eqref{eq:inwardmap} on
$0<d<d_0$, $0\le\xi<\xi_0$ and a fixed neighbourhood of
$u_0$. They have bounded derivatives through order two and
\begin{equation}\label{eq:sharp}
        |m_\sigma-m^0|+|\partial_u(m_\sigma-m^0)|\le C(d+\xi).
\end{equation}
For fixed regular $d$ these are slow sheets. There is a field
$V$ in $(x,z,M)$, polynomial in $x,z,\eps$, with $\dot\eps=0$,
whose time-one map agrees with \eqref{eq:increments} through
relative weight eight. Here the relative weight of a component
is its weight minus the weight of the variable it increments.
In the inward charts this field admits invariant graphs
$\bar m_\sigma(d,\xi,u)$ smooth through $d=\xi=0$ to order
at least three, with
\begin{equation}\label{eq:comparison}
       \|m_\sigma-\bar m_\sigma\|_{C^2}\le C d^2
\end{equation}
on fixed-size local boxes in $(\log d,\xi,u)$. The estimate
holds also with external parameters in the base.
\end{lemma}

\begin{proof}
We construct the field, specify a common extension for the
flow and the map, and estimate the difference of their graphs.

\bhead{Step 1. Finite interpolation.}
Each displacement in \eqref{eq:increments} has relative weight
at least one. We construct $V$ successively at relative weights
$j=1,\ldots,8$, starting from zero. At weight $j$ we add the
difference between the prescribed displacement and that of the
current time-one map. In the flow expansion the relative weights
of differential operators add under composition. Thus the new
term enters linearly at its own weight and leaves all lower
orders unchanged. The $x,z$ components retain a factor $\eps$.
This is a weighted form of the finite interpolation for unipotent
maps in \cite[Theorem~3.5]{JK}, applied after the height
substitution \eqref{eq:height}.

Substituting $x=\sigma d,\ z=\sigma du,\ \eps=d^2\xi$ gives
errors $O(d^{10})$ in $x,z$ and $O(d^9)$ in $M$. With enough
initial regularity, Taylor's formula gives the same estimates
for any prescribed finite number of derivatives in
$(\log d,\xi,u,M)$. Passing to these coordinates thus gives
a time-one error $O(d^9)$, also for the inverse by implicit
differentiation. Both $\log d$ increments vanish at $\xi=0$,
so their difference has an additional factor $\xi$.

\bhead{Step 2. The graph for the field.}
Orient $V$ inward on each side and divide it by $d$.
Using $D_0=d/d_0$, $E_0=\xi/\xi_0$ and
$\vartheta=M-m^0(u)$ gives
\begin{equation}\label{eq:divided}
 \begin{aligned}
 \dot d&=-d\xi(M+O(d)), & \dot\xi&=-2\xi\dot d/d,\\
 \dot u&=\xi(uM-v+O(d)), & \dot\vartheta&=-\vartheta+O(d+\xi).
 \end{aligned}
\end{equation}
In the scaled base $(D_0,E_0,u)$ the vector field and the
normal equation differ from $(0,-\vartheta)$ by at most
$C_j(d_0+\xi_0)$ in $C^j$ on fixed boxes. For instance
$\dot E_0=2\xi_0 E_0^2(M+O(d))$.

We extend the coefficients smoothly by bounded replacements
of their arguments outside larger boxes, preserving the faces
$d=0,\xi=0$. On $0\le d\le d_0$, $0\le\xi\le\xi_0$ we retain
the factors in \eqref{eq:divided} throughout the extended
$u$ domain, including the relation between $\dot\xi$ and
$\dot d$. We extend $m^0$ smoothly with a positive lower
bound, keeping the coefficient of $-d\xi$ bounded above and
below by positive constants for small $|\vartheta|$. Extending
the remainders in the $\vartheta$ coordinate preserves the
small bounds.

By the integral equation and its derivatives, the time-one
map of the divided field is $(\Id,e^{-1}\vartheta)$ up to
$O_{C^j}(d_0+\xi_0)$. Applying the stable part of
\eqref{eq:ctr} with base linear map $\Id$ gives a graph
$\vartheta=\vartheta(D_0,E_0,u)$ of $C^j$ norm $O(d_0+\xi_0)$
in these scaled base variables. Uniqueness and commutation with small time
maps give flow invariance. At $d=\xi=0$ the graph has
$\vartheta=0$. Returning to $M$ gives $\bar m_\sigma$.
For $d>0$ the change of time and orientation preserves the graph.

\bhead{Step 3. The exact graph.}
For the map use the base $y_0=(\lambda,E_0,u)$ with
$\lambda=\log d$, adjoining external parameters as fixed
coordinates. By \eqref{eq:inwardmap} the equations are
\begin{equation}\label{eq:logmap}
 y_0^+=y_0+\delta B_0,\qquad
 \vartheta^+=(1-\delta)\vartheta+\delta R_0,\qquad
 \delta=e^\lambda .
\end{equation}
For a fixed derivative order $j\ge6$, the $C^j$ norms of
$B_0,R_0$ are bounded by $\gamma=C_j(d_0+\xi_0)$.
In fact the change in $E_0$ divided by $d$ is
$O(\xi_0 E_0^2)$, and the change in $m^0$ divided by $d$
is $O(\xi_0)$.

For comparison at fixed $\xi>0$ we first undo the division
by $d$ in the extended field \eqref{eq:divided} and take its
time-one map. In $(\log d,u,M)$ we add the difference between
the exact map and this time-one map, multiplied by a smooth
cutoff supported in the larger original $u$ box and equal to
one in the desired box. We define $\xi^+$ by the exact ratio
in \eqref{eq:inwardmap}. By Step~1 the correction is $O(d^9)$
throughout the small $d,\xi$ range and has a factor $\xi$ in
the $\log d$ component. Thus the $\lambda$ increment remains
nonpositive and $d-d^+$ lies between positive multiples of
$d^2\xi$. We first work on slightly larger $d,\xi$ intervals
so the flow stays in the comparison domain for one step.

To iterate \eqref{eq:logmap} we extend $\delta$ as a
nondecreasing function, constant for large $\lambda$, with
$\delta\le2d_0$ and $|\delta^{(i)}|\le C_i\delta$. For larger
$d$ and $E_0$ we use smooth bounded replacements of the other
arguments, preserving the small $C^j$ bounds, the nonpositive
$\lambda$ increment and the face $E_0=0$. We work throughout
on a fixed small $\vartheta$ interval.

For a graph $\vartheta=f(y_0)$ of slope at most one, contraction
gives an inverse for the base map $B_f$. Its inverse derivative
at $B_f(y_0)$ is bounded by $1+C\gamma\delta(y_0)$. To invert
on the whole half-space $E_0\ge0$, we can extend the perturbation
to $E_0<0$ by its boundary values and use preservation of the face.

Define $\mathcal T f$ by composing the normal output with
$B_f^{-1}$. Iteration from zero preserves
$\|D^i f\|_\infty\le C_i'\gamma$ for $0\le i\le j$.
The value estimate follows directly from
\eqref{eq:logmap}. Differentiating
$(\mathcal T f)\circ B_f$ implicitly, we obtain for $i\ge1$
\[
 |D^i(\mathcal T f)(B_f(y_0))|
 \le(1-\delta+C_i\gamma\delta)|D^i f(y_0)|+C_i''\gamma\delta .
\]
Apart from $(1-\delta)D^if$, every term involving a highest
derivative contains a derivative of $\delta B_0$ or $\delta R_0$.
Derivatives of $1-\delta$ are $O(\delta)$ and multiply lower
derivatives of $f$. We choose the constants successively and
then take $\gamma$ small.

At a common source the base images of two graphs differ by
at most $\delta\gamma|f-\widetilde f|$. Since $\lambda$ never
increases, each predecessor of a point in $\lambda\ge L$
still lies there. Using the slope bound of one output to compare
at the same image point, we obtain contraction in supremum norm
on this half-space by at most $1-(1-2\gamma)\delta(L)$.
Convergence on each such half-space and compactness with one
extra derivative give $m_\sigma$ after adding back $m^0$.
For $d$ in a fixed regular interval,
$y=-x^2/2+\eps(m_\sigma-c)$ gives the slow sheet estimate.

\bhead{Step 4. Comparison of the two graphs.}
The defect of $\bar m_\sigma$ for one step of the extended
map in the small $d,\xi$ range is $O(d^9)$. This holds on
the entire extended base in $u$, by Step~3. Comparing at
a common source and using the bounded slope of the flow
graph, we obtain for $D_0^*=|m_\sigma-\bar m_\sigma|$
along the exact base map
\[
        D_0^*(y_0^+)\le(1-c_1 d)D_0^*(y_0)+C d^9
\]
with $c_1>0$. After decreasing $\xi_0$ we have
$(d^+/d)^8\ge1-c_1d/2$, so a sufficiently large multiple of
$d^8$ is a supersolution. We choose the multiple to dominate
the difference on a fixed outer band. For $\xi>0$ each
predecessor increases $d$ by an amount comparable to the
constant $\eps=d^2\xi$ and decreases $\xi$. Iterating backwards
therefore reaches the band. For $\xi=0$ the base is fixed, and
the inequality directly gives $D_0^*=O(d^8)$. Thus the bound
holds throughout.

On a fixed-size neighbourhood in $(\log d,E_0,u)$ the values
of $d$ differ by at most a bounded factor. We obtain
\eqref{eq:comparison} from the value bound and the fourth
derivative bound by finite differences on a mesh of size $d^2$.
For example, a stencil exact on cubics bounds the second
derivative by $O(d^8/d^4+d^4)$, using a one-sided stencil
at a face. The same argument applies to the parameters.
Since $\bar m_\sigma=m^0$ at $d=\xi=0$, smoothness of this
graph gives \eqref{eq:sharp}.
\end{proof}

The extended graph fixes a choice of sheet near the patch
boundary. We must still show that the iterates of the common
orbit stay in the original domain between the regular patches.

\subsection{The two tangents on the central scale}\label{sec:tangents}

We first transport each sheet inward through an integer number
of turns, then compare the tangents of the limiting traces at
fixed $r$. Write $r=x/h$, $Z=z/h$. On bounded sets in
$(r,Z,M)$ the exact return is $\Id+hW+O_{C^2}(h^2)$ with
\begin{equation}\label{eq:inner}
           r'=M,\qquad Z'=v,\qquad M'=(M-a)r+eZ .
\end{equation}
The field $V$ of Lemma~\ref{lem:graphs}, in these coordinates
and divided by $h$, has a smooth extension to $h=0$ with limit
$W$. Its time-$h$ map differs from the exact return by
$O_{C^2}(h^9)$, including for inverse steps on smaller sets.
A straight solution of \eqref{eq:inner} is
\begin{equation}\label{eq:line}
                   (r,Z,M)=(kt,vt,k).
\end{equation}
For large $|r|$ this line lies on the limiting graph
$M=\bar m_\sigma(0,1/r^2,Z/r)$ with $\sigma=\sgn r$.
Indeed, at $d=0$ the values
$u=u_0$, $M=k$ in \eqref{eq:divided} give a solution along
which $\xi$ tends to zero in backward time. Since normal
deviations from the flow graph contract by a fixed factor per
unit of divided time, this bounded backward solution lies on
the graph.

\bhead{Step 1. Transport to the centre.}
Choose $T>0$ large enough that the points $t=\pm T$ on
\eqref{eq:line} lie in the charts with $\xi=1/r^2<\xi_0/2$.
On the respective sheets take fixed small bands about
$r=\pm kT$ with $Z$ close to $(v/k)r$. There $d=h|r|$ and
$u=Z/r$, so by \eqref{eq:comparison} each exact graph is
$O_{C^2}(h^2)$ from its flow graph.

We transport the bands inward by $\lfloor T/h\rfloor$ steps.
The images remain $O_{C^2}(h^2)$ from the corresponding
images under the scaled flow at time $\pm h\lfloor T/h\rfloor$.
Indeed each step has derivative $I+O(h)$ and second and third
derivatives $O(h)$. If $\mathcal E_j$ is the supremum of the
position error after $j$ steps and $\eta$ bounds the one-step
defect, then
\begin{equation}\label{eq:steptransport}
 \mathcal E_{j+1}\le (1+Ch)\mathcal E_j+\eta,\qquad
 \mathcal E_j\le e^{Cjh}(\mathcal E_0+j\eta).
\end{equation}
Here $\eta=O(h^9)$.
Differentiating in increasing order adds at most $Ch$ times
the lower-order errors, and all derivatives through order two
of the partial transports stay bounded over these times.

The limiting flow is invertible and the source bands have
fixed margins. In local coordinates on the limiting surfaces,
the images therefore cover fixed smaller neighbourhoods of
$(r,Z,M)=(0,0,k)$. By flow invariance in the source band,
changing the duration from $h\lfloor T/h\rfloor$ to $T$
leaves the local image surface unchanged. Likewise, consecutive
integer transports of an exact sheet agree on smaller overlaps
by map invariance in the band.

Thus the central surfaces are locally invariant and each is
$O_{C^2}(h)$ from its limit. We compare at fixed $h$ throughout,
so no derivative of the integer part is needed. Enlarging $T$
and using overlapping patches covers any fixed bounded interval
of $r$.

\bhead{Step 2. Transversality in each cut.}
Along \eqref{eq:line}, $r'=k>0$, so each limiting surface is
transverse to the cuts $r=\mathrm{const}$. Its tangent in such
a cut extends to a variation of at most polynomial growth at
the corresponding end. Indeed on that end $Z$ satisfies
\[
       \frac{\dd Z}{\dd r}=
          \frac{v}{\bar m_\sigma(0,1/r^2,Z/r)} .
\]
The derivative of its right side in $Z$ is $O(1/|r|)$, so
the variational equation has polynomial growth by integration.
The height variation has the same bound since
$\partial_Z M=(\partial_u\bar m_\sigma)(0,1/r^2,Z/r)/r$.

A common tangent would therefore give a nonzero pair
$(\chi_1,\psi_1)$ of variations of $(Z,M)$ at fixed $r$,
polynomially bounded at both ends. Linearizing \eqref{eq:inner}
with $r$ as independent variable yields
\[
 \chi_1'=-v\psi_1/k^2,\qquad
 k\psi_1'=r\psi_1+e\chi_1,\qquad
 k\psi_1''-r\psi_1'+(l/k-1)\psi_1=0 .
\]
We multiply the scalar second-order equation by
$\psi_1 e^{-r^2/(2k)}$ and integrate by parts to obtain
\begin{equation}\label{eq:gaussian}
 \int_\R\left[k(\psi_1')^2+(1-l/k)\psi_1^2\right]
                    e^{-r^2/(2k)}\,\dd r=0 .
\end{equation}
The boundary terms vanish by polynomial growth. Since $k>0$
and $k>l$, we have $\psi_1=0$. Then
$e\chi_1=k\psi_1'-r\psi_1=0$, so $\chi_1=0$ because $e\ne0$.
This contradicts the existence of a nonzero common variation.
The limiting traces therefore intersect transversely, with
angle bounded below on compact patches. For small $h$ the
implicit function theorem gives a single nearby intersection
in each cut, depending $C^2$ on $r$ and at distance $O(h)$
from the line in scaled coordinates. This proves the first
two estimates in \eqref{eq:centre}.

\subsection{Continuation to the two regular patches}\label{sec:continuation}

The central estimate alone leaves room for growth over many
outward turns. We approximate the intersection by a polynomial
graph $z=\chi(x,\eps)$, $M=\psi(x,\eps)$, estimate its error
on the sheets and at the centre, and then propagate that
estimate outward.

\bhead{Step 1. The polynomial equations.}
Evaluate $p,g,q$ from \eqref{eq:increments} on the graph and set
\[
 D_1=g-\frac{\chi(x+\eps p,\eps)-\chi(x,\eps)}{\eps},
 \qquad D_2=q-\psi(x+\eps p,\eps)+\psi(x,\eps).
\]
The quotient extends by integration. For any fixed large
integer $N$ we can arrange
\begin{equation}\label{eq:trial}
     \chi=u_0 x+O_2,\quad\psi=k+O_1,\quad
                   D_1=O_N,\quad D_2=O_{N+1}.
\end{equation}
Starting with $(u_0x,k)$, we have cancellation at the lowest
weights since $u_0 k=v$ and $k-a+eu_0=0$. At each stage
$j=2,\ldots,N$ we add homogeneous terms $U_j,V_{j-1}$ of
weights $j,j-1$ to $\chi,\psi$. Write $[D_i]_m$ for the
weight-$m$ part of the defect before this correction.
To cancel the terms of weights $j-1,j$ we solve
\begin{equation}\label{eq:pair}
 \begin{aligned}
    -u_0V_{j-1}-k\partial_x U_j&=-[D_1]_{j-1},\\
    eU_j+x V_{j-1}-\eps k\partial_x V_{j-1}&=-[D_2]_j .
 \end{aligned}
\end{equation}
Indeed $g_M=O(\eps)$, $p_M=1+O_1$, $q_M=x+O_2$ and
$q_z=e+O_1$. Changing the argument $x+\eps p$ in the old
$\psi$ contributes only at the next weight. We differentiate
the second equation in $x$ and use the first to eliminate
$\partial_x U_j$. Since $eu_0=l$, we obtain
\[
   (x\partial_x+1-l/k-\eps k\partial_{xx})V_{j-1}
        =-\partial_x[D_2]_j-(e/k)[D_1]_{j-1}.
\]
On the monomials $x^i\eps^{(j-1-i)/2}$ the operator on the left
has a triangular matrix with positive diagonal $i+1-l/k$.
We can therefore solve for $V_{j-1}$. Dividing by $e$ in
the undifferentiated second equation of \eqref{eq:pair} then
determines $U_j$, including its constant term in $x$.
This proves \eqref{eq:trial}.

\bhead{Step 2. Height on the exact sheets.}
Write $u_P=\chi/x$ and $M_P=\psi$ in the two outer charts.
After substituting $x=\sigma d$, $\eps=d^2\xi$, differentiation
with respect to $\log d$ at fixed $\eps$ acts on the resulting
functions by
\begin{equation}\label{eq:fixedoperator}
 \mathcal L_\eps=d\partial_d-2\xi\partial_\xi,\quad
 (u_P,M_P)=(u_0,k)+O(d),\quad
 \mathcal L_\eps(u_P,M_P)=O(d).
\end{equation}
Indeed each nonconstant monomial in this pair has the form
$C d^i\xi^j$ with $i\ge1$ by \eqref{eq:trial}. The operator
multiplies it by $i-2j$, also when $u_0=0$. Measured at the
new $d$, the one-step inward defects in $u_P$ and $M_P$
are bounded respectively by
\[
                   C d\xi\,d^N,\qquad C d^{N+1}.
\]
For the forward step we divide $\eps D_1$ in \eqref{eq:trial}
by the new $x$. For the inverse step we first invert
$x\mapsto x+\eps p$ on the polynomial graph, then apply the
inverse return to the forward defect. In unscaled $(x,z,M)$
the base derivative in $M$ is $O(\eps)$ and the height
derivative in the base is bounded. Thus division by
$|x|\asymp d$ gives the same orders.

At the trial base put
$E(d)=|m_\sigma(\log d,\xi,u_P)-M_P|$ with $\eps$ fixed.
Let $d^+$ be the inward image of $d$ on that exact graph
over $u_P$. The normal contraction in \eqref{eq:inwardmap}
and the sheet slope bound imply
\begin{equation}\label{eq:trialbound}
                  E(d^+)\le(1-c_2d)E(d)+C d^{N+1}.
\end{equation}
The changes in the logarithmic base and in $u$ due to $E(d)$
are $O(d\xi)E(d)$. By \eqref{eq:fixedoperator}, evaluating the
trial pair at the changed $\log d$ contributes at most
$O(d^2\xi)E(d)$. In the height estimate the change in $u$ and
its defect enter with a factor at most
$\|\partial_u m_\sigma\|_\infty$. This is bounded by
\eqref{eq:sharp}, so decreasing $\xi_0$ allows us to absorb
the terms proportional to $d\xi E(d)$.

At fixed $\eps$ we have $\partial_{\log d}\xi=-2\xi$, so the
map $\log d\mapsto\log d^+$ has derivative $1+O(d\xi)$.
Its predecessors reach a fixed band in increments comparable
to $\eps$ in $d$, with all trial bases inside the original
boxes. We decrease $\xi_0$ so that $(d^+/d)^N\ge1-c_2 d/2$.
A large multiple of $d^N$ bounds $E$ on the fixed band and
is a supersolution of \eqref{eq:trialbound}. Hence
$E(d)\le C_N d^N$ on the smaller charts.

\bhead{Step 3. The central error.}
On the bands about $r=\pm kT$ in Appendix~\ref{sec:tangents}
we have $d=h|r|$, so Step~2 gives a height error $O(h^N)$.
On bounded central sets \eqref{eq:trial} gives one-step
defects $O(h^{N+1})$ in $(Z,M)$. Starting at a trial point
with given $r$, we iterate the projected $x$ update of the
polynomial graph out to each band. We take the point on the
corresponding exact sheet at that trial base and transport it
back by the same integer number of turns. Since $p=k+O(h)$,
there are $O(1/h)$ turns. By \eqref{eq:steptransport} with
initial error $O(h^N)$ and $\eta=O(h^{N+1})$, the two points
thus obtained are within $O(h^N)$ of the trial point in
$(r,Z,M)$.

Transversality to the cuts in Appendix~\ref{sec:tangents}
allows us to use $r$ and one trace coordinate on each sheet,
with uniformly bounded changes of chart. Moving the points to
the prescribed $r$ thus costs $O(h^N)$. By the uniform lower
angle bound following \eqref{eq:gaussian}, the intersection
in that cut satisfies
\begin{equation}\label{eq:centralerror}
             |z-\chi|/h+|M-\psi|\le C_N h^N .
\end{equation}
This comparison also holds throughout the fixed overlap bands.
At $x=0$ the polynomial $\psi(0,\eps)=k+O(\eps)$,
giving the last estimate of \eqref{eq:centre}.

\bhead{Step 4. Outward iteration.}
We follow the true curve on the corresponding exact graph,
backward for $x<0$ and forward for $x>0$. Here $+$ denotes
the outward step. At the actual $d$ let $D_*=|u-u_P|$.
By Step~2 and the slope bound, $|M-M_P|\le C D_*+C_N d^N$.
The ratio and logarithmic increments have derivatives
$O(d\xi)$ in $u,M$. Comparing the images at the new $d$ as
in \eqref{eq:trialbound} gives
\begin{equation}\label{eq:outward}
 D_*^+\le(1+C d\xi)D_*+C_N d\xi\,d^N,\qquad
                     d^+\ge d(1+c_3d\xi).
\end{equation}
The constants $C,c_3>0$ can be fixed before choosing $N$.
Indeed \eqref{eq:sharp} gives
$|\partial_u m_\sigma+e|\le1$ on smaller boxes, and the
outward speed near $k$ is bounded below by $k/2$.
For each fixed $N$, \eqref{eq:fixedoperator} gives
$|\mathcal L_\eps u_P|\le1$ after shrinking $d_0$.
The required size of the box may depend on the higher
polynomial coefficients.

We now choose $Nc_3>C+1$. By the binomial bound on
$(d^+/d)^N$, the estimate $D_*\le K_N d^N$ is preserved for
sufficiently large $K_N$, starting from \eqref{eq:centralerror}.
A further fixed decrease of the terminal distance keeps the
points inside the original chart. Since $d^+-d$ lies between
positive multiples of $\eps$, the iterates reach fixed regular
patches and spend positive slow times there. These bounds are
uniform over a fundamental interval of the central curve.
Together with the suspension following Theorem~\ref{thm:strong}
in Section~\ref{sec:cylinder}, this proves
Theorem~\ref{thm:strong}.\qed
\section{The two shrinking tori in Theorem~\ref{thm:bridge}}\label{sec:ovals}

For Lemma~\ref{lem:ovals} we need the normal drift of the
small circles at order $h^2$ per turn. We first separate this
drift from the motion along the limiting oval and average it
at fixed positive energy. We then prove simplicity of the two
energy roots and restore the angle in the exact map. The last
step uses only compact subintervals of $0<\ell<\infty$.

\subsection{The displacement at the ordinary periodic orbit}

We set $\mu=0$ and use $(\bar y,z)=(2y,z)$. The cycle
surface is $\bar y=m_f(x)=-u(x)^2/2$ with $u(x)$ given by
\eqref{eq:ufast}. On the centre slice write
\[
      \Delta x=F,\qquad \Delta\bar y=\eps G,\qquad
      \Delta z=\eps H .
\]
We choose the initial regularity in Lemma~\ref{lem:chart} high
enough for all derivatives used below. A subscript $0$ means
evaluation at $\eps=0$ before restriction to the fixed surface.
Since the layer return fixes the slow coordinates, we have
\begin{equation}\label{eq:flux}
   F_0(x,m_f(x),z)=0,\qquad
   (F_0)_x(x,m_f(x),z)=e^x-1 .
\end{equation}
The second identity follows from the triangular derivative
of the layer return. Differentiating the first along the
surface gives $(F_0)_x+(F_0)_{\bar y}m_f'=0$. Since
$m_f'(x)=-x+O(x^2)$, division by $x$ and passage to the limit
give $(F_0)_{\bar y}=1$ at the origin. Differentiating the
second identity in $z$ gives $(F_0)_{xz}=0$ there. For
derivatives at the origin we write
\[
 \begin{aligned}
 \alpha&=(F_0)_{x\bar y},& d&=(G_0)_{\bar y},& j_0&=(H_0)_{\bar y},\\
 \chi_3&=(F_0)_{xxx}/6,& g_2&=(G_0)_{xx}/2,& j_2&=(H_0)_{xx}/2 .
 \end{aligned}
\]
Comparing terms of degree two in $x$ in \eqref{eq:flux}
and \eqref{eq:fivejets} gives
\begin{equation}\label{eq:cancel}
 3\chi_3-\alpha/2=1/2,\qquad
 g_2-d/2=-1/2,\qquad j_2-j_0/2=1/64 .
\end{equation}

The fixed point has size $O(h^2)$ in the unscaled coordinates.
There $(F_x)_*=O(h^2)$ and the derivative of the map is
\[
 \begin{pmatrix}
 1+(F_x)_*&1+O(h^2)&O(h^2)\\
 -h^2&1+h^2d&h^2\\
 0&h^2j_0&1-h^2
 \end{pmatrix}
\]
up to $O(h^4)$ in the last two rows. In the determinant the
entries at $(1,2)$ and $(2,1)$ contribute
$-(1+O(h^2))(-h^2+O(h^4))(1-h^2+O(h^4))=h^2+O(h^4)$.
This cancels the order-$h^2$ term from the last diagonal entry,
leaving $1+(F_x)_*+h^2d+O(h^4)$. Taking the logarithm and
using \eqref{eq:centresum}, we obtain
\begin{equation}\label{eq:Fx}
              (F_x)_*=h^2(-7/8-d)+O(h^4).
\end{equation}
For the rest of this appendix let $Y=Y_2$ and $Z=Z_2$ be the
scaled deviations in \eqref{eq:scale}. The first-order field is
$W=(Y+R^2/2,-R,0)$. We separate the time-$h$ flow of $W$
from the Taylor expansion of the scaled map by writing
\begin{equation}\label{eq:scaled}
 P_h=\Id+hW+h^2\big(\tfrac12 DW\,W+N\big)+O_{C^r}(h^3),
\end{equation}
for the finite $r$ needed below. With $D_1=d+1/2$ it gives
\begin{equation}\label{eq:normalterms}
 \begin{aligned}
  N_R&=(1/8-D_1)R+(\alpha-1/2)RY+(\chi_3-1/4)R^3,\\
  N_Y&=D_1Y+Z+(g_2+1/4)R^2,\\
  N_Z&=j_0Y-Z+j_2R^2 .
 \end{aligned}
\end{equation}
Indeed, before subtracting the time-$h$ flow term, the
coefficients of $h^2$ in the scaled increments $F/h,G,H$ are
\[
 (-7/8-d)R+\alpha RY+\chi_3 R^3,\qquad
 dY+Z+g_2 R^2,\qquad j_0Y-Z+j_2 R^2 .
\]
Here we used \eqref{eq:Fx} and the vanishing of all three
increments at the fixed point. In particular
$-7/8-d+1/2=1/8-D_1$ is the linear coefficient in $N_R$.
The $D_1$ terms cancel in the average \eqref{eq:means},
leaving $1/8$ in \eqref{eq:avfield}.

For near-identity families, Pereira \cite[Section~2.3,
Theorem~B]{Pereira} derives a Neimark--Sacker bifurcation
when the leading displacement field undergoes a transverse
Hopf bifurcation with nonzero first Lyapunov coefficient and
all other eigenvalues off the imaginary axis. In our case
$DW(0)$ has eigenvalues $\pm\ii,0$, so we must compute the
joint drift of the planar energy and the third coordinate at
order $h^2$.

\subsection{The averaged drift at positive energy}

The first integral of $W$ in \cite[Section~5.2]{Lu} is
\[
 I=\tfrac14\big[e^Y(R^2+2Y-2)+2\big],\qquad
 \dd I=\tfrac12 e^Y\big(R\,\dd R+(Y+R^2/2)\,\dd Y\big).
\]
In particular $\dd I(W)=0$. Writing $\ell=-\log(1-2I)$
gives \eqref{eq:energy}. Set $s=-Y-\ell$. Then
\begin{equation}\label{eq:oval}
  \dot s=R,\qquad R^2=2(\ell-V(s)),\qquad
                 V(s)=e^s-1-s .
\end{equation}
The potential is convex, has minimum zero and tends to infinity
at both ends. Each $\ell>0$ therefore gives a regular periodic
orbit. In this appendix $\av{\cdot}$ denotes the time average
on that orbit.

Since the time-$h$ flow of $W$ fixes $I,Z$, their displacements
at order $h^2$ in \eqref{eq:scaled} are $\dd I(N),N_Z$.
For \eqref{eq:normalterms} the identities in
\cite[Lemma~5.1]{Lu} specialize to
\begin{equation}\label{eq:means}
 \begin{aligned}
 \av{\dd I(N)}&=\tfrac12(1/8+Z)\av{e^Y R^2}
                         -\tfrac1{12}\av{e^Y R^4},\\
 \av{N_Z}&=-Z+\tfrac1{64}\av{R^2}.
 \end{aligned}
\end{equation}
The cited lemma treats small ovals. To see why the identities
hold on every orbit of \eqref{eq:oval}, we give the cancellations
using only periodicity. With $D=e^Y$ we have $\dot D=-RD$.
Averaging the derivatives of $R,DR,DR^3,DRY$ gives
\[
 \begin{aligned}
 \av{Y}&=-\av{R^2}/2,& \av{DY}&=\av{DR^2}/2,\\
 \av{DR^2Y}&=-\av{DR^4}/6,&
 \av{DY^2}&=\av{DR^2}+\av{DR^2Y}/2 .
 \end{aligned}
\]
By \eqref{eq:cancel} the coefficient of $\av{DR^4}$ in
$2\av{\dd I(N)}$ is
$\chi_3-1/4-(\alpha-1/2)/6-D_1/6+(g_2+1/4)/3=-1/6$.
The coefficient of $\av{DR^2}$ is $1/8+Z$, giving
\eqref{eq:means} throughout the annulus.

Integrating $\dd t=\dd s/R$ on both arcs of \eqref{eq:oval}
gives the period $2\sqrt2 A_o'$. With $P_o=E_o/A_o'$ and
\eqref{eq:integrals} we obtain
\begin{equation}\label{eq:ratios}
 \av{R^2}=m,\qquad
 \av{DR^2}=e^{-\ell}P_o,\qquad
 \frac{\av{DR^4}}{\av{DR^2}}=3Q .
\end{equation}
For the ratio of moments we integrate the derivative of
$e^{-s}(\ell-V)^{3/2}$ between the turning points, obtaining
$\int e^{-s}(\ell-V)^{3/2}\,\dd s=3(E_o-A_o)/2$.
Since $\dd\ell/\dd I=2e^\ell$, the averaged field in
$(\ell,Z)$ is
\begin{equation}\label{eq:avfield}
 \mathcal V(\ell,Z)=
  \begin{pmatrix}
    P_o(1/8+Z-Q/2)\\ -Z+m/64
  \end{pmatrix}.
\end{equation}
Its zeros have $Z=m/64$ and satisfy \eqref{eq:level}.
Integrating the derivative of $e^{-s}\sqrt{\ell-V}$ similarly
gives $E_o'=A_o'+E_o$. Therefore
\begin{equation}\label{eq:conv}
 E_o=A_o+\int_0^\ell e^{\ell-t}A_o(t)\,\dd t,\qquad
 Q'=(1-Q)(1-Q/m),\qquad P_o Q'=m-Q .
\end{equation}
At each zero the trace and determinant of $D\mathcal V$ are
\begin{equation}\label{eq:ovdet}
           -1-(m-Q)/2,\qquad -P_o\Phi'/2 ,
\end{equation}
respectively. We next prove $m>Q$ and determine the sign
changes of $\Phi'$.

\subsection{The unique minimum of the level function}

The derivative of $\Phi$ changes sign when the slope
$\dd Q/\dd m$ crosses $1/32$. We use an area inequality and
bounds on the derivatives of the period to show that this
slope decreases from $1/2$ to zero. Simplicity follows at
every level between the minimum of $\Phi$ and $\Phi(0)$.

\bhead{Step 1. Area and monotonicity.}
The coordinate $\sgn(s)\sqrt{V(s)}$ is smooth at zero with
positive derivative. Changing to this coordinate and scaling
by $\sqrt\ell$ shows that $A_o,E_o$ are smooth at positive
energies. At zero we have $A_o=c\ell+O(\ell^2)$ smoothly,
with $c>0$, since the odd terms in the Taylor expansion of
the Jacobian integrate to zero. Hence $m=\ell+O(\ell^2)$
and, by \eqref{eq:conv}, $Q=\ell/2+O(\ell^2)$. Comparing
the integrands of $A_o$ and $A_o'$ gives $m\le2\ell$.

We prove concavity of $\sqrt{A_o}$ by comparing the areas
$2A_o$ of the sets $K_\ell=\{(s,p):p^2+V(s)\le\ell\}$.
By convexity, a convex combination of points from two such
sets belongs to the set at the interpolated energy.
For two positive energies with areas $S_1,S_2$, let $u_i(t)$
cut off the fraction $t$ of $S_i$ to its left, $0<t<1$.
The vertical width $b_i$ at $u_i(t)$ satisfies $u_i'=S_i/b_i$.
At $(1-\alpha)u_1+\alpha u_2$ the intermediate width is at
least $(1-\alpha)b_1+\alpha b_2$. Multiplying by
$(1-\alpha)u_1'+\alpha u_2'$ and applying Cauchy--Schwarz
gives a lower bound $((1-\alpha)\sqrt{S_1}+\alpha\sqrt{S_2})^2$.
Integration in $t$ proves concavity.

Consequently $2A_oA_o''\le(A_o')^2$ and
$m'=1-A_oA_o''/(A_o')^2\ge1/2$. In particular $m\to\infty$.
By \eqref{eq:conv}, $E_o/A_o-1$ is the integral of
$e^v A_o(\ell-v)/A_o(\ell)$ over $0<v<\ell$. Its integrand
has positive $\ell$ derivative since $A_o'/A_o=1/m$ decreases
strictly. Thus $0<Q<1$, $Q'>0$ and $Q<m$.

Concavity of $\sqrt{A_o}$ also gives
$A_o(t)/A_o(\ell)\ge(t/\ell)^2$ for $0\le t\le\ell$.
Using $e^{\ell-t}\ge1$ in \eqref{eq:conv} we obtain
$E_o/A_o\ge1+\ell/3$, hence $Q\ge\ell/(3+\ell)$.

\bhead{Step 2. Derivatives of the period.}
We need a lower bound on $(\log m')'$ to compare it with
$(\log Q')'$ in Step~3. We prove $m''/m'\ge-1/12$ by
estimating derivatives of the period. Let $T=A_o'$ and
denote the Laplace transform in $\ell$ by a hat. For $p>0$,
Tonelli's theorem and the substitution $w=e^s$ give
\begin{align}
 p\widehat T(p)=p^2\widehat{A_o}(p)
   &=\Gamma(3/2)p^{1/2}\int_{\R} e^{-p V(s)}\,\dd s \nonumber\\
   &=\Gamma(3/2)e^p p^{1/2-p}\Gamma(p).
 \label{eq:laplace}
\end{align}
The transforms are finite. For example $T$ is a constant
multiple of $\int_{V<\ell}(\ell-V)^{-1/2}\,\dd s$.
Outside $[-1,1]$, $|V'|$ is bounded below, so integration in
$V$ gives $T=O(1+\sqrt\ell)$ at large energy.

For $s>0$ put
\[
 \phi(s)=\frac1s\left(\frac1{e^s-1}-\frac1s+\frac12\right)
        =2\sum_{j=1}^\infty\frac1{s^2+4\pi^2 j^2}.
\]
The series follows by evaluating the Fourier series of
$\cosh(s(t-1/2))$ on $0\le t\le1$ at $t=0$.
Two integrations by parts give coefficients
$2s\sinh(s/2)/(s^2+4\pi^2 j^2)$, which are absolutely summable.
Thus $\phi>0$, $\phi'\le0$ and $\phi(0)=1/12$ by Taylor
expansion. Binet's formula \cite[Eq.~5.9.10\_2]{DLMF} reads
\[
 \log\Gamma(p)=(p-1/2)\log p-p+\tfrac12\log(2\pi)
                      +\widehat\phi(p),\qquad p>0 .
\]
In \eqref{eq:laplace} this gives
$p\widehat T(p)=T(0)\exp(\widehat\phi(p))$, with the constant
obtained by taking $p\to\infty$. Consequently
\begin{equation}\label{eq:kernel}
 T(\ell)=T(0)\left(1+\int_0^\ell K(t)\,\dd t\right),\qquad
            K=\sum_{j\ge1}\frac{\phi^{*j}}{j!},
\end{equation}
where $*$ denotes convolution on the positive half-line.
Positivity and the exponential series give equality of the
transforms. For uniqueness we restrict to positive integers
$p$ and substitute $u=e^{-\ell}$. The resulting integrable
difference has zero integral against every polynomial, hence
against every function in $C[0,1]$ by density.

The bound $\phi(0)^j t^{j-1}/(j-1)!$ on the convolution
powers gives local convergence. It also gives convergence
after differentiation, since for $j\ge2$ we have
$(\phi^{*j})'=\phi(0)\phi^{*(j-1)}+\phi'*\phi^{*(j-1)}$.

Now $0<K\le\phi(0)(1+\int_0^\ell K)$ by bounding the first
factor in each convolution. The derivative formula gives
$K'\le\phi(0)K/2$ since $\phi'\le0$ and
$1/j!\le1/(2(j-1)!)$ for $j\ge2$. Hence
\[
  0<u:=T'/T\le 1/12,\qquad T''/T\le u/24,\qquad
  1/2\le m'=1-mu\le1 .
\]
Differentiation gives
\begin{equation}\label{eq:msecond}
 m''=-(2m'-1)u-m T''/T
      \ge -(2m'-1)/12-(1-m')/24\ge -m'/12 .
\end{equation}

\bhead{Step 3. Comparison of the two derivatives.}
Let $Q_*(m)=m/(2+m/4)$. At $Q=Q_*$, multiplying the right
side for $Q'$ in \eqref{eq:conv} by $(2+m/4)^2$ gives
$2-m/4-3m^2/16$. This is strictly less than $2m'$,
the corresponding numerator for $\dd Q_*/\dd\ell$, since
$2m'\ge2-m/6$. On $Q_*\le Q<\min(1,m)$ the right side for
$Q'$ decreases with $Q$. Hence at positive energy the difference
$Q-Q_*$ has strictly negative derivative wherever it is
nonnegative. Since it vanishes at zero, $Q<Q_*$ for $\ell>0$.
It follows from \eqref{eq:conv} that
\[
 \begin{aligned}
 \frac{Q''}{Q'}&=-1+\frac{2Q}{m}-\frac1m+
                   \frac{Qm'}{m(m-Q)}\\
 &\le -\left(1-\frac{2Q}{m}\right)
           \left(1+\frac1{m-Q}\right)
 \le -\frac{m+1}{m+8}\le-\frac18 .
 \end{aligned}
\]
The first inequality uses $m'\le1$ and the second uses
$1-2Q/m\ge m/(m+8)$ and $m-Q\le m$. Combining the result with
\eqref{eq:msecond} gives $(\log(Q'/m'))'\le-1/24$.
Thus $Q'/m'$ decreases from $1/2$ to zero, and
$\Phi'=m'(1/32-Q'/m')$ changes sign exactly once. Since
$m\to\infty$ and $Q<1$, this proves the scalar assertions of
Lemma~\ref{lem:ovals}.

\subsection{An invariant circle of the exact return}\label{sec:exactcircle}

Let $\ell_*$ be either simple positive root of \eqref{eq:level}.
The zero $X_0=(\ell_*,m(\ell_*)/64)$ of \eqref{eq:avfield}
specifies the energy and height of the oval \eqref{eq:energy}.
We work on a collar of this oval. Since $m>Q$ and $P_o>0$,
\eqref{eq:ovdet} shows that the eigenvalues of
$D\mathcal V$ have negative real parts if $\Phi'<0$ and
opposite signs if $\Phi'>0$. For periodically forced systems,
Novaes and Pereira \cite[Theorem~B]{NPA} prove persistence
with one extra angle for an attracting normally hyperbolic torus
of the averaged system under regularity and trivial normal bundle
hypotheses. For our return map the angular motion is of order
$h$ and the normal drift of order $h^2$. We average the map,
rescale the normal variables and construct the circle directly,
including in the saddle case.

We take $R=0$, $0<Y<1$ as angular origin and use time divided
by period as angle $\varphi\in\T$. Since
$\partial_Y\ell=Y/(1-Y)>0$ there, the origin depends smoothly
on $\ell$. The flow is transverse to $R=0$ at the origin, and
the derivatives with respect to time and energy are independent
throughout the collar. Thus the coordinates $(\varphi,X)$,
$X=(\ell,Z)$, and their inverse have bounded derivatives on
smaller collars. The leading field is $(\omega(X),0)$, with
$\omega$ the positive reciprocal period.

\bhead{Step 1. Averaging the map.}
For $i=2,\ldots,5$ write $F=(F_\varphi,F_X)$ for the
oscillatory part of the current coefficient of $h^i$, obtained
by subtracting its angular mean. The change from new to old
variables $\Id+h^{i-1}K$ removes $F$ if
\[
 \omega\partial_\varphi K_X=F_X,\qquad
 \omega\partial_\varphi K_\varphi=F_\varphi+D_X\omega\,K_X.
\]
Indeed the coefficient changes by
$D(\omega,0)K-DK(\omega,0)$ and lower orders are unchanged.
We first solve for $K_X$ and then for $K_\varphi$, taking
periodic primitives of mean zero. Both right sides have mean
zero. At order two the normal component before averaging is
the differential of $(\ell,Z)$ applied to $N$ in
\eqref{eq:scaled}, since the flow of $W$ fixes both variables.
On a smaller collar the conjugated map therefore takes the form
\begin{equation}\label{eq:normalized}
 \begin{aligned}
 \varphi^+&=\varphi+h\omega(X)+h^2A_h(X)+h^6R_1(\varphi,X,h),\\
 X^+&=X+h^2[\mathcal V(X)+hB_h(X)]+h^6R_2(\varphi,X,h).
 \end{aligned}
\end{equation}
The four changes together differ from the identity by
$O_{C^3}(h)$. All coefficients and remainders are bounded
in $C^3$, by Taylor's formula with extra initial derivatives
for the four compositions and inversions. No divisors
depending on a rotation number occur.

\bhead{Step 2. The normal scale.}
Set $J_0=D\mathcal V(X_0)$. The implicit function theorem
gives $X_h=X_0+O(h)$ with $\mathcal V(X_h)+hB_h(X_h)=0$.
Choose a fixed matrix $B_0$ of basis vectors so that
\[
 D=B_0^{-1}(\Id+h^2 J_0)B_0=\diag(D_s,D_u),\qquad
        \|D_s\|,\|D_u^{-1}\|\le1-c h^2
\]
for some $c>0$. We take real eigenvectors for simple real
eigenvalues, a rescaled Jordan chain for a double eigenvalue
and the real and imaginary parts of an eigenvector for a complex
pair. In the last case the squared block norm is
$1+2h^2\Re\lambda+h^4|\lambda|^2$ for an eigenvalue $\lambda$
of $J_0$. We take the maximum of the Euclidean block norms,
allowing an absent block. Substituting $X=X_h+h^2 B_0 w$ in
\eqref{eq:normalized} gives, on $\|w\|\le1$,
\begin{equation}\label{eq:circlemap}
 (\varphi,w)\longmapsto
       (\varphi+\omega_h+f,\ Dw+g),\qquad
          \|(f,g)\|_{C^2}=O(h^3).
\end{equation}
Here $\omega_h=h\omega(X_h)+h^2A_h(X_h)$. The angular
variation is $O(h^3)$, the linear normal error is
$h^2 O(h)$, and the normal quadratic and remainder terms are
$O(h^4)$ after division by $h^2$.

\bhead{Step 3. Restoring the angle.}
Since \eqref{eq:circlemap} is a fast first return, we can
construct its invariant circle by the graph argument in
Steps~1 and~2 of the proof of Theorem~\ref{thm:blocks}.
We check mixed coverage and the derivative bounds in (H2)
and (H3) on the section. Write $w=(s,u)$ and $g=(g_s,g_u)$
in stable and unstable components. For given
$\varphi,s,u'$ the equation
\[
                u=D_u^{-1}(u'-g_u(\varphi,s,u))
\]
is a contraction of the unit ball into its interior for small
$h$. The stable output also has norm at most $1-ch^2+O(h^3)$.
In \eqref{eq:blocks} we can therefore take
\[
 \begin{aligned}
   \alpha&=1-O(h^3), & \beta&=1+O(h^3),\\
   C,E,r&=O(h^3), & D_{\rm bound}&=1-ch^2+O(h^3).
 \end{aligned}
\]
Here $D_{\rm bound}$ denotes the joint derivative bound $D$
in \eqref{eq:blocks}. Indeed, by implicit differentiation
the derivatives of the mixed normal outputs in $(s,u')$
differ from $\diag(D_s,D_u^{-1})$ by $O(h^3)$. With $p=1$,
both $m_-$ and $M_+$ in \eqref{eq:constants} are $1+O(h^3)$.
The two contraction factors in \eqref{eq:bounds} are at most
$1-ch^2+O(h^3)$, and the slope and range inequalities hold
with the same leading margin. We obtain a $C^1$ invariant
circle. Undoing the changes of coordinates gives the
$O_{C^1}(h)$ estimate in Lemma~\ref{lem:ovals}.

In coordinates relative to the graph the normal derivative is
$D+O(h^3)$ on the quotient by the tangent, and the tangential
derivative is $1+O(h^3)$. If both normal blocks are present,
write this quotient derivative as $(D_{ij})_{i,j=s,u}$.
Graphs of slopes $L$ from the unstable to the stable block
transform by
\[
         L\longmapsto (D_{ss}L+D_{su})(D_{us}L+D_{uu})^{-1}.
\]
For $\|L\|\le1$ the inverse factor has norm at most
$1-ch^2+O(h^3)$. Since the output slopes have norm at most one,
subtracting the two graph equations gives a contraction factor
$(1-ch^2)^2+O(h^3)$. The transform over the angular
diffeomorphism therefore has an invariant family of slopes.
Its size is $O(h)$ since the image of zero is $O(h^3)$ and
the contraction margin is of order $h^2$. The inverse map
gives the stable family, complementary to the unstable family.

In block coordinates the forward derivative on the stable
bundle and the backward derivative on the unstable bundle
have norms at most $1-ch^2+O(h^3)$. With only the stable
block the forward bound follows directly. These estimates
dominate the tangential rate $1+O(h^3)$ in either time
direction. This proves both alternatives in
Lemma~\ref{lem:ovals}.\qed
\section*{Declaration of AI use}
OpenAI tools accessed through Codex were used to assist in
developing mathematical arguments, checking symbolic calculations,
drafting and revising the manuscript, producing the figures,
and preparing and testing
the reproducibility materials. The author takes responsibility
for the mathematical conclusions and the final content of the
manuscript.

\end{document}